\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hmargin=0.80in,vmargin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,esint,enumitem,needspace}
\usepackage{comment,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,array,microtype}
\microtypesetup{expansion=false}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,backref=page,linktoc=all,bookmarksdepth=3,pdfborder={0 0 0}]{hyperref}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\hypersetup{pdfsubject={R64-172 R77},pdftitle={Sharp strong-type bounds and critical kernel integrability for multilinear rough Marcinkiewicz integrals},pdfauthor={Xi Cen}}
\DeclareRobustCommand{\Thmref}[1]{\mbox{\hyperref[#1]{Theorem~\ref*{#1}}}}
\DeclareRobustCommand{\Lemref}[1]{\mbox{\hyperref[#1]{Lemma~\ref*{#1}}}}
\DeclareRobustCommand{\Propref}[1]{\mbox{\hyperref[#1]{Proposition~\ref*{#1}}}}
\DeclareRobustCommand{\Corref}[1]{\mbox{\hyperref[#1]{Corollary~\ref*{#1}}}}
\DeclareRobustCommand{\Probref}[1]{\mbox{\hyperref[#1]{Question~\ref*{#1}}}}
\DeclareRobustCommand{\Remref}[1]{\mbox{\hyperref[#1]{Remark~\ref*{#1}}}}
\DeclareRobustCommand{\Secref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\DeclareRobustCommand{\Subsecref}[1]{\mbox{\hyperref[#1]{Subsection~\ref*{#1}}}}
\DeclareRobustCommand{\Subsubsecref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\renewcommand{\eqref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}
\renewcommand*{\backref}[1]{}

\renewcommand*{\backrefalt}[4]{\ifnum#1>0\nobreakspace{\footnotesize\color{blue}#2}\fi}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Question}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\proofdirection}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\DeclareRobustCommand{\Fullcite}[2][]{%
  \hyper@linkstart{cite}{cite.#2}%
  \begingroup
    \def\hyper@@link[##1]##2##3##4{##4}%
    \if\relax\detokenize{#1}\relax\cite{#2}\else\cite[#1]{#2}\fi
  \endgroup
  \hyper@linkend}

\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}{\fint}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Om}{\Omega}
\newcommand{\HH}{\mathcal H}
\newcommand{\vf}{\vec f}
\newcommand{\vy}{\vec y}
\newcommand{\vx}{\vec\xi}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{2.5pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.5pt}%
}
\makeatother
\allowdisplaybreaks[3]
\title[Sharp bounds for rough Marcinkiewicz integrals]{Sharp strong-type bounds and critical kernel integrability for multilinear rough Marcinkiewicz integrals}
\author[X. Cen]{Xi Cen}
\address{Xi Cen, School of Science, China University of Mining and Technology-Beijing, Beijing 100083, People's Republic of China}
\email{xicenmath@gmail.com}
\date{}
\makeatletter
\renewcommand\l@section{\@tocline{1}{0pt}{0pt}{}{\bfseries}}
\renewcommand\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\renewcommand\l@subsubsection{\@tocline{3}{0pt}{3pc}{5.5pc}{}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {.85\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.22\baselineskip}%
  {\normalfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {.6\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.14\baselineskip}%
  {\normalfont\bfseries}}
\makeatother
\begin{document}
\begin{abstract}
Let $m\geq2$, $d\geq1$, $1\leq q,p_i\leq\infty$, and $1/p=\sum_{i=1}^m1/p_i$. We prove that the multilinear rough Marcinkiewicz square function maps $\prod_{i=1}^m L^{p_i}(\R^d)$ to $L^p(\R^d)$ uniformly over mean-zero kernels in the unit ball of $L^q(\Sph^{md-1})$ if and only if
\[
 q>1,\qquad p<\infty,\qquad\text{and}\qquad
 \sum_{i\in I}\frac1{p_i}+\frac{|I|-1}{q}<|I|
 \quad(\varnothing\ne I\subseteq\{1,\ldots,m\}).
\]
Each excluded tuple admits one real mean-zero $L^q$ counterexample. This answers Hu and Fan's finite-$q$ question for $m=2$. Their bounded-kernel case for $1<p_1,p_2<\infty$ already follows from Theorem~6.2 of Grafakos, He, and Slav\'ikov\'a (Math. Ann., 2020) by Haar randomization in the logarithmic radius.

For $p_i>1$ and $p<\infty$, write $C_q$ for the best constant and $q_*$ for the infimum of admissible $q$. When $p\geq1$ we have $q_*=1$ and $C_q\eqsim(q-1)^{-\gamma(p)}$ as $q\downarrow1$. Here $\gamma(p)$ is the least admissible power in $L(\log L)^\alpha$, with $\gamma(1)=1$ and $\gamma(p)=1/2$ for $p>1$. At $p=1$ we further identify $L\log L$ as the largest rearrangement-invariant kernel space by prescribing the distribution of $|\Omega|$.

For $p<1$ we prove the lower bound $C_q\gtrsim(q-q_*)^{-k_*(1-1/q_*)}$ as $q\downarrow q_*>1$, where $k_*$ is the largest cardinality of a subset attaining equality at $q_*$. One odd kernel in $\bigcap_{A\geq0}L(\log L)^A$ and a fixed smooth tuple give failure of weak $L^r$ for every $0<r<1$.
\end{abstract}
\maketitle
{\setlength{\parskip}{0pt}\normalsize
% On the contents page the entire entry links to the proof.
\renewcommand{\Propref}[1]{Proposition~\ref*{#1}}
\renewcommand{\Thmref}[1]{Theorem~\ref*{#1}}
\renewcommand{\Lemref}[1]{Lemma~\ref*{#1}}
\renewcommand{\Corref}[1]{Corollary~\ref*{#1}}
\renewcommand{\Remref}[1]{Remark~\ref*{#1}}
\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}
\subsection{Background and motivations}\label{subsec:background}
For every order $m\geq2$ we give necessary and sufficient conditions for strong-type estimates of rough Marcinkiewicz square functions, allowing some spatial exponents to be infinite. When the critical kernel exponent is $1$, the optimal logarithmic power and the growth exponent of the best constant both equal $1/2$ for $1<p<\infty$ and $1$ for $p=1$, where $L\log L$ is the largest rearrangement-invariant kernel space.

Let $m\geq2$ and $d\geq1$ be integers. For $\vy=(y_1,\ldots,y_m)\in(\R^d)^m=\R^{md}$ write $|\vy|^2=\sum_{i=1}^m |y_i|^2$. Let $\sigma$ denote surface measure on $\Sph^{md-1}$ and write $\theta=(\theta_1,\ldots,\theta_m)$ with $\theta_i\in\R^d$. We consider complex-valued kernels $\Omega\in L^1(\Sph^{md-1})$ satisfying
\begin{equation}\label{mean}
 \int_{\Sph^{md-1}}\Omega(\theta)\dd\sigma(\theta)=0.
\end{equation}
For $R>0$ and $\vf=(f_1,\ldots,f_m)\in\mathcal S(\R^d)^m$, define the normalized ball integral $A_{\Omega,R}^{(m)}$ and the multilinear rough Marcinkiewicz square function $\mu_\Omega^{(m)}$ by
\begin{align}
 A_{\Omega,R}^{(m)}(\vf)(x)&\coloneqq \frac1R\int_{\{\vy\in\R^{md}:|\vy|\leq R\}}\frac{\Omega(\vy/|\vy|)}{|\vy|^{md-1}}\prod_{i=1}^m f_i(x-y_i)\dd\vy,\notag\\
 \mu_\Omega^{(m)}(\vf)(x)&\coloneqq\left(\int_0^\infty|A_{\Omega,R}^{(m)}(\vf)(x)|^2\frac{\dd R}{R}\right)^{1/2}.\label{defmu}
\end{align}
Here $\dd\vy=\dd y_1\cdots\dd y_m$. Spatial norms are on $\R^d$ and kernel norms are on $(\Sph^{md-1},\sigma)$. Dilation in \eqref{defmu} forces $1/p=\sum_{i=1}^m1/p_i$, with $1/\infty=0$. We write $[m]\coloneqq\{1,\ldots,m\}$.

In 1958 Stein~\cite{Stein} proved the higher-dimensional linear estimate for Lipschitz kernels and $1<p\leq2$. Benedek, Calder\'on, and Panzone~\cite{BCP} (1962) obtained the full range $1<p<\infty$ for $C^1$ kernels. For rough kernels, Walsh~\cite{Walsh} (1972) found the optimal power $1/2$ in $L(\log L)^\alpha$ at $p=2$. Fan and Sato~\cite{FanSato} (2001) proved weak type $(1,1)$ for $L\log L$ kernels. Al-Salman, Al-Qassem, Cheng, and Pan~\Fullcite[Theorem~2]{AACP} (2002) showed that Walsh's power suffices for every $1<p<\infty$.

Hart~\cite{Hart} (2012) developed a vector-valued Calder\'on--Zygmund approach to bilinear square functions. Chen, Xue, and Yabuta~\cite{CXY} (2015) proved weighted estimates for multilinear Marcinkiewicz and Lusin operators with regular kernels. Si, Xue, and Yabuta~\cite{SXY} (2017) treated bilinear square multipliers under differentiability and a priori boundedness assumptions.

For rough kernels, a comparison with singular integrals explains the role of the radius. Write $A_R\coloneqq A_{\Omega,R}^{(m)}$. For Schwartz functions, \eqref{mean} and polar integration give
\[
 T_\Omega^{(m)}(\vf)(x)\coloneqq
 \lim_{\epsilon\downarrow0}\int_{\{\vy\in\R^{md}:|\vy|>\epsilon\}}
 \frac{\Omega(\vy/|\vy|)}{|\vy|^{md}}\prod_{i=1}^m f_i(x-y_i)\dd\vy
 =\int_0^\infty A_R(\vf)(x)\frac{\dd R}{R}.
\]
Indeed, the spherical integral after cancellation is $O_x(r)$ near zero and $O_x(r^{-2})$ at infinity, and $\int_r^\infty R^{-2}\dd R=1/r$. The last integral in the display permits cancellation across radii. In \eqref{defmu} the same family enters through its $L^2((0,\infty),\dd R/R)$ norm.

For $m=2$, Grafakos, He, and Honz\'ik~\cite{GHH} (2018) bounded $T_\Omega^{(2)}$ from $L^2\times L^2$ to $L^1$ for $\Omega\in L^2$ and throughout $1<p_1,p_2<\infty$ for bounded kernels. Grafakos, He, and Slav\'ikov\'a~\Fullcite[Theorem~6.2]{GHS} (2020) allowed a radial factor. The ranges for bounded radial factors appear in \hyperref[tab:history]{Table~\ref*{tab:history}}. Randomizing the Haar coefficients of $t\mapsto A_{e^t}$ leads to uniformly bounded radial factors and hence to the bilinear square estimate in those ranges.

In 2023 He and Park~\cite{HP} obtained scalar bilinear bounds for $1<p_i\leq\infty$, $p<\infty$ and $q>\max\{4/3,p/(2p-1)\}$. Grafakos, He, Honz\'ik, and Park~\cite{GHHPinit} (2023) proved the scalar $(L^2)^m\to L^{2/m}$ estimate for $q>2m/(m+1)$. In 2024 they determined the optimal open range for $q\geq2$~\cite{GHHP}. Dosidis and Slav\'ikov\'a~\Fullcite[Theorem~2 and Proposition~3]{DS} (2024) completed the scalar classification for $q>1$ and finite $p_i>1$, including failure at equality in a subset condition. Park~\cite{Park} (2025) treated maximal truncations in the open range. Dosidis, Park, and Slav\'ikov\'a~\cite{DPS} (2026) studied logarithmic kernel conditions for bilinear singular integrals.

Hu and Fan~\Fullcite[Theorem~1]{HF} (2026) proved the bilinear square estimate at $(2,2,1)$ for $q\geq2$. Even with the radial factor, the range $1<q\leq4/3$ at this point requires a further argument.
\begin{table}[!ht]
\centering
\caption{Kernel conditions for square functions and scalar singular integrals.}\label{tab:history}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}p{.208\linewidth}>{\raggedright\arraybackslash}p{.166\linewidth}>{\raggedright\arraybackslash}p{.333\linewidth}@{}}
\toprule
Work & Operator & Kernel class & Range and conclusion \\
\midrule
Walsh~\cite{Walsh} (1972) & Linear square function & $L(\log L)^{1/2}$ & Optimal power at $p=2$ \\
Fan--Sato~\cite{FanSato} (2001) & Linear square function & $L\log L$ & Weak type $(1,1)$ \\
Al-Salman et al.~\cite{AACP} (2002) & Linear square function & $L(\log L)^{1/2}$ & Strong type for $1<p<\infty$ \\
\midrule
Grafakos--He--Slav\'ikov\'a \cite{GHS} (2020) & Bilinear singular integral with bounded radial factor & $L^\infty$ \newline $L^q$, $q>4/3$ & $1<p_1,p_2<\infty$ \newline $2\leq p_1,p_2\leq\infty$, $1\leq p\leq2$ \\
Grafakos et al.~\cite{GHHP} (2024) & Scalar $T_\Omega^{(m)}$ & $L^q$, $q\geq2$ & Optimal open range for finite $p_i>1$ \\
Dosidis--Slav\'ikov\'a \cite{DS} (2024) & Scalar $T_\Omega^{(m)}$ & $L^q$, $1<q<\infty$ & Criterion \eqref{poly} for finite $p_i>1$, including failure at equality \\
Hu--Fan~\cite{HF} (2026) & Square function $\mu_\Omega^{(2)}$ & $L^q$, $q\geq2$ & $L^2\times L^2\to L^1$ \\
Cen~\cite{CenA} (2026) & Scalar principal value and maximal truncation & $L\log L$ & $1<p_i\leq\infty$, $1\leq p<\infty$. One logarithm is optimal. \\
Cen~\cite{CenB} (2026) & Scalar bilinear truncations, $d\geq2$ & $L^q$, $1<q<\infty$ & Weak type at $1/p+1/q=2$ for $1<p_1,p_2<\infty$ \\
\midrule
\Thmref{main} & Square function $\mu_\Omega^{(m)}$ & $L^q$ & Exact range \eqref{poly}, including mixed infinite exponents \\
\Thmref{orliczmain} & Square function $\mu_\Omega^{(m)}$ & $L(\log L)^\alpha$ & Optimal powers \eqref{orliczregion}, largest rearrangement-invariant space at $p=1$ \\
\Corref{cor:qgrowth} & Square function $\mu_\Omega^{(m)}$ & $L^q$ or $L^1\cap L^\infty$ & For $p_i>1$, sharp orders for $1\leq p<\infty$, a lower bound for $p<1$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier
\noindent\textit{Why subsets and logarithms occur.}
Concentration of a kernel near $\theta_i=\theta_j$ for $i,j\in I$ tests just the exponents indexed by $I$. For $(p_1,p_2,p_3)=(6/5,6/5,6)$ the pair $\{1,2\}$ forces $q>3$, while the full set requires only $q>12/7$ (\Remref{rem:qcritical}). At equality the test in \eqref{eq:criticalfamily50} combines a range of widths to force divergence.

The scalar operators in~\Fullcite[Corollary~1.4]{CenA} require a full logarithm for $p\geq1$. When all $p_i>1$, the square function requires the same power at $p=1$ and only half that power for $1<p<\infty$. For equatorial strips of width $\epsilon$ and fixed kernel mass, the square norm accumulates over a logarithmic interval of radii, giving $\sqrt{\log(1/\epsilon)}$ in \eqref{eq:eqtestnorm}. Near the full diagonal, a spatial tail of order $|x|^{-d}$ on a cone gives $\log(1/\epsilon)$ at $p=1$ in \eqref{eq:diagtest1}. The tail is integrable to every power $p>1$ at infinity. The matching upper bounds use the growth of a band of relative frequencies in \Propref{wide} and the decay in \Propref{rough}.

\subsection{The original problems and main results}\label{subsec:mainresults}
\subsubsection{The strong-type range}\label{subsubsec:strong}
Fix $\vec p=(p_1,\ldots,p_m)$ with $1\leq p_i\leq\infty$ and $1/p=\sum_{i=1}^m1/p_i$. For each mean-zero $\Omega\in L^1(\Sph^{md-1})$, define the Schwartz test quasi-norm
\begin{equation}\label{eq:testnorm}
 \mathfrak N_{\vec p}(\Omega)\coloneqq
 \sup_{\substack{f_i\in\mathcal S(\R^d),\ \|f_i\|_{p_i}\leq1\\1\leq i\leq m}}
 \|\mu_\Omega^{(m)}(\vf)\|_p\in[0,\infty].
\end{equation}
At an infinite exponent the constraint is the essential supremum bound. For $m=2$ the uniform estimate is
\begin{equation}\label{eq:HF}
 \mathfrak N_{(p_1,p_2)}(\Omega)\leq C\|\Omega\|_{L^q(\Sph^{2d-1})},
 \qquad \frac1p=\frac1{p_1}+\frac1{p_2}.
\end{equation}
Here $C$ is independent of $\Omega$. With $R=2^t$, the square function of Hu and Fan is $(\log 2)^{-1/2}\mu_\Omega^{(2)}$.
\begin{problem}[{Hu and Fan~\Fullcite[Section~5]{HF}, bounded kernels}]\label{prob:bounded}
Does \eqref{eq:HF} hold for $q=\infty$ throughout $1<p_1,p_2<\infty$ and $1/2<p<\infty$?
\end{problem}
The answer is affirmative throughout this range. It follows from the second assertion of Grafakos, He, and Slav\'ikov\'a~\Fullcite[Theorem~6.2]{GHS} by Haar randomization in the logarithmic radius, as shown in the proof of \Remref{rem:hf}.
\begin{problem}[{Hu and Fan~\Fullcite[Section~5]{HF}, finite kernel exponents}]\label{prob:finite}
For $1\leq q<\infty$, which triples $(q,p_1,p_2)$ give \eqref{eq:HF} for every mean-zero $\Omega\in L^q(\Sph^{2d-1})$?
\end{problem}
For $m=2$, \Thmref{main} answers \Probref{prob:finite} by giving the full range and a fixed counterexample at every excluded triple. For $m\geq3$, each subset of the factors imposes its own constraint.
\Needspace{12\baselineskip}
\begin{theorem}[Strong-type characterization]\label{main}
Let $m\geq2$, $d\geq1$, $1\leq q,p_1,\ldots,p_m\leq\infty$, and $1/p=\sum_{i=1}^m1/p_i$. The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=2pt]
\item $\mathfrak N_{\vec p}(\Omega)<\infty$ for every mean-zero $\Omega\in L^q(\Sph^{md-1})$.
\item There exists $C=C_{m,d,q,\vec p}<\infty$ such that for all mean-zero $\Omega\in L^q(\Sph^{md-1})$,
\begin{equation}\label{bound}
 \mathfrak N_{\vec p}(\Omega)\leq C\|\Omega\|_{L^q(\Sph^{md-1})}.
\end{equation}
\item The exponents satisfy
\begin{equation}\label{poly}
 q>1,\qquad p<\infty,\qquad\text{and}\qquad
 \sum_{i\in I}\frac1{p_i}+\frac{|I|-1}{q}<|I|
 \quad(\varnothing\ne I\subseteq[m]).
\end{equation}
\end{enumerate}
If \eqref{poly} fails, a single real mean-zero kernel $\Omega$ with $\|\Omega\|_q=1$ admits Schwartz tuples $\vec f_j=(f_{1,j},\ldots,f_{m,j})$ with $\|f_{i,j}\|_{p_i}=1$ for all $i,j$ and $\|\mu_\Omega^{(m)}(\vec f_j)\|_p\to\infty$.

Under \eqref{poly}, for every mean-zero $\Omega\in L^q(\Sph^{md-1})$ and every $\vf\in\prod_{i=1}^m L^{p_i}(\R^d)$, the ball integrals in \eqref{defmu} converge absolutely for all $R>0$ outside a null set in $x$ depending only on $\Omega$ and $\vf$. Moreover,
\[
 \|\mu_\Omega^{(m)}\|_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^p(\R^d)}
 =\mathfrak N_{\vec p}(\Omega),
\]
with the same best constant in \eqref{bound} on the full product.
\end{theorem}
\begin{remark}[The bilinear range and spatial endpoints]\label{rem:hf}
For $m=2$, the singleton conditions in \eqref{poly} give $p_1,p_2>1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=2pt]
\item \textit{\Probref{prob:bounded}.} For $q=\infty$, \eqref{eq:HF} holds precisely for $1<p_1,p_2\leq\infty$ and $p<\infty$. The radial-factor argument covers all finite $p_1,p_2$ in this range.
\item \textit{\Probref{prob:finite}.} For $1\leq q<\infty$, \eqref{eq:HF} holds if and only if
\[
 1<p_1,p_2\leq\infty,\qquad p<\infty,\qquad q>1,\qquad\text{and}\qquad
 \frac1{p_1}+\frac1{p_2}+\frac1q<2.
\]
At $(p_1,p_2)=(2,2)$ this extends the radial-factor range to include $1<q\leq4/3$. For $1<p_1,p_2\leq\infty$, $p<\infty$ and $1<q<\infty$, the condition $1/p+1/q\geq2$ yields a fixed odd counterexample by \Propref{prop:balltests}\textup{(ii)}.
\end{enumerate}
\textit{Mixed infinite exponents.} Among mixed pairs, direct Haar randomization in the first part of~\Fullcite[Theorem~6.2]{GHS} gives only $(2,\infty)$ and $(\infty,2)$ for $q>4/3$. By \Thmref{main}, \eqref{eq:HF} holds at $(r,\infty)$ and $(\infty,r)$ for every $1<r<\infty$ and $q>1$, with $p=r$. The passage to the full product follows from \eqref{eq:absolute-radii}. In any order, adding an infinite exponent to a nonempty subset increases the margin in \eqref{poly} by $1-1/q$.

Even bounded kernels can violate the estimate when some $p_i=1$ or when $p=\infty$, by \eqref{singlefailure} and \eqref{allinftyfail}. At $q=1$, one even kernel excludes all finite target exponents by \Propref{prop:balltests}\textup{(iii)}.
\end{remark}

\Needspace{7\baselineskip}
\begin{remark}[The critical kernel exponent]\label{rem:qcritical}
Write $C_q(\vec p)$ for the least constant in \eqref{bound}, equivalently the supremum of $\mathfrak N_{\vec p}(\Omega)$ over mean-zero kernels with $\|\Omega\|_q\leq1$. Suppose $1<p_i\leq\infty$ and $p<\infty$. Solving the subset inequalities for $q$ gives
\begin{equation}\label{eq:qcritical}
 q_*(\vec p)\coloneqq\max\left\{1,\max_{\substack{I\subseteq[m]\\|I|\geq2}}\frac{|I|-1}{|I|-\sum_{i\in I}1/p_i}\right\}
 \quad\text{and}\quad C_q(\vec p)<\infty\iff q>q_*(\vec p).
\end{equation}
For $1<q<\infty$ the subset inequalities are also equivalent to $\sum_{i=1}^m(1/p_i-1+1/q)_+<1/q$, where $v_+\coloneqq\max(v,0)$.

Thus $q_*=1$ for $1\leq p<\infty$, whereas for $p<1$ the full set gives $q_*\geq(m-1)/(m-1/p)>1$. The value of $p$ alone does not determine $q_*$.

The following triples have $p=6/11$ and full-set threshold $12/7$, but
\[
 q_*(6/5,6/5,6)=3\qquad\text{and}\qquad q_*(18/11,18/11,18/11)=12/7.
\]
For the first triple the pair $\{1,2\}$ gives $3$ and both other pairs give $1$. In the second every pair gives $9/7$, leaving only the full set critical.
\end{remark}
\Needspace{12\baselineskip}
\subsubsection{Optimal logarithmic powers and rearrangement-invariant spaces}\label{subsubsec:orlicz}
When $q_*=1$, the $L^1$ norm of the kernel alone cannot control the square function. The least logarithmic power that restores the estimate is also the growth exponent of $C_q(\vec p)$ as $q\downarrow1$. Write $\gamma(1)\coloneqq1$ and $\gamma(p)\coloneqq1/2$ for $1<p<\infty$. For $\alpha\geq0$ let $\Phi_\alpha(t)\coloneqq t[\log(e+t)]^\alpha$ for $t\geq0$. The Luxemburg norm on $L(\log L)^\alpha(\Sph^{md-1},\sigma)$ is
\[
 \|\Omega\|_{\Phi_\alpha}\coloneqq\inf\left\{\lambda>0:\int_{\Sph^{md-1}}\Phi_\alpha(|\Omega(\theta)|/\lambda)\dd\sigma(\theta)\leq1\right\}.
\]
With $\nu\coloneqq\sigma/\sigma(\Sph^{md-1})$, let $\Omega_\nu^*$ denote the decreasing rearrangement of $|\Omega|$ on the probability space $(\Sph^{md-1},\nu)$.
\Needspace{10\baselineskip}
\begin{theorem}[Optimal logarithmic powers and the strong $L^1$ kernel space]\label{orliczmain}
Let $m\geq2$, $d\geq1$, $1\leq p_i\leq\infty$ for $i\in[m]$, and $1/p=\sum_{i=1}^m1/p_i$.

\smallskip\noindent\textit{(A) Logarithmic powers.} For $\alpha\geq0$ the estimate
\begin{equation}\label{orliczgoal}
 \mathfrak N_{\vec p}(\Omega)\leq C_{m,d,\vec p,\alpha}\|\Omega\|_{\Phi_\alpha}
\end{equation}
holds for all mean-zero $\Omega\in L(\log L)^\alpha$ if and only if
\begin{equation}\label{orliczregion}
 p_i>1\ (i\in[m]),\qquad 1\leq p<\infty,\qquad\text{and}\qquad
 \alpha\geq\gamma(p).
\end{equation}
Condition \eqref{orliczregion} is also equivalent to $\mathfrak N_{\vec p}(\Omega)<\infty$ for each mean-zero $\Omega\in L(\log L)^\alpha$. Under \eqref{orliczregion}, the ball integrals are defined as in \Thmref{main} and \eqref{orliczgoal} holds on the full product with the same best constant.
\par\smallskip\noindent\textit{(B) The largest rearrangement-invariant space.} Suppose $p=1$ and $p_i>1$ for all $i$. For every nonnegative decreasing $h\in L^1(0,1)$,
\begin{equation}\label{r19rearrLone}
 \sup_{\substack{\Omega\in L^1(\Sph^{md-1}),\ \int_{\Sph^{md-1}}\Omega\dd\sigma=0\\ \Omega^*_{\nu}=h\ \mathrm{a.e.}}}\mathfrak N_{\vec p}(\Omega)
 \eqsim \int_0^1 h(z)\log(e/z)\dd z.
\end{equation}
The upper bound in \eqref{r19rearrLone} holds for every kernel with the prescribed distribution and mean zero. For the reverse bound we can fix one nonzero $f\in C_c^\infty(\R^d)$, $f\geq0$, before choosing $h$. For each $h$, the real odd kernel $\Omega_h$ in \eqref{r19kernel} has the required rearrangement and satisfies
\[
 \frac{\|\mu_{\Omega_h}^{(m)}(f,\ldots,f)\|_1}{\prod_{i=1}^m\|f\|_{p_i}}
 \eqsim\int_0^1 h(z)\log(e/z)\dd z.
\]
Both comparisons hold in $[0,\infty]$ with constants depending only on $m,d,\vec p$.
In particular, for every rearrangement-invariant function space $X\hookrightarrow L^1(\nu)$,
\begin{equation*}
 \mathfrak N_{\vec p}(\Omega)\lesssim\norm{\Omega}_X
 \quad(\Omega\in X,\ \Omega\text{ satisfies }\eqref{mean})
 \quad\Longleftrightarrow\quad X\hookrightarrow L\log L(\nu).
\end{equation*}
Here the inequality on the left is uniform over the indicated mean-zero kernels.

\par\smallskip\noindent\textit{(C) Failure on a fixed tuple.} For each $m,d$, the same $\vf=(f,\ldots,f)$ as in \textup{(B)} and two real odd kernels $\Omega_1,\Omega_2$ satisfy
\begin{align*}
 \Omega_1&\in\bigcap_{0\leq\alpha<1}L(\log L)^\alpha
 &\text{and}\quad \|\mu_{\Omega_1}^{(m)}(\vf)\|_1&=\infty,\\
 \Omega_2&\in\bigcap_{A\geq0}L(\log L)^A
 &\text{and}\quad \|\mu_{\Omega_2}^{(m)}(\vf)\|_{r,\infty}&=\infty\quad(0<r<1).
\end{align*}
The same $\Omega_2$ and $f$ work for all $A\geq0$ and $0<r<1$.
\end{theorem}
\Needspace{5\baselineskip}
\begin{remark}[The critical kernel space]\label{rem:sharp}
Suppose that every $p_i>1$. For $1<p<\infty$, part \textup{(A)} identifies the optimal power $1/2$ in the scale $L(\log L)^\alpha$, as in the linear theory~\cite{AACP}. The largest rearrangement-invariant kernel space remains undetermined in this range. At $p=1$ it is $L\log L$ by \textup{(B)}. Every mean-zero arrangement satisfies the upper bound in \eqref{r19rearrLone}, and one odd arrangement for each $h$ gives the lower bound on the same tuple.

Part \textup{(C)} shows that $L\log L\subsetneq\bigcap_{0\leq\alpha<1}L(\log L)^\alpha$ even under \eqref{mean}. A second fixed kernel shows that no finite logarithmic power suffices for weak type below one.
\end{remark}

\Needspace{17\baselineskip}
For $q_*=1$ the same power $\gamma(p)$ governs both the dependence on $q$ and the joint dependence on $\|\Omega\|_1$ and $\|\Omega\|_\infty$. For $q_*>1$ the lower bound depends on which subsets are critical.
\begin{corollary}[Sharp growth at $q_*=1$ and a lower bound at $q_*>1$]\label{cor:qgrowth}
Fix $1<p_i\leq\infty$ with $0<1/p=\sum_{i=1}^m1/p_i$. Let $C_q(\vec p)$ be the best constant in \eqref{bound} and let $q_*$ be as in \eqref{eq:qcritical}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \textit{Sharp order as $q\downarrow1$.} If $1\leq p<\infty$ and $1<q\leq2$, then
\begin{equation}\label{qgrowth}
 C_q(\vec p)\eqsim(q-1)^{-\gamma(p)}.
\end{equation}
\item \textit{Sharp joint dependence on mass and size.} If $1\leq p<\infty$ and $0<a\leq b<\infty$, then
\begin{equation}\label{eq:massheight49}
 \sup_{\substack{\|\Omega\|_1\leq a,\ \|\Omega\|_\infty\leq b\\\int_{\Sph^{md-1}}\Omega\dd\sigma=0}}
 \mathfrak N_{\vec p}(\Omega)
 \eqsim a\bigl[\log(e+b/a)\bigr]^{\gamma(p)}.
\end{equation}
\item \textit{Lower bound as $q\downarrow q_*>1$.} If $0<p<1$, let $q_*=q_*(\vec p)>1$ be as in \eqref{eq:qcritical}, and define
\[
 k_*\coloneqq\max\left\{|I|: \varnothing\ne I\subseteq[m],\ \sum_{i\in I}\frac1{p_i}+\frac{|I|-1}{q_*}=|I|\right\}.
\]
Then $2\leq k_*\leq m$, and there exists $\delta_0>0$ such that
\begin{equation}\label{eq:finitegrowth50}
 C_q(\vec p)\gtrsim (q-q_*)^{-k_*(1-1/q_*)},\qquad 0<q-q_*<\delta_0.
\end{equation}
\end{enumerate}
The comparison constants in \eqref{qgrowth} and \eqref{eq:massheight49} are independent of $q$ and of $(a,b)$, respectively. All constants, including $\delta_0$, depend only on $m$, $d$, and $\vec p$.
For $m=2$ and $q_*>1$, the exponent in \eqref{eq:finitegrowth50} is $2(1/p-1)$. In higher orders it depends on the largest critical subset.
\end{corollary}
\begin{remark}[Critical subsets and growth]\label{rem:growth}
For $q_*=1$, the equatorial and diagonal tests match the upper estimates in \eqref{orliczgoal} and \eqref{eq:cutoff53}. For $q_*>1$, even tuples with the same threshold can give different powers in the lower bound \eqref{eq:finitegrowth50}. Both $(6/5,6/5,6)$ and $(6/5,6/5,3/2)$ have $q_*=3$. Only $\{1,2\}$ is critical for the first, whereas both $\{1,2\}$ and $[3]$ are critical for the second. Thus $k_*=2$ and $3$, respectively, and as $q\downarrow3$,
\[
 C_q(6/5,6/5,6)\gtrsim(q-3)^{-4/3}\qquad\text{and}\qquad
 C_q(6/5,6/5,3/2)\gtrsim(q-3)^{-2}.
\]
The tests for \eqref{eq:finitegrowth50} may vary with $q$, whereas the counterexample at equality in \Thmref{main} uses a fixed kernel. For $q_*>1$, a matching upper bound, the optimal replacement for $L^{q_*}$ at equality, and weak type there remain unresolved in this paper. Weak type with exactly one $L^1$ factor also remains open here. For the corresponding scalar bounds see~\Fullcite[Theorem~1.8]{CenA} in dimension one and~\Fullcite[Corollary~1.4]{CenB} in higher dimensions.
\end{remark}
\subsection{Organization}\label{subsec:organization}
In \Secref{sec:mainproof} we deduce \Thmref{main}, \Thmref{orliczmain}, and \Corref{cor:qgrowth} from four propositions. \Secref{sec:critical} proves the band estimate in \Propref{wide}, and \Secref{sec:freq} proves the frequency decay in \Propref{rough}. The tests for \Propref{prop:balltests} in \Secref{sec:counterexamples} detect the spatial endpoints, critical subsets, and the half-logarithmic power. In \Secref{sec:r19diagonal} we prove \Propref{lem:r19diagonal} by prescribing the distribution of the kernel near the diagonal.
\Needspace{9\baselineskip}
\subsection{Notation}\label{subsec:notation}
\begin{itemize}[label=\raisebox{.23ex}{\scriptsize$\bullet$},leftmargin=1.3em,itemsep=2pt,topsep=3pt,parsep=0pt]
\item \textit{Vectors and indices.} Write $\mathbb N\coloneqq\{1,2,\ldots\}$ and $\mathbb N_0\coloneqq\mathbb N\cup\{0\}$. Write $\vec p=(p_1,\ldots,p_m)$ and $\vx=(\xi_1,\ldots,\xi_m)\in\R^{md}$. We use $\vy$ for the joint spatial variable in \eqref{defmu} and $Y=\vy$ in kernel formulas. The index $i$ ranges over $[m]$. In diagonal estimates $\ell=d(k-1)$ is the codimension of the subspace on which $k$ coordinates $y_i$ coincide. For $v\in\R^d$ and $1\leq j\leq d$, $v^{(j)}$ denotes its $j$th coordinate. For $1\leq r\leq\infty$, $r'$ denotes the conjugate exponent defined by $1/r+1/r'=1$. In the frequency decomposition, $s\in\Z$ is the relative frequency index (joint Fourier scale $2^{s-k}$ at radius $R=2^ku$).
\Needspace{5\baselineskip}
\item \textit{Measures and Lebesgue norms.} Spatial norms are on $\R^d$ unless another space is specified. For $0<r<\infty$, $\norm h_r\coloneqq(\int_{\R^d}|h(x)|^r\dd x)^{1/r}$, and $\norm h_\infty\coloneqq\operatorname*{ess\,sup}_{x\in\R^d}|h(x)|$. Kernel norms use surface measure $\sigma$ on $\Sph^{md-1}$ unless the probability measure $\nu=\sigma/\sigma(\Sph^{md-1})$ is specified. Write $\norm h_{L^{p,\infty}}\coloneqq\sup_{\lambda>0}\lambda|\{x\in\R^d:|h(x)|>\lambda\}|^{1/p}$ for $0<p<\infty$.
\item \textit{Rearrangements.} For $0<p,v<\infty$ we set $\norm h_{p,v}\coloneqq(\int_0^\infty[t^{1/p}h^*(t)]^v\dd t/t)^{1/v}$, where $h^*$ denotes the decreasing rearrangement of $|h|$. We use $\norm h_{p,\infty}=\norm h_{L^{p,\infty}}$. The same rearrangement convention defines Lorentz quasi-norms on the sphere with surface measure $\sigma$.
\item \textit{Orlicz spaces on the sphere.} For $\alpha\geq0$, the Young function $\Phi_\alpha$ in \Subsecref{subsec:mainresults} is convex and $\Phi_\alpha(t)\geq t$. Its Luxemburg norm therefore controls the $L^1$ norm. The spherical average is $\operatorname{Avg}(h)\coloneqq\sigma(\Sph^{md-1})^{-1}\int_{\Sph^{md-1}}h(\theta)\dd\sigma(\theta)$.
\item \textit{Fourier analysis.} Write $\widehat f(\xi)\coloneqq\int_{\R^d}f(x)e^{-2\pi i x\cdot\xi}\dd x$. For a bounded symbol $b$ on $\R^{md}$, the $m$-linear Fourier multiplier operator is
\[
 T_b(\vf)(x)\coloneqq\int_{\R^{md}}b(\vx)\prod_{i=1}^m\widehat f_i(\xi_i)e^{2\pi i x\cdot\sum_{i=1}^m\xi_i}\dd\vx.
\]
Here $\dd\vx=\dd\xi_1\cdots\dd\xi_m$ and $\vee$ denotes the inverse Fourier transform. The Fourier series in \Secref{sec:freq} use a local lattice index $\ell\in\Z^{md}$.
\item \textit{Square norms.} Write $H\coloneqq L^2([1,2],\dd u/u)$ and $\HH\coloneqq\ell^2(\Z,H)$. For an $H$- or $\HH$-valued function, the spatial $L^p$ quasi-norm is taken after the Hilbert norm. The index $k$ is a physical dyadic scale, while $u\in[1,2]$ is the continuous part of the radius $R=2^ku$. For a finite set $\mathcal F\subsetneq\Z$, we use the corresponding finite sequence subspace of $\HH$. Estimates uniform in $\mathcal F$ pass to the full square norm by monotone convergence.
\item \textit{Cubes and maximal functions.} We write $E\subseteq F$ for inclusion allowing equality and $E\subsetneq F$ for strict inclusion. All cubes have sides parallel to the coordinate axes. Dyadic cubes are taken half-open. Thus cubes at each scale partition $\R^d$. For a dyadic length $a=2^j$ ($j\in\Z$), write $\mathcal D(a)$ for the standard half-open dyadic cubes of side $a$. Descendants of $Q_0$ include $Q_0$ itself, and strict descendants satisfy $Q\subsetneq Q_0$. Write $c_Q$ for the center, $\ell_Q$ for the side length and $\av_Q h(x)\dd x\coloneqq |Q|^{-1}\int_Q h(x)\dd x$ for the average, also denoted by $\av_Q h$. Write $M$ for the centered Hardy--Littlewood maximal operator on $\R^d$, with balls as averaging sets. The uncentered version is equivalent up to a dimensional constant.
\item \textit{Constants.} Write $U\lesssim V$ for $U\leq CV$ and $U\eqsim V$ for both inequalities between nonnegative quantities. Unless indicated otherwise, implicit constants may depend on $m,d,q,\vec p$ and the fixed cutoffs, and are uniform in the kernels, functions, and finite sets of scales.
\end{itemize}

\section[Proofs of Theorem~\ref*{main}, Theorem~\ref*{orliczmain}, and Corollary~\ref*{cor:qgrowth}]{\texorpdfstring{Proofs of \Thmref{main}, \Thmref{orliczmain}, and \Corref{cor:qgrowth}}{Proofs of Theorem~\ref*{main}, Theorem~\ref*{orliczmain}, and Corollary~\ref*{cor:qgrowth}}}\label{sec:mainproof}
We deduce \Thmref{main}, \Thmref{orliczmain}, and \Corref{cor:qgrowth} from four propositions. \Propref{rough} and \Propref{prop:balltests} give the two directions of \Thmref{main}. For \Thmref{orliczmain} and \Corref{cor:qgrowth} we also need the whole band in \Propref{wide} for sufficiency and the prescribed rearrangements in \Propref{lem:r19diagonal} for the lower bounds at $p=1$.

\subsection{Auxiliary propositions}\label{subsec:keypropositions}
\proofdirection{Reduction to annular integrals}
The upper bounds use annuli with a continuous radial parameter. For $Y=\vy\ne0$ and $1\leq u\leq2$ let
\begin{equation}\label{eq:annulus76}
 K_u(Y)\coloneqq u^{-1}\Om(Y/|Y|)|Y|^{1-md}
 \mathbf1_{\{u/2<|Y|\leq u\}}.
\end{equation}
For $R=2^ku$, where $k\in\Z$ and $1\leq u<2$, the annular integral is
\[
 B_R(\vf)(x)\coloneqq\frac1R\int_{\{\vy\in\R^{md}:R/2<|\vy|\leq R\}}
 \frac{\Omega(\vy/|\vy|)}{|\vy|^{md-1}}\prod_{i=1}^m f_i(x-y_i)\dd\vy.
\]
Its joint convolution kernel is $2^{-kmd}K_u(2^{-k}\vy)$. Define the annular Hilbert-valued operator $\mathcal B(\vf,\Omega)\coloneqq\{B_{2^ku}(\vf)\}_{k\in\Z,\ u\in[1,2]}$. We abbreviate this to $\mathcal B(\vf)$ for fixed $\Omega$.

Recall that $H=L^2([1,2],\dd u/u)$ and $\HH=\ell^2(\Z,H)$. For a measurable sequence $U=\{U_{k,u}\}_{k\in\Z,\,u\in[1,2]}$ and $0<p\leq\infty$,
\[
 \|U(x)\|_{\HH}=\left(\sum_{k\in\Z}\int_1^2|U_{k,u}(x)|^2\frac{\dd u}{u}\right)^{1/2}\quad\text{and}\quad
 \|U\|_{L^p(\HH)}=\big\|\|U(\cdot)\|_{\HH}\big\|_p.
\]
Polar coordinates give $\|K_u\|_1=\|\Omega\|_1/2$ and $\int_{\R^{md}}K_u(Y)\dd Y=\frac12\int_{\Sph^{md-1}}\Omega\dd\sigma$. For Schwartz functions, the disjoint annuli $2^{-j-1}R<|\vy|\leq2^{-j}R$ give an absolutely convergent expansion. The triangle inequality for finite sums, invariance of $\dd R/R$ under dilations, and Fatou's lemma give
\begin{align}
 A_R(\vf)(x)&=\sum_{j=0}^\infty2^{-j}B_{2^{-j}R}(\vf)(x),\notag\\
 \mu^{(m)}_\Om(\vf)(x)&\leq\sum_{j=0}^\infty2^{-j}\|\mathcal B(\vf)(x)\|_{\HH}
 =2\norm{\mathcal B(\vf)(x)}_{\HH}.\label{ball}
\end{align}
Conversely, $B_R=A_R-\frac12 A_{R/2}$ gives $\|\mathcal B(\vf)(x)\|_{\HH}\leq\frac32\mu_\Omega^{(m)}(\vf)(x)$.

\proofdirection{Relative frequencies}
For $R=2^ku$ the index $s\in\Z$ selects joint frequencies of size $2^{s-k}$. Let $0\leq\chi\leq1$ be a real, even $C_c^\infty(\R^d)$ function equal to one for $|\xi|\leq1$ and zero for $|\xi|\geq2$. For $\vx=(\xi_1,\ldots,\xi_m)$ define
\begin{equation}\label{joint}
 \Psi_s(\vx)\coloneqq\prod_{i=1}^m\chi(2^{-s}\xi_i)
 -\prod_{i=1}^m\chi(2^{1-s}\xi_i),\quad s\in\Z.
\end{equation}
On $\supp\Psi_s$, $2^{s-1}\leq\max_{1\leq i\leq m}|\xi_i|\leq2^{s+1}$. For $M\in\mathbb N$ the partial sum satisfies
\[
 \sum_{s=-M}^{M}\Psi_s(\vx)=\prod_{i=1}^m\chi(2^{-M}\xi_i)-\prod_{i=1}^m\chi(2^{M+1}\xi_i).
\]
The partial sums are bounded by one in modulus and converge to one for $\vx\ne0$. With the Fourier convention of \Subsecref{subsec:notation}, let
\begin{equation}\label{eq:blocks76}
 \mathcal B_s(\vf)\coloneqq
 \left\{T_{b_{s,u}(2^k\cdot)}(\vf)\right\}_{k\in\Z,\ u\in[1,2]}\quad\text{and}\quad
 b_{s,u}\coloneqq\Psi_s\widehat K_u.
\end{equation}
For $f_i\in L^{p_i}(\R^d)$, $1\leq p_i\leq\infty$, we use the convolution formula, with $\psi_s\coloneqq(\Psi_s)^\vee$,
\begin{align*}
 [\mathcal B_s(\vf)]_{k,u}(x)
 &=\int_{\R^{md}}2^{-kmd}(K_u*\psi_s)(2^{-k}\vy)\prod_{i=1}^m f_i(x-y_i)\dd\vy,\\
 2^{-kmd}|(K_u*\psi_s)(2^{-k}\vy)|
 &\lesssim_{k,s,A}\|\Omega\|_1\prod_{i=1}^m(1+|y_i|)^{-A},\qquad A>d.
\end{align*}
Indeed, $K_u$ is supported in $|Y|\leq2$ and $\psi_s$ is Schwartz. H\"older's inequality in each variable gives absolute convergence for fixed $k,s$, uniformly in $1\leq u\leq2$. Fourier inversion recovers the preceding formula on Schwartz tuples. We write $\mathcal B_s(\vf,\omega)$ when the kernel is $\omega$. For $\chi_s(\xi)\coloneqq\chi(2^{-s}\xi)$, the difference in \eqref{joint} expands as
\begin{equation}\label{eq:producttel28}
 \Psi_s(\vx)=\sum_{i=1}^m (\chi_s-\chi_{s-1})(\xi_i)\prod_{j=1}^{i-1}\chi_s(\xi_j)\prod_{j=i+1}^m\chi_{s-1}(\xi_j).
\end{equation}
Empty products equal one. In \eqref{eq:producttel28} at $2^k\vx$ the $i$th factor is annular and all projection lengths are comparable to $2^{k-s}$. We write $L_k$ for the multiplier with symbol $\chi(2^k\xi)$.

\proofdirection{Estimates for the upper bounds}
For fixed $\Omega$ we take the following operator norms on the full product, using the preceding convolution formula for each component. The estimates for a whole band and a single frequency serve different purposes.
\begin{proposition}[Wide relative-frequency bands]\label{wide}
Let $1<p_i\leq\infty$, $0<1/p=\sum_{i=1}^m1/p_i\leq1$, and $N\in\mathbb N$. For every $\Omega\in L^1(\Sph^{md-1})$,
\begin{equation}\label{widegoal}
 \left\|\sum_{s=1}^N\mathcal B_s\right\|_{\prod_{i=1}^m L^{p_i}\to L^p(\HH)}
 \lesssim (1+N)^{\gamma(p)}\|\Omega\|_1,\qquad
 \gamma(p)=\begin{cases}1/2,&p>1,\\1,&p=1.\end{cases}
\end{equation}
\end{proposition}

The following estimates distinguish cancellation at low frequencies from decay at high frequencies.
\begin{proposition}[Low frequencies and decay for bounded kernels]\label{rough}
Let $1<p_i\leq\infty$ and $0<1/p=\sum_{i=1}^m1/p_i$. There exists $c_{\vec p}>0$ such that for kernels satisfying \eqref{mean},
\begin{align}
 \|\mathcal B_s\|_{\prod_{i=1}^m L^{p_i}\to L^p(\HH)}
 &\lesssim 2^s\norm{\Omega}_1,\qquad s\leq0,\quad\Omega\in L^1,\label{low}\\
 \|\mathcal B_s\|_{\prod_{i=1}^m L^{p_i}\to L^p(\HH)}
 &\lesssim 2^{-c_{\vec p}s}\norm{\Omega}_\infty,\qquad s\geq0,\quad\Omega\in L^\infty.\label{inftydecay}
\end{align}
For $1\leq p<\infty$, every $\Omega\in L^1(\Sph^{md-1})$ satisfies, for $s\geq0$,
\begin{equation}\label{L1block}
 \|\mathcal B_s\|_{\prod_{i=1}^m L^{p_i}\to L^p(\HH)}\lesssim (1+s)\norm{\Omega}_1.
\end{equation}
\end{proposition}

\proofdirection{Tests for the lower bounds}
The spatial endpoints and the three concentration tests use the ball in \eqref{defmu}.
\begin{proposition}[Necessary conditions for the ball integrals]\label{prop:balltests}
Let $1\leq p_i\leq\infty$ and $1/p=\sum_{i=1}^m1/p_i$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item If some $p_i=1$ or $p=\infty$, there is a fixed real bounded mean-zero kernel $\Omega$ with $\mathfrak N_{\vec p}(\Omega)=+\infty$.
\item Let $p_i>1$ for all $i$, $p<\infty$, and $1<q<\infty$. If $I\subseteq[m]$ has cardinality $k\geq2$ and
\[
 \sum_{i\in I}\frac1{p_i}+\frac{k-1}{q}\geq k,
\]
then a real odd $\Omega\in L^q$, depending only on $m,d,I,q$, satisfies $\mathfrak N_{\vec p}(\Omega)=\infty$. At equality, for each sufficiently large integer $N$ there are a mean-zero kernel $\Omega_N$ and nonzero $f_{i,N}\in C_c^\infty(\R^d)$ such that
\begin{equation}\label{eq:criticalfamily50}
 \sup_{q\leq\widetilde q\leq q+1/N}\|\Omega_N\|_{\widetilde q}\lesssim1
 \quad\text{and}\quad
 \mathfrak N_{\vec p}(\Omega_N)\geq
 \frac{\|\mu_{\Omega_N}^{(m)}(\vec f_N)\|_p}{\prod_{i=1}^m\|f_{i,N}\|_{p_i}}
 \gtrsim N^{k(1-1/q)}.
\end{equation}
The same kernel and tuple work throughout this interval, with constants independent of $N$ and $\widetilde q$.
\item One real even mean-zero $\Omega\in\bigcap_{0\leq\alpha<1/2}L(\log L)^\alpha$ satisfies $\mathfrak N_{\vec p}(\Omega)=\infty$ for all $\vec p$ with $p<\infty$. For these tuples and sufficiently small $\epsilon>0$, there is a mean-zero equatorial kernel $\Omega^{\mathrm{eq}}_\epsilon$ such that
\begin{align}
 \mathfrak N_{\vec p}(\Omega^{\mathrm{eq}}_\epsilon)&\gtrsim (\log(1/\epsilon))^{1/2},\label{eq:eqtestnorm}\\
 \|\Omega^{\mathrm{eq}}_\epsilon\|_q&\lesssim \epsilon^{-(q-1)/q},\qquad 1\leq q\leq2,\label{eq:eqtestq}\\
 \|\Omega^{\mathrm{eq}}_\epsilon\|_{\Phi_\alpha}&\lesssim_\alpha (1+\log(1/\epsilon))^\alpha,\qquad\alpha\geq0.\label{eq:eqtestorlicz}
\end{align}
In addition $\|\Omega^{\mathrm{eq}}_\epsilon\|_1=2$ and $\|\Omega^{\mathrm{eq}}_\epsilon\|_\infty\lesssim\epsilon^{-1}$. The constants in \eqref{eq:eqtestq} are uniform in $q$ and $\epsilon$.
\end{enumerate}
\end{proposition}

For the full diagonal we keep the functions fixed and prescribe the distribution of $|\Omega|$.
\begin{proposition}[A lower bound near the full diagonal]\label{lem:r19diagonal}
Let $V_\Delta\coloneqq\{Y\in\R^{md}:y_1=\cdots=y_m\}$, $\ell\coloneqq d(m-1)$, $\rho_\Delta(\theta)\coloneqq\dist(\theta,V_\Delta)$, and $F(v)\coloneqq\nu\{\rho_\Delta\leq v\}$ for $0\leq v\leq1$. For each nonnegative decreasing $h\in L^1(0,1)$ set
\begin{equation}\label{r19kernel}
 \Omega_h(\theta)\coloneqq\sgn(\theta_1^{(1)})h(F(\rho_\Delta(\theta))).
\end{equation}
Set $\Omega_h=0$ when $F(\rho_\Delta)\in\{0,1\}$. Then $\Omega_h$ is real and odd, has mean zero, and satisfies $\Omega_{h,\nu}^*=h$ a.e.
\par\Needspace{6\baselineskip}
There exist a nonzero nonnegative $f\in C_c^\infty(\R^d)$ and constants $c,C,s_0>0$ depending only on $m,d$, with $Cs_0^{-\ell}<1$, such that for all such $h$ and all $x$ with $s=|x|>s_0$ and $x^{(1)}>s/2$,
\begin{equation}\label{r19point}
 \mu_{\Omega_h}^{(m)}(f,\ldots,f)(x)\geq c s^{-d}\int_0^{C s^{-\ell}}h(z)\dd z.
\end{equation}
Write
\begin{equation}\label{eq:Jdef}
 J(h)\coloneqq\int_0^1h(z)\log(e/z)\dd z.
\end{equation}
Then, for $\vf=(f,\ldots,f)$,
\begin{equation}\label{r19loglower}
 \|\mu_{\Omega_h}^{(m)}(\vf)\|_1\gtrsim_{m,d} J(h).
\end{equation}
For a sufficiently small $\epsilon_0\in(0,1/10)$ depending only on $m,d$, define
\begin{equation}\label{tubeR03}
 \Omega^\Delta_\epsilon(\theta)\coloneqq\epsilon^{-\ell}\sgn(\theta_1^{(1)})\one_{\{\rho_\Delta(\theta)<\epsilon\}},\qquad 0<\epsilon<\epsilon_0.
\end{equation}
For this diagonal tube and the same $\vf$ we have
\begin{align}
 \|\Omega^\Delta_\epsilon\|_q&\eqsim_{m,d} \epsilon^{-\ell(q-1)/q},\qquad 1\leq q\leq2,\label{eq:diagtestq}\\
 \|\Omega^\Delta_\epsilon\|_{\Phi_\alpha}&\eqsim_{m,d,\alpha} (1+\log(1/\epsilon))^\alpha,\qquad\alpha\geq0,\label{eq:diagtestorlicz}\\
 \|\mu^{(m)}_{\Omega^\Delta_\epsilon}(\vec f)\|_1&\gtrsim_{m,d}\log(1/\epsilon),\label{eq:diagtest1}\\
 \|\mu^{(m)}_{\Omega^\Delta_\epsilon}(\vf)\|_{r,\infty}&\gtrsim_{m,d,r} \epsilon^{-d(1/r-1)},\qquad 0<r<1.\label{eq:diagtestweak}
\end{align}
The constants are uniform in $\epsilon$ and, in \eqref{eq:diagtestq}, also in $q$.

For this same $\vf$, one real odd kernel $\Omega_1\in\bigcap_{0\leq\alpha<1} L(\log L)^\alpha$ gives infinite $L^1$ norm. A second real odd kernel $\Omega_2\in\bigcap_{A\geq0}L(\log L)^A$ gives infinite weak $L^r$ quasi-norm simultaneously for $0<r<1$.
\end{proposition}

The following two lemmas allow $p<1$ in interpolation and in the passage from individual to uniform bounds.
\begin{lemma}[Interpolation with a Hilbert-valued range]\label{lem:interp}
Let $V$ be a complex $l$-linear operator, $l\in\mathbb N$, on tuples of simple functions of finite-measure support on possibly different measure spaces, taking values in measurable $\mathcal K$-valued functions on $\R^d$, where $\mathcal K$ is a separable Hilbert space. Suppose $\norm{V(\vec g)}_{L^{r_j}(\mathcal K)}\leq A_j\prod_{i=1}^l\norm{g_i}_{b_{i,j}}$ for $j=0,1$, $0<r_j<\infty$ and $1\leq b_{i,j}\leq\infty$ $(1\leq i\leq l)$. For $0<t<1$, let
\[
 \frac1{r_t}\coloneqq\frac{1-t}{r_0}+\frac{t}{r_1}\quad\text{and}\quad
 \frac1{b_{i,t}}\coloneqq\frac{1-t}{b_{i,0}}+\frac{t}{b_{i,1}}.
\]
Then $\norm{V(\vec g)}_{L^{r_t}(\mathcal K)}\leq A_0^{1-t}A_1^t\prod_{i=1}^l\norm{g_i}_{b_{i,t}}$.
\end{lemma}
\begin{lemma}[Uniform and fixed-kernel bounds]\label{lem:fixedprinciple}
Let $X$ be a Banach space of mean-zero kernels continuously embedded in $L^1(\Sph^{md-1})$, and fix $1\leq p_i\leq\infty$ and $1/p=\sum_{i=1}^m1/p_i$. If $\mathfrak N_{\vec p}(\Omega)<\infty$ for every $\Omega\in X$, then
\begin{equation}\label{eq:fixedprinciple}
 \mathfrak N_{\vec p}(\Omega)\lesssim\|\Omega\|_X,\qquad \Omega\in X.
\end{equation}
If \eqref{eq:fixedprinciple} fails, some $\Omega\in X$ of norm one satisfies $\mathfrak N_{\vec p}(\Omega)=\infty$.
\end{lemma}
\Needspace{6\baselineskip}
\subsection[Proofs of Theorem~\ref*{main} and Remarks~\ref*{rem:hf}--\ref*{rem:qcritical}]{\texorpdfstring{Proofs of \Thmref{main}, \Remref{rem:hf}, and \Remref{rem:qcritical}}{Proofs of Theorem~\ref*{main} and Remarks~\ref*{rem:hf}--\ref*{rem:qcritical}}}
We first prove \eqref{bound} for Schwartz functions, identify the ball integrals on the full product, and then deduce necessity for a single fixed kernel.
\begin{proof}[Proof of \Thmref{main}]
Suppose first that \eqref{poly} holds. The bounds \eqref{low} and \eqref{inftydecay} suffice for $q=\infty$. For $1<q<\infty$, write $a_i\coloneqq 1/p_i$ and $t\coloneqq1/q$. Since the empty sum is zero, the strict inequalities in \eqref{poly} are equivalent to
\[
 \sum_{i=1}^m(a_i-1+t)_+
 =\max_{I\subseteq[m]}\sum_{i\in I}(a_i-1+t)<t.
\]
This gives the room needed to interpolate \eqref{inftydecay} with \eqref{L1block}. Indeed, let
\[
 l_i\coloneqq t^{-1}(a_i-1+t)_+,\quad u_i\coloneqq\min(1,a_i/t),\quad
 \eta\coloneqq\frac12\min\left\{\frac{1-\sum_{i=1}^m l_i}{m},\min_{i:\,a_i>0}(u_i-l_i)\right\}.
\]
We have $\sum_{i=1}^m l_i<1$ and $l_i<u_i$ whenever $a_i>0$, since $a_i<1$. Also $\sum_{i=1}^m a_i>0$, hence $\eta>0$. Set $c_i\coloneqq l_i+\eta\one_{\{a_i>0\}}$ and $b_i\coloneqq(a_i-tc_i)/(1-t)$. For $a_i>0$ we have $a_i-1+t<tc_i<\min(t,a_i)$. Therefore
\begin{equation}\label{r15interpolationparameters}
 a_i=(1-t)b_i+tc_i,\qquad
 \begin{cases}0<b_i,c_i<1 & (a_i>0),\\ b_i=c_i=0 &(a_i=0),\end{cases}
 \qquad 0<\sum_{i=1}^m c_i<1.
\end{equation}
The target exponents $1/r_0\coloneqq\sum_{i=1}^m b_i$ and $1/r_1\coloneqq\sum_{i=1}^m c_i$ satisfy $(1-t)/r_0+t/r_1=1/p$ and $r_1>1$.

For a finite $\mathcal F\subsetneq\Z$, restrict $\mathcal B_s$ to $k\in\mathcal F$ and replace the kernel argument $h$ by $h-\operatorname{Avg}(h)$. Jensen's inequality gives $\|h-\operatorname{Avg}(h)\|_a\leq2\|h\|_a$ for $1\leq a\leq\infty$. The convolution formula in \Subsecref{subsec:keypropositions} defines an $(m+1)$-linear map on simple functions of finite-measure support. At spatial exponents $(1/b_i)_i$ and $(1/c_i)_i$ its bounds for $s\geq1$ are $O(2^{-c_b s})$ for $L^\infty$ kernels by \eqref{inftydecay} and $O(1+s)$ for $L^1$ kernels by \eqref{L1block}, with $c_b>0$. By \Lemref{lem:interp} and \eqref{r15interpolationparameters}, uniformly in $\mathcal F$,
\begin{equation}\label{qdecay}
 \norm{\{\,[\mathcal B_s(\vf)]_{k,\cdot}\,\}_{k\in\mathcal F}}_{L^p(\ell^2(\mathcal F,H))}
 \lesssim (1+s)^t2^{-(1-t)c_b s}
 \norm{\Om}_q\prod_{i=1}^m\norm{f_i}_{p_i}.
\end{equation}
For mean-zero $\Omega$, take simple approximants in $L^q$ and denote their mean-zero parts by $\Omega_j$. For the Schwartz arguments take simple approximants of finite-measure support converging a.e. and bounded in modulus by $|f_i|$. Since dilation preserves the $L^1$ norm,
\[
 \sup_{1\leq u\leq2}\|(K_u^{\Omega_j}-K_u^\Omega)*(\Psi_s)^\vee\|_{L^1(\R^{md})}
 \lesssim\|\Omega_j-\Omega\|_1\longrightarrow0,
\]
where $K_u^h$ denotes the annular kernel formed with $h$. For fixed $x$, the preimage of a null set under $Y\mapsto x-y_i$ is null by Fubini. Dominated convergence for the fixed integrable kernel, followed by Fatou in $(k,u)$ and $x$ and exhaustion of $\Z$, gives \eqref{qdecay} on Schwartz tuples with the full $L^p(\HH)$ quasi-norm.

Let $\kappa\coloneqq\min(1,p)$. The triangle inequality in $\HH$ and subadditivity of the $\kappa$th power of the $L^p$ quasi-norm give, by \eqref{low} and \eqref{qdecay} for $1<q<\infty$ and $M\in\mathbb N$,
\begin{align*}
 \left\|\sum_{s=-M}^{M}\mathcal B_s(\vf)\right\|_{L^p(\HH)}^\kappa
 &\lesssim \left(\sum_{s=-\infty}^{0}2^{\kappa s}+\sum_{s=1}^\infty (1+s)^{\kappa t}2^{-\kappa(1-t)c_b s}\right)\\
 &\qquad\times\left(\|\Omega\|_q\prod_{i=1}^m\|f_i\|_{p_i}\right)^\kappa\\
 &\lesssim_{m,d,q,\vec p}\left(\|\Omega\|_q\prod_{i=1}^m\|f_i\|_{p_i}\right)^\kappa.
\end{align*}
For $q=\infty$, \eqref{inftydecay} bounds the positive tail by a geometric series. Let $P_M(\vec\xi)\coloneqq\sum_{s=-M}^M\Psi_s(\vec\xi)$. By \eqref{joint}, $|P_M|\leq1$ and $P_M\to1$ away from $0$. Fourier inversion and $\sup_{u\in[1,2]}\|\widehat K_u\|_\infty\leq\|\Omega\|_1/2$ yield, for each $k,x$,
\begin{align*}
 &\sup_{1\leq u\leq2}\left|B_{2^ku}(\vf)(x)-\sum_{s=-M}^M T_{b_{s,u}(2^k\cdot)}(\vf)(x)\right|\\
 &\quad\leq\frac12\|\Omega\|_1\int_{\R^{md}}|1-P_M(2^k\vec\xi)|\prod_{i=1}^m|\widehat f_i(\xi_i)|\dd\vec\xi\longrightarrow0.
\end{align*}
The majorant is integrable. Fatou first in $(k,u)$ and then in $x$ on the $p$-th powers gives, by \eqref{ball},
\[
 \|\mu_\Omega^{(m)}(\vf)\|_p\leq 2\|\mathcal B(\vf)\|_{L^p(\HH)}
 \lesssim\|\Omega\|_q\prod_{i=1}^m\|f_i\|_{p_i}.
\]
This proves \eqref{bound} on Schwartz tuples.

\proofdirection{Identification on the full product of Lebesgue spaces}
Let $X\coloneqq L^q(\Sph^{md-1})$, $\omega\coloneqq|\Omega|$, and $c_\omega\coloneqq\operatorname{Avg}(\omega)$. To dominate the ball integral on a common set of full measure for all $R>0$, we first estimate $A_{\omega,R}^{(m)}(\vec g)$ for nonnegative Schwartz functions $g_i$. The difference $\omega-c_\omega$ has mean zero and $\|\omega-c_\omega\|_X\leq2\|\Omega\|_X$. On each shell $2^{-l-1}R<|\vy|\leq2^{-l}R$ the constant kernel gives
\begin{align*}
 A_{1,R}^{(m)}(\vec g)(x)
 &\leq\frac{2^{md-1}}R\sum_{l=0}^\infty(2^{-l}R)^{1-md}
 \prod_{i=1}^m\int_{B(x,2^{-l}R)}g_i(v)\dd v\\
 &\leq2^{md-1}|B_{\R^d}(0,1)|^m\sum_{l=0}^\infty2^{-l}\prod_{i=1}^m Mg_i(x)
 =D_{m,d}\prod_{i=1}^m Mg_i(x),
\end{align*}
where $D_{m,d}\coloneqq2^{md}|B_{\R^d}(0,1)|^m$. For $0<a<b<\infty$, let $H_{a,b}\coloneqq L^2([a,b],\dd R/R)$. By \eqref{bound} on Schwartz functions, with $\kappa=\min(1,p)$,
\begin{align}
 \|A_{|\Omega|,R}^{(m)}(\vec g)\|_{L^p(H_{a,b})}^\kappa
 &\leq\|A_{\omega-c_\omega,R}^{(m)}(\vec g)\|_{L^p(H_{a,b})}^\kappa\notag\\
 &\quad+(D_{m,d}c_\omega)^\kappa[\log(b/a)]^{\kappa/2}\left\|\prod_{i=1}^m Mg_i\right\|_p^\kappa\notag\\
 &\lesssim_{a,b,X,\vec p}\|\Omega\|_X^\kappa\prod_{i=1}^m\|g_i\|_{p_i}^\kappa.\label{eq:absolute-radii}
\end{align}
Here H\"older's inequality with exponents $p_i/p$ and the maximal theorem apply since $p_i>1$ for every $i$. At $p_i=\infty$ we use $\|Mg_i\|_\infty\leq\|g_i\|_\infty$.

Fix $0\leq\varphi\in C_c^\infty(B(0,1))$ of integral one and write $\varphi_\delta(x)\coloneqq\delta^{-d}\varphi(x/\delta)$. For nonnegative $g_i\in L^{p_i}$ choose
\[
 g_i^{[j]}\coloneqq \min(g_i,j)\one_{B(0,j)},\qquad
 g_{i,j}\coloneqq\varphi_{\delta_j}*g_i^{[j]},\qquad
 \max_{1\leq i\leq m}\|g_{i,j}-g_i^{[j]}\|_1\leq 2^{-j}.
\]
Such $\delta_j\in(0,1/j)$ exist by $L^1$ approximation of the truncations. Summability gives $g_{i,j}\to g_i$ a.e., and $\|g_{i,j}\|_{p_i}\leq\|g_i\|_{p_i}$ even for $p_i=\infty$. Fatou on each ball, then on $[a,b]$ for the squares and on $\R^d$ for the $p$th powers, extends \eqref{eq:absolute-radii} to $\vec g$. Take $g_i=|f_i|$. For each $l\in\mathbb N$, monotonicity of the unnormalized integral gives, for all $0<R\leq l$,
\[
 R A_{\omega,R}^{(m)}(\vec g)(x)
 \leq l A_{\omega,l}^{(m)}(\vec g)(x)
 \leq \frac{2l}{\sqrt{\log 2}}\|A_{\omega,\cdot}^{(m)}(\vec g)(x)\|_{H_{l,2l}}.
\]
The countable intersection of the sets where the last norm is finite gives absolute convergence at every radius outside a single null set for $(\Omega,\vf)$.
For bounded complex $g_i$ of compact support, $\varphi_\delta*g_i$ obeys the same norm bounds and converges to $g_i$ at every Lebesgue point. For each fixed $x$ this gives convergence at $x-y_i$ for almost every $\vy$. Dominated convergence on each ball uses the integrable kernel and the uniform supremum bounds. Fatou in $R$ and $x$ gives
\[
 \|\mu_\Omega^{(m)}(\vec g)\|_p\leq \mathfrak N_{\vec p}(\Omega)\prod_{i=1}^m\|g_i\|_{p_i}.
\]
For general $f_i$ set $g_{i,j}(x)\coloneqq f_i(x)\one_{\{|x|\leq j,\,|f_i(x)|\leq j\}}$. On the spatial set just constructed the integrand is dominated in absolute value by that for $A_{\omega,R}^{(m)}(|f_1|,\ldots,|f_m|)(x)$. Thus $A_{\Omega,R}^{(m)}(\vec g_j)(x)\to A_{\Omega,R}^{(m)}(\vf)(x)$ for every $R>0$. Fatou's lemma in $\dd R/R$, followed by Fatou's lemma in $x$ for the $p$th powers, gives
\begin{align*}
 \|\mu_\Omega^{(m)}(\vf)\|_p
 &\leq\liminf_{j\to\infty}\|\mu_\Omega^{(m)}(\vec g_j)\|_p
 \leq\mathfrak N_{\vec p}(\Omega)\prod_{i=1}^m\|f_i\|_{p_i}\\
 &\leq C_q(\vec p)\|\Omega\|_q\prod_{i=1}^m\|f_i\|_{p_i}.
\end{align*}
Restriction to Schwartz tuples gives the reverse comparison of best constants. This proves \eqref{bound} on the full product.

\proofdirection{Necessity and the fixed-kernel assertion}
Fix $(q,\vec p)$. If some $p_i=1$, \eqref{singlefailure} gives a fixed bounded mean-zero kernel with $\mathfrak N_{\vec p}(\Omega)=\infty$. For $p=\infty$, the smooth odd kernel in \eqref{allinftyfail} has the same property. Suppose henceforth that $p_i>1$ for all $i$ and $p<\infty$. For $q=\infty$ every subset inequality is then strict.

For $q=1$ the fixed even kernel in \Propref{prop:balltests}\textup{(iii)} works for every finite $p$. For $1<q<\infty$, part \textup{(ii)} gives a fixed odd kernel for any violating subset, including equality. The varying families in \eqref{q1fail}, \eqref{strictsubsetfailure}, and \eqref{criticalfail} quantify the corresponding failures of uniform boundedness.

In each case normalize the fixed kernel by its $L^q$ norm. By \eqref{eq:testnorm}, for every $M>0$ there is a Schwartz tuple $\vf^{(M)}$ with
\[
 \|f_i^{(M)}\|_{p_i}=1\quad(i\in[m])
 \quad\text{and}\quad
 \|\mu_\Omega^{(m)}(\vf^{(M)})\|_p>M.
\]
Thus failure of \eqref{poly} excludes \textup{(i)}, while \textup{(ii)} implies \textup{(i)} by \eqref{bound}.
\end{proof}

\begin{proof}[Proof of \Remref{rem:hf}]
For $m=2$, \eqref{poly} reduces to the conditions in \Remref{rem:hf}. To see precisely what follows from \Fullcite[Theorem~6.2]{GHS}, let $1/p=1/p_1+1/p_2$ and take $\rho\in L^\infty(0,\infty)$. For Schwartz functions define
\begin{align*}
 P_x(r)&\coloneqq\int_{\Sph^{2d-1}}\Omega(\theta)f(x-r\theta_1)g(x-r\theta_2)\dd\sigma(\theta),\\
 T_{\Omega,\rho}(f,g)(x)&\coloneqq\int_0^\infty \rho(r)P_x(r)\frac{\dd r}{r},\qquad
 A_{e^t}(f,g)(x)=\int_{-\infty}^t e^{s-t}P_x(e^s)\dd s .
\end{align*}
Cancellation at zero and decay in at least one coordinate give $|P_x(r)|\lesssim_{x,f,g}\|\Omega\|_1\min(r,r^{-2})$. Extending $\rho$ by zero on $(-\infty,0]$, we have $\int_0^R|\rho(r)|^2\dd r\leq R\|\rho\|_\infty^2$. The two assertions of the cited theorem give finite Schwartz test norms for $T_{\Omega,\rho}$ in the following ranges, respectively.
\[
 \begin{array}{lll}
 4/3<q\leq\infty,& 2\leq p_1,p_2\leq\infty,&1\leq p\leq2,\\
 q=\infty,&1<p_1,p_2<\infty,&1/2<p<\infty .
 \end{array}
\]
To obtain uniformity, fix $\Omega$ and take the supremum of $\|T_{\Omega,\rho}(f,g)\|_p$ over Schwartz tests of norms at most one. This functional of $\rho$ has closed sublevel sets in $L^\infty$ by the estimate for $P_x$, dominated convergence and Fatou. It is homogeneous in modulus and subadditive to the power $\min(1,p)$. The Baire argument in \Lemref{lem:fixedprinciple} bounds it on the unit ball. The resulting supremum over $\|\rho\|_\infty\leq1$ has the same properties on mean-zero $L^q$, since convergence there implies convergence in $L^1$. The second Baire bound yields
\[
 \|T_{\Omega,\rho}(f,g)\|_p\lesssim\|\rho\|_\infty\|\Omega\|_q\|f\|_{p_1}\|g\|_{p_2}.
\]

On each $[j,j+1)$, $j\in\Z$, take the $L^2$-normalized Haar basis including the interval indicator. Let $h\coloneqq\sum_{\psi\in\mathcal E}\varepsilon_\psi\psi$ for any finite subset $\mathcal E$ of their union and independent random signs. For fixed $\mathcal E$ the absolute double integral is at most $\|h\|_\infty\int_\R|P_x(e^s)|\dd s<\infty$, since $\int_s^\infty e^{s-t}\dd t=1$. Thus Fubini gives
\begin{align*}
 \int_{\R}h(t)A_{e^t}(f,g)(x)\dd t
 &=T_{\Omega,\rho}(f,g)(x),&
 \rho(e^s)&\coloneqq\int_s^\infty e^{s-t}h(t)\dd t .
\end{align*}
Uniformity in $\mathcal E$ comes from the primitive $H_j(t)\coloneqq\int_j^t h(v)\dd v$ on $[j,j+1]$. At each level $\ell\geq0$, only the Haar interval of length $2^{-\ell}$ containing $t$ can contribute, with primitive of modulus at most $2^{-1-\ell/2}$. Including the indicator gives $\|H_j\|_\infty\leq C_H\coloneqq1+\sum_{\ell=0}^\infty 2^{-1-\ell/2}$. For $n\coloneqq\lfloor s\rfloor$ and $a_j\coloneqq\max(s,j)$, integration by parts gives
\begin{align*}
 \rho(e^s)&=\sum_{j=n}^\infty\left(\left[e^{s-t}H_j(t)\right]_{a_j}^{j+1}
    +\int_{a_j}^{j+1}e^{s-t}H_j(t)\dd t\right),\\
 |\rho(e^s)|&\leq 2C_H\sum_{j=n}^\infty e^{s-a_j}
 \leq 2C_H\big(1+(1-e^{-1})^{-1}\big)
\end{align*}
uniformly in $\mathcal E$ and the signs. For $a_\psi(x)\coloneqq\int_\R\psi(t)A_{e^t}(f,g)(x)\dd t$, Khintchine's inequality at exponent $p$, including $p<1$, gives
\[
 \int_{\R^d}\Big(\sum_{\psi\in\mathcal E}|a_\psi(x)|^2\Big)^{p/2}\dd x
 \lesssim_p \mathbb E\|T_{\Omega,\rho}(f,g)\|_p^p
 \lesssim \big(\|\Omega\|_q\|f\|_{p_1}\|g\|_{p_2}\big)^p .
\]
Since $|A_R|\lesssim_{x,f,g}\|\Omega\|_1\min(R,R^{-1})$, we have $A_{e^\cdot}(f,g)(x)\in L^2(\R)$. Exhausting the Haar basis, Parseval and monotone convergence give \eqref{eq:HF} on Schwartz tuples. The second row gives precisely the exponents in \Probref{prob:bounded}. The only mixed pairs in the first row are $(2,\infty)$ and $(\infty,2)$. Applying the Schwartz bound to $|\Omega|-\operatorname{Avg}(|\Omega|)$ gives \eqref{eq:absolute-radii} as above. Domination on each ball and Fatou's lemma then yield \eqref{eq:HF} on the full product. The other admissible mixed pairs follow from \Thmref{main}.
\end{proof}

\begin{proof}[Proof of \Remref{rem:qcritical}]
The singleton inequalities give $p_i>1$. For $|I|\geq2$ the denominator $|I|-\sum_{i\in I}1/p_i$ is then positive, and the inequality for $I$ is precisely $q>(|I|-1)/(|I|-\sum_{i\in I}1/p_i)$. This gives \eqref{eq:qcritical}. For $p\geq1$ every subset sum is at most one, whereas for $p<1$ the full sum exceeds one. The positive-part formula follows from the maximization in the proof of \Thmref{main}.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Theorem~\ref*{orliczmain}]{\texorpdfstring{Proof of \Thmref{orliczmain}}{Proof of Theorem~\ref*{orliczmain}}}
In part \textup{(A)} we apply \Propref{wide} and \Propref{rough} to each level of $|\Omega|$. The converse uses the equatorial and diagonal tests in \Propref{prop:balltests} and \Propref{lem:r19diagonal}. The same diagonal test with a prescribed rearrangement gives parts \textup{(B)} and \textup{(C)}.
\begin{proof}
To prove sufficiency in part \textup{(A)}, let $p_i>1$ for every $i$ and $1\leq p<\infty$. By monotonicity of the Luxemburg norms it suffices to consider $\alpha=\gamma(p)$. For bounded mean-zero $\omega$ and $N\in\mathbb N$, the reconstruction in the proof of \Thmref{main} and the triangle inequality in $L^p(\HH)$ give
\begin{align}
 \|\mathcal B(\vf,\omega)\|_{L^p(\HH)}
 &\leq\sum_{s=-\infty}^0\|\mathcal B_s(\vf,\omega)\|_{L^p(\HH)}
 +\left\|\sum_{s=1}^N\mathcal B_s(\vf,\omega)\right\|_{L^p(\HH)}\notag\\
 &\quad+\sum_{s=N+1}^\infty\|\mathcal B_s(\vf,\omega)\|_{L^p(\HH)}\notag\\
 &\lesssim\left[(1+N)^{\gamma(p)}\|\omega\|_1+2^{-c_{\vec p}N}\|\omega\|_\infty\right]\prod_{i=1}^m\|f_i\|_{p_i}.\label{eq:cutoff53}
\end{align}
In the last step we used \eqref{low} for $s\leq0$, \eqref{widegoal} for the whole band $1\leq s\leq N$, and \eqref{inftydecay} for the remaining tail. The constant absorbs the two geometric sums and is independent of $N$. By \eqref{ball}, this also bounds the original square function.

For $\|\Omega\|_{\Phi_{\gamma(p)}}=1$, let $g_0\coloneqq\Omega\one_{\{|\Omega|<2\}}$, $g_j\coloneqq\Omega\one_{\{2^j\leq|\Omega|<2^{j+1}\}}$ for $j\geq1$, and $\omega_j\coloneqq g_j-\operatorname{Avg}(g_j)$ for all $j\geq0$. Each level now satisfies the cancellation needed in \eqref{low}. Fatou in the definition of the Luxemburg norm as $\lambda\downarrow1$ gives
\[
 \sum_{j=0}^\infty (1+j)^{\gamma(p)}\|g_j\|_1
 \lesssim\int_{\Sph^{md-1}}\Phi_{\gamma(p)}(|\Omega(\theta)|)\dd\sigma(\theta)\leq1.
\]
Since averaging is contractive in $L^1$ and $L^\infty$ and $\operatorname{Avg}(\Omega)=0$, we obtain
\begin{equation}\label{ampLevels}
 \sum_{j=0}^\infty(1+j)^{\gamma(p)}\|\omega_j\|_1\lesssim1,\qquad
 \|\omega_j\|_\infty\lesssim2^j,\quad\text{and}\quad \sum_{j=0}^\infty\omega_j=\Omega\quad\text{in }L^1.
\end{equation}
Choose $N_j\coloneqq\lceil2(1+j)/c_{\vec p}\rceil$. Then $2^{-c_{\vec p}N_j}\|\omega_j\|_\infty\lesssim2^{-j}$. For every $J_0\in\mathbb N_0$, \eqref{eq:cutoff53} and \eqref{ampLevels} give
\begin{align*}
 \left\|\sum_{j=0}^{J_0}\mathcal B(\vf,\omega_j)\right\|_{L^p(\HH)}
 &\lesssim\sum_{j=0}^{J_0}\left[(1+j)^{\gamma(p)}\|\omega_j\|_1+2^{-j}\right]\prod_{i=1}^m\|f_i\|_{p_i}
 \lesssim\prod_{i=1}^m\|f_i\|_{p_i}.
\end{align*}
For Schwartz arguments the annular integrals converge at every $x,k,u$ by $L^1$ convergence of the kernels on the sphere. Fatou in $(k,u)$ and $x$, followed by \eqref{ball}, gives $\mathfrak N_{\vec p}(\Omega)\lesssim1$.
By homogeneity and monotonicity of the Luxemburg norms this proves \eqref{orliczgoal} for every $\alpha\geq\gamma(p)$. To extend \eqref{orliczgoal} to the full product, take $X=L^{\Phi_\alpha}(\Sph^{md-1})$ in \eqref{eq:absolute-radii}. Jensen's inequality for $\nu$ gives
\[
 \|\operatorname{Avg}(|\Omega|)\|_X\leq\|\Omega\|_X
 \quad\text{and}\quad
 \||\Omega|-\operatorname{Avg}(|\Omega|)\|_X\leq2\|\Omega\|_X.
\]
Since $X\hookrightarrow L^1(\sigma)$, the constant part is controlled by the product of maximal functions in the proof of \eqref{eq:absolute-radii}. The truncation and Fatou argument following \eqref{eq:absolute-radii} proves \eqref{orliczgoal} on the full product.

\proofdirection{Part (A). Necessity}
Since $\Phi_\alpha$ is a Young function and $\Phi_\alpha(t)\geq t$, the Luxemburg space is Banach and embeds in $L^1$. Its mean-zero subspace is closed by continuity of integration. Hence \Lemref{lem:fixedprinciple} makes the assertion for every fixed kernel equivalent to \eqref{orliczgoal}. The bounded kernels in \Propref{prop:balltests} exclude $p_i=1$ and $p=\infty$. For $1<p<\infty$, \eqref{eq:eqtestnorm} and \eqref{eq:eqtestorlicz} give
\[
 \frac{\mathfrak N_{\vec p}(\Omega^{\mathrm{eq}}_\epsilon)}{\|\Omega^{\mathrm{eq}}_\epsilon\|_{\Phi_\alpha}} \gtrsim_\alpha \frac{(\log(1/\epsilon))^{1/2}}{(1+\log(1/\epsilon))^\alpha} \longrightarrow\infty\quad(\alpha<1/2).
\]
For $p=1$ and $0<p<1$, we combine \eqref{eq:diagtestorlicz} with \eqref{eq:diagtest1} and \eqref{eq:diagtestweak} (with $r=p$), respectively. With the fixed tuple in \Propref{lem:r19diagonal} we obtain
\begin{align*}
 \frac{\|\mu_{\Omega^\Delta_\epsilon}^{(m)}(\vec f)\|_1}{\|\Omega^\Delta_\epsilon\|_{\Phi_\alpha}\prod_{i=1}^m\|f_i\|_{p_i}}
 &\gtrsim (\log(1/\epsilon))^{1-\alpha}\longrightarrow\infty\quad(\alpha<1),\\
 \frac{\|\mu_{\Omega^\Delta_\epsilon}^{(m)}(\vec f)\|_{p,\infty}}{\|\Omega^\Delta_\epsilon\|_{\Phi_\alpha}\prod_{i=1}^m\|f_i\|_{p_i}}
 &\gtrsim \frac{\epsilon^{-d(1/p-1)}}{(1+\log(1/\epsilon))^\alpha}\longrightarrow\infty.
\end{align*}
Since the strong norm dominates the weak quasi-norm, these tests exclude every case outside \eqref{orliczregion}. The contrapositive of \Lemref{lem:fixedprinciple} gives one kernel with infinite test norm in each excluded case. For $1<p<\infty$, the fixed equatorial example in \Secref{sec:sharpness} works simultaneously for $0\leq\alpha<1/2$.

\proofdirection{Part (B). Prescribed rearrangements}
Fix $p=1$ and $p_i>1$ for all $i$. Let $h\geq0$ be decreasing in $L^1(0,1)$ and let $J(h)$ be as in \eqref{eq:Jdef}. We first compare $J(h)$ with the Luxemburg norm for any $\Omega$ with $\Omega_\nu^*=h$ a.e. Write $s_{md}\coloneqq\sigma(\Sph^{md-1})$ and $\lambda_h\coloneqq\|h\|_{L\log L(0,1)}$. Equimeasurability gives
\[
 \int_{\Sph^{md-1}}\Phi_1(|\Omega(\theta)|/\lambda)\dd\sigma(\theta)
 =s_{md}\int_0^1\Phi_1(h(z)/\lambda)\dd z,\qquad \lambda>0.
\]
Since $\Phi_1(t/K)\leq K^{-1}\Phi_1(t)$ for $K\geq1$, scaling in both directions yields
\[
 \min(1,s_{md})\lambda_h\leq\|\Omega\|_{\Phi_1}\leq\max(1,s_{md})\lambda_h.
\]
If $g=h/\lambda$ satisfies $\int_0^1\Phi_1(g(z))\dd z\leq1$, split at $g(z)=z^{-1/2}$. Where $g(z)\geq z^{-1/2}$, $\log(e/z)\leq 3\log(e+g(z))$. Hence
\[
 \frac{J(h)}{\lambda}\leq3\int_0^1\Phi_1(g(z))\dd z+\int_0^1 z^{-1/2}\log(e/z)\dd z\leq9.
\]
Thus $J(h)\leq9\lambda_h$. Conversely, if $0<J(h)<\infty$, then $zh(z)\leq\int_0^z h(v)\dd v\leq J(h)$ and
\[
 \int_0^1\Phi_1\left(\frac{h(z)}{J(h)}\right)\dd z
 \leq\frac1{J(h)}\int_0^1 h(z)\log(e+1/z)\dd z\leq\log(e+1).
\]
Thus $\lambda_h\leq\log(e+1)J(h)$. As $J(h)=0$ forces $h=0$ a.e., $\|\Omega\|_{\Phi_1}\eqsim_{m,d}J(h)$ in $[0,\infty]$.

Choose $f$ once as in \Propref{lem:r19diagonal}. For each $h$, \eqref{r19loglower} applies to $\Omega_h$ in \eqref{r19kernel}, while part \textup{(A)} applies to every admissible kernel when $J(h)<\infty$. Thus
\begin{align*}
 J(h)&\lesssim_{m,d,\vec p}
 \frac{\|\mu_{\Omega_h}^{(m)}(f,\ldots,f)\|_1}{\prod_{i=1}^m\|f\|_{p_i}}
 \leq\mathfrak N_{\vec p}(\Omega_h)\\
 &\leq\sup_{\substack{\Omega\text{ satisfies }\eqref{mean}\\\Omega_\nu^*=h\ \mathrm{a.e.}}}\mathfrak N_{\vec p}(\Omega)
 \lesssim_{m,d,\vec p}J(h).
\end{align*}
For $J(h)=\infty$ the first inequality already gives divergence on the fixed tuple. This proves \eqref{r19rearrLone}.

Let $X\hookrightarrow L^1(\nu)$ be rearrangement-invariant. Suppose $\mathfrak N_{\vec p}(\Omega)\leq C_X\|\Omega\|_X$ for every mean-zero $\Omega\in X$. Given $\omega\in X$, take $h=\omega_\nu^*$. Then $\Omega_h\in X$ and
\[
 \|\omega\|_{L\log L(\nu)}=\lambda_h\lesssim J(h)
 \lesssim_{m,d,\vec p}\mathfrak N_{\vec p}(\Omega_h)
 \leq C_X\|\Omega_h\|_X=C_X\|\omega\|_X.
\]
Conversely, $X\hookrightarrow L\log L(\nu)$ and part \textup{(A)} give $\mathfrak N_{\vec p}(\Omega)\lesssim\|\Omega\|_{\Phi_1}\lesssim\|\Omega\|_X$ for every mean-zero $\Omega\in X$. This proves part \textup{(B)}.

\proofdirection{Part (C). Failure on a fixed tuple}
Part \textup{(C)} follows from the two fixed kernels in \Propref{lem:r19diagonal} evaluated on the same tuple $\vf=(f,\ldots,f)$. Since $\|\mu_{\Omega_1}^{(m)}(\vf)\|_1=\infty$, part \textup{(A)} with $p_i=m$ excludes $\Omega_1$ from $L\log L$. Since $\Phi_\alpha\leq\Phi_1$ for $0\leq\alpha<1$, this also proves the strict inclusion in \Remref{rem:sharp}. For the second kernel, $\mu_{\Omega_2}^{(m)}(\vf)\notin L^{r,\infty}$ for every $0<r<1$. This proves \Thmref{orliczmain}.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Corollary~\ref*{cor:qgrowth}]{\texorpdfstring{Proof of \Corref{cor:qgrowth}}{Proof of Corollary~\ref*{cor:qgrowth}}}
We use \eqref{orliczgoal} for the upper bound in part \textup{(i)} and \eqref{eq:cutoff53} for the upper bound in part \textup{(ii)}. The equatorial and diagonal tests give the reverse inequalities. For part \textup{(iii)} we apply \eqref{eq:criticalfamily50} to a largest critical subset.
\begin{proof}
Suppose first that $1\leq p<\infty$.
\proofdirection{Part (i). Upper bound}
Let $\delta\coloneqq q-1\in(0,1]$ and $\gamma\coloneqq\gamma(p)$ as in \eqref{orliczregion}. For $v\geq0$ and then $v=\log(e+t)$,
\begin{align*}
 v^\gamma e^{-\delta v}&\leq (\gamma/e)^\gamma\delta^{-\gamma},\\
 t[\log(e+t)]^\gamma&\lesssim_\gamma\delta^{-\gamma}(t+t^q),\qquad t\geq0.
\end{align*}
For $\|\Omega\|_q=1$, H\"older on the finite sphere gives $\|\Omega\|_1\leq\sigma(\Sph^{md-1})^{1-1/q}\lesssim_{m,d}1$ uniformly for $1<q\leq2$. Hence
\[
 \int_{\Sph^{md-1}}\Phi_\gamma(|\Omega(\theta)|)\dd\sigma(\theta) \lesssim_\gamma\delta^{-\gamma}(\|\Omega\|_1+\|\Omega\|_q^q) \lesssim_{m,d,\gamma}\delta^{-\gamma}.
\]
By convexity of $\Phi_\gamma$ and homogeneity of the Luxemburg norm,
\begin{equation}\label{orliczembedding}
 \|\Omega\|_{\Phi_\gamma}\lesssim_{m,d,\gamma}\delta^{-\gamma}\|\Omega\|_q.
\end{equation}
Therefore \eqref{orliczembedding} and \Thmref{orliczmain} yield
\begin{align}
 C_q(\vec p)&=\sup_{\substack{\|\Omega\|_q\leq1\\\Omega\text{ satisfies }\eqref{mean}}}\mathfrak N_{\vec p}(\Omega)\notag\\
 &\lesssim\sup_{\substack{\|\Omega\|_q\leq1\\\Omega\text{ satisfies }\eqref{mean}}}\|\Omega\|_{\Phi_\gamma}
 \lesssim\delta^{-\gamma}.\label{eq:growthupper}
\end{align}
\proofdirection{Part (i). Lower bound}
For both parts \textup{(i)} and \textup{(ii)}, take
\[
 (\Omega_\epsilon,\kappa)\coloneqq
 \begin{cases}
 (\Omega_\epsilon^{\mathrm{eq}},1), &1<p<\infty,\\
 (\Omega_\epsilon^\Delta,d(m-1)), &p=1.
 \end{cases}
\]
By \Propref{prop:balltests}\textup{(iii)}, \eqref{tubeR03}, and \eqref{eq:diagtest1}, these mean-zero kernels satisfy, for some fixed $\tau\in(0,1/2)$ and all $0<\epsilon\leq\tau$,
\[
 \|\Omega_\epsilon\|_1\leq A,\qquad \|\Omega_\epsilon\|_\infty\leq B\epsilon^{-\kappa},
 \qquad \mathfrak N_{\vec p}(\Omega_\epsilon)\gtrsim [\log(1/\epsilon)]^\gamma.
\]
Fix $C_0\coloneqq\log(1/\tau)$ and $\epsilon\coloneqq\exp(-C_0/\delta)$. Since $q=1+\delta$ and $0<\delta\leq1$,
\begin{align*}
 \|\Omega_\epsilon\|_q&\leq A^{1/q}B^{\delta/q}\epsilon^{-\kappa\delta/q}
 \lesssim \exp(\kappa C_0/q)\lesssim1,\\
 C_q(\vec p)&\geq\frac{\mathfrak N_{\vec p}(\Omega_\epsilon)}{\|\Omega_\epsilon\|_q}
 \gtrsim \delta^{-\gamma}.
\end{align*}
Together with \eqref{eq:growthupper}, this proves \eqref{qgrowth} uniformly for $1<q\leq2$.

\proofdirection{Part (ii). Joint mass and size bounds}
For $0<a\leq b<\infty$ set $L\coloneqq\log(e+b/a)$ and $N\coloneqq\lceil\log_2(e+b/a)/c_{\vec p}\rceil$. Every mean-zero $\Omega$ with $\|\Omega\|_1\leq a$ and $\|\Omega\|_\infty\leq b$ satisfies, by \eqref{ball} and \eqref{eq:cutoff53},
\[
 \mathfrak N_{\vec p}(\Omega)\lesssim(1+N)^\gamma a+2^{-c_{\vec p}N}b
 \lesssim aL^\gamma+\frac{b}{e+b/a}\lesssim aL^\gamma.
\]
For the converse take $\epsilon\coloneqq\tau(a/b)^{1/\kappa}$ and $\widetilde\Omega\coloneqq c_0a\Omega_\epsilon$ with $c_0\coloneqq\min\{1/A,\tau^\kappa/B\}$. The rescaling preserves cancellation and gives
\begin{align*}
 \|\widetilde\Omega\|_1&\leq c_0aA\leq a,\qquad
 \|\widetilde\Omega\|_\infty\leq c_0 B\tau^{-\kappa} b\leq b,\\
 \mathfrak N_{\vec p}(\widetilde\Omega)&\gtrsim
 a[\log(1/\tau)+\kappa^{-1}\log(b/a)]^\gamma\gtrsim aL^\gamma.
\end{align*}
This proves \eqref{eq:massheight49} with constants independent of $a,b$.
\Needspace{12\baselineskip}
\proofdirection{Part (iii). Lower bound as $q\downarrow q_*>1$}
Suppose $0<p<1$. By \eqref{eq:qcritical},
\[
 q_*=\max_{\substack{I\subseteq[m]\\|I|\geq2}}
 \frac{|I|-1}{|I|-\sum_{i\in I}1/p_i}>1.
\]
Each maximizing set $I$ gives equality in \eqref{eqface} at $q_*$. The power in \eqref{criticalfail} is
\[
 \sum_{i\in I}\frac1{p_i}-\frac1{q_*}=|I|(1-1/q_*).
\]
It increases with $|I|$. Choose a maximizing set $I_*$ of largest cardinality $k_*$.

For $\delta\coloneqq q-q_*>0$, take $N\coloneqq\lfloor\delta^{-1}\rfloor$. Choose $0<\delta_0<1/2$ such that \eqref{eq:criticalfamily50} applies for $0<\delta<\delta_0$. Then
\[
 (2\delta)^{-1}\leq N\leq\delta^{-1}
 \quad\text{and}\quad q_*<q\leq q_*+1/N.
\]
The lower bound in \eqref{eq:finitegrowth50} follows from \eqref{eq:criticalfamily50} with critical exponent $q_*$ and $\widetilde q=q$. The kernel constructed at $q_*$ satisfies $\|\Omega_N\|_q\lesssim1$. With the same tuple as in \eqref{criticalfail},
\[
 C_q(\vec p)\geq\frac{\mathfrak N_{\vec p}(\Omega_N)}{\|\Omega_N\|_q}
 \gtrsim N^{k_*(1-1/q_*)}\gtrsim(q-q_*)^{-k_*(1-1/q_*)}.
\]
The kernel and tuple may vary with $q$ through $N$. This proves the lower bound \eqref{eq:finitegrowth50} and completes the proof of \Corref{cor:qgrowth}.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:interp}]{\texorpdfstring{Proof of \Lemref{lem:interp}}{Proof of Lemma~\ref*{lem:interp}}}\label{subsec:interp}
\begin{proof}
We apply the strip inequality to a scalar pairing before taking the spatial quasi-norm. This permits $r_t<1$.
Assume $\mathcal K\ne\{0\}$ and normalize the nonzero arguments by $\|g_i\|_{b_{i,t}}=1$. For $b_{i,t}<\infty$ and $0\leq\Re z\leq1$, define
\[
 g_{i,z}\coloneqq\frac{g_i}{|g_i|}|g_i|^{b_{i,t}((1-z)/b_{i,0}+z/b_{i,1})},
\]
on $\{g_i\ne0\}$ and set it to zero elsewhere. If $b_{i,t}=\infty$, both endpoint exponents are infinite and we take $g_{i,z}=g_i$. Thus $g_{i,t}=g_i$ and $\|g_{i,j+\mathrm i\tau}\|_{b_{i,j}}=1$ for $j=0,1$ and $\tau\in\R$.

Choose representatives for the images under $V$ of the finitely many tuples of indicators in the simple functions. Their multilinear expansion defines $V((g_{i,z})_i)(x)$ on one common set of full measure and represents the given operator for each $z$. For a measurable unit vector field $v(x)\in\mathcal K$, with the pairing linear in the first entry, set
\[
 F(z,x)\coloneqq\langle V((g_{i,z})_i)(x),v(x)\rangle.
\]
This is jointly measurable and, for a.e. $x$, a finite sum of exponentials in $z$ with real exponents. Write $(1-t)\omega_0$ and $t\omega_1$ for the two strip harmonic measures at $t$, where $\omega_0,\omega_1$ are probability measures on $\R$. Define
\[
 G_j(x)\coloneqq\exp\left(\int_{\R}\log|F(j+\mathrm{i}\tau,x)|\dd\omega_j(\tau)\right),\qquad j=0,1.
\]
The scalar function $F(\cdot,x)$ is bounded on the strip and continuous up to its edges. Hirschman's inequality \Fullcite[Lemma~1.2]{GM} therefore gives $|F(t,x)|\leq G_0(x)^{1-t}G_1(x)^t$. At zeros one may first use the bounded subharmonic function $\log(|F|+\varepsilon)$ and then let $\varepsilon\downarrow0$. Jensen's inequality and Tonelli give
\[
 \int_{\R^d} G_j(x)^{r_j}\dd x\leq\int_{\R}\int_{\R^d}|F(j+\mathrm{i}\tau,x)|^{r_j}\dd x\dd\omega_j(\tau)\leq A_j^{r_j}.
\]
The interpolation identity implies that $(1-t)r_t/r_0+tr_t/r_1=1$, and both terms are positive. Thus H\"older's inequality, now at conjugate exponents greater than one, gives
\begin{align*}
 \int_{\R^d}|F(t,x)|^{r_t}\dd x
 &\leq\int_{\R^d}G_0(x)^{(1-t)r_t}G_1(x)^{tr_t}\dd x\\
 &\leq\left(\int_{\R^d}G_0(x)^{r_0}\dd x\right)^{(1-t)r_t/r_0}
 \left(\int_{\R^d}G_1(x)^{r_1}\dd x\right)^{tr_t/r_1}\\
 &\leq A_0^{(1-t)r_t}A_1^{tr_t}.
\end{align*}
Take $v(x)=V(\vec g)(x)/\|V(\vec g)(x)\|_{\mathcal K}$ where $V(\vec g)(x)\ne0$ and a fixed unit vector elsewhere. Then $|F(t,x)|=\|V(\vec g)(x)\|_{\mathcal K}$ a.e. Homogeneity proves \Lemref{lem:interp}.
\end{proof}

\Needspace{14\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:fixedprinciple}]{\texorpdfstring{Proof of \Lemref{lem:fixedprinciple}}{Proof of Lemma~\ref*{lem:fixedprinciple}}}\label{subsec:fixed}
\begin{proof}
For a fixed Schwartz tuple let $P_x(t,\theta)\coloneqq\prod_{i=1}^m f_i(x-t\theta_i)$. Uniformly in $\theta$ the mean value theorem gives $|P_x(t,\theta)-P_x(0,\theta)|\lesssim_{\vf} t$ for $0<t\leq1$. Since some $|\theta_i|\geq m^{-1/2}$, we have $|P_x(t,\theta)|\lesssim_{x,\vf}t^{-2}$ for $t\geq1$. Cancellation on small balls and absolute integration on large balls give
\[
 |A_{\Omega,R}^{(m)}(\vf)(x)|
 \lesssim_{x,\vf}\|\Omega\|_1\min(R,R^{-1}),\qquad
 \int_0^\infty\min(R,R^{-1})^2\frac{\dd R}{R}=1.
\]
For $\Omega_j\to\Omega$ in $X$, it follows that
\[
 \left|\mu_{\Omega_j}^{(m)}(\vf)(x)-\mu_\Omega^{(m)}(\vf)(x)\right|
 \leq\mu_{\Omega_j-\Omega}^{(m)}(\vf)(x)\lesssim_{x,\vf}\|\Omega_j-\Omega\|_1\longrightarrow0.
\]
The $L^p$ quasi-norm is lower semicontinuous by Fatou for $p<\infty$. For $p=\infty$ the bound by each essential supremum holds off a countable union of null sets and passes to the lower limit. The supremum over the normalized tests in \eqref{eq:testnorm} preserves lower semicontinuity. Thus $\mathfrak N\coloneqq\mathfrak N_{\vec p}$ has closed sublevel sets. It is homogeneous in modulus and subadditive to the power $\kappa\coloneqq\min(1,p)$ by the radial triangle inequality.

Only these properties and finiteness on a Banach space enter the following argument. The sets
\[
 X_l\coloneqq\{\Omega\in X:\mathfrak N(\Omega)\leq l\},\qquad l\in\mathbb N,
\]
are closed. By hypothesis $X=\bigcup_{l\geq1}X_l$. Since $X$ is complete, the Baire category theorem gives $B_X(\Omega_0,r)\subseteq X_l$ for some $l$, $\Omega_0\in X_l$, and $r>0$. For $\|h\|_X<r$,
\[
 \mathfrak N(h)^\kappa\leq\mathfrak N(\Omega_0+h)^\kappa+\mathfrak N(\Omega_0)^\kappa\leq 2l^\kappa.
\]
For $h\ne0$, the bound on $B_X(0,r)$ applied to $rh/(2\|h\|_X)$ and homogeneity give
\[
 \mathfrak N(h)\leq\frac{2\|h\|_X}{r}\,(2l^\kappa)^{1/\kappa} \lesssim_{r,l,p}\|h\|_X.
\]
This proves \eqref{eq:fixedprinciple}. In particular, failure of a uniform estimate forces $\mathfrak N_{\vec p}(\Omega)=\infty$ for some $\Omega\in X$. The normalized test tuples in this supremum may vary.
\end{proof}

\Needspace{8\baselineskip}
\section[Proof of Proposition~\ref*{wide}]{\texorpdfstring{Proof of \Propref{wide}}{Proof of Proposition~\ref*{wide}}}\label{sec:critical}
\label{sec:wide}
We prove \Propref{wide} by pairing each of the $m$ terms in a telescoping sum with one dual sequence. For two finite square exponents, \Lemref{lem:wideLP} and \Lemref{lem:twofinite} give the factor $(1+N)^{1/2}$. If either exponent is infinite, the translated square masses in \Lemref{lem:localmass} and the embeddings in \Lemref{lem:embedding} yield the same power for $p>1$ and the power $1$ for $p=1$.

\proofdirection{Telescoping the band}
Throughout, $1<p_j\leq\infty$ for $j\in[m]$, $0<1/p=\sum_{j=1}^m1/p_j\leq1$, and $\Omega\in L^1(\Sph^{md-1})$. For $k\in\Z$ and $N\in\mathbb N$, write
\[
 L_kh\coloneqq 2^{-kd}\check\chi(2^{-k}\,\cdot\,)*h,\qquad
 W_{k,N}\coloneqq L_{k-N}-L_k,\qquad\text{and}\qquad \lambda_k\coloneqq2^{k-N}.
\]
By \eqref{joint},
\begin{equation}\label{wideTel}
 \sum_{s=1}^N b_{s,u}(2^k\vec\xi)=
 \left(\prod_{i=1}^m\chi(2^{k-N}\xi_i)-\prod_{i=1}^m\chi(2^k\xi_i)\right)\widehat K_u(2^k\vec\xi).
\end{equation}
In \eqref{wideTel} the product difference expands as in \eqref{eq:producttel28}. Fix $i\in[m]$ and $f_j\in L^{p_j}(\R^d)$ for every $j$. The projected functions for this term are
\[
 h_{i,k}\coloneqq W_{k,N}f_i\quad\text{and}\quad h_{j,k}\coloneqq\begin{cases}L_{k-N}f_j,&1\leq j<i,\\L_kf_j,&i<j\leq m.\end{cases}
\]
Writing $J\coloneqq[1/2,2]$, the corresponding term at radius $2^ku$ is
\[
 S_{i,k,u}(x)\coloneqq\int_{\Sph^{md-1}}\frac{\Omega(\theta)}u
 \int_{u/2}^{u}\prod_{j=1}^m h_{j,k}(x-2^k\tau\theta_j)\dd\tau\dd\sigma(\theta).
\]
Write $\kappa_{j,k}$ for the Schwartz kernel of the projection $f_j\mapsto h_{j,k}$ in this term. The convolution formula in \Subsecref{subsec:keypropositions} and polar coordinates give
\[
 \left[\sum_{s=1}^N\mathcal B_s(\vf)\right]_{k,u}=\sum_{i=1}^m S_{i,k,u}.
\]
Indeed, at fixed $k,N$, the absolute convolution for the $i$th term is at most
$\tfrac12\|\Omega\|_1\prod_{j=1}^m(\|\kappa_{j,k}\|_{p_j'}\|f_j\|_{p_j})$, justifying Fubini also when $p_j=\infty$.

\proofdirection{The two square factors}
Let $\mathcal F\subsetneq\Z$ be finite. Write $H=L^2([1,2],\dd u/u)$ and $\HH=\ell^2(\Z,H)$. The factor $\varphi_\tau(u)\coloneqq u^{-1}\one_{\{u/2<\tau\leq u\}}$ satisfies
\[
 \|\varphi_\tau\|_H^2
 =\int_{\max(1,\tau)}^{\min(2,2\tau)}u^{-3}\dd u\leq3/8\qquad(\tau\in J).
\]
Thus for each $k$, Minkowski's inequality in $L^p(H)$ and H\"older's inequality in $x$ give
\[
 \|S_{i,k,\cdot}\|_{L^p(H)}
 \leq\sqrt{3/8}\,|J|\|\Omega\|_1\prod_{j=1}^m\|h_{j,k}\|_{p_j}
 \lesssim\|\Omega\|_1\prod_{j=1}^m\|f_j\|_{p_j}.
\]
Choose a real even $\widetilde\chi\in C_c^\infty(\R^d)$ equal to one on $|\xi|\leq2m$, and let $\widetilde L_{k-N}$ have symbol $\widetilde\chi(\lambda_k\xi)$. For $g\in L^{p'}(\HH)$ of norm at most one, supported on the indices in $\mathcal F$, set
\begin{equation}\label{Gkproj}
 g^\sharp_{k,u}\coloneqq\begin{cases}g_{k,u},&p>1,\\\widetilde L_{k-N}g_{k,u},&p=1,\end{cases}\quad\text{and}\quad
 G_k\coloneqq\|g^\sharp_{k,\cdot}\|_H.
\end{equation}
Here $\widetilde L_{k-N}$ acts in $x$ on the $H$-valued function $g_{k,\cdot}$, with $p'=\infty$ at $p=1$. We claim that
\begin{align}
 &\left|\sum_{k\in\mathcal F}\int_{\R^d}\int_1^2 S_{i,k,u}(x)g_{k,u}(x)\frac{\dd u}{u}\dd x\right|\notag\\
 &\quad\leq\sqrt{3/8}\int_{\Sph^{md-1}}|\Omega(\theta)|\sum_{k\in\mathcal F}\int_J\int_{\R^d}
 G_k(x)\prod_{j=1}^m|h_{j,k}(x-2^k\tau\theta_j)|\dd x\dd\tau\dd\sigma(\theta).\label{widepair}
\end{align}
Write $Q_k(z)\in\mathcal D(\lambda_k)$ for the half-open dyadic cube containing $z$. The square factors $|W_{k,N}f_i|$ and $G_k$ have spatial exponents $p_i$ and $p'$. All other projection lengths are at least $\lambda_k$. The next seven lemmas have constants depending only on $m,d$, the displayed exponents, the fixed cutoffs and any prescribed length bounds. They are uniform in $\mathcal F$, in $N$ apart from the indicated powers, and in the directions under the stated length bounds.
\begin{lemma}[Wide-band square estimates]\label{lem:wideLP}
For $1<b<\infty$,
\begin{equation}\label{wideLP}
 \left\|\left(\sum_{k\in\Z}|W_{k,N}h|^2\right)^{1/2}\right\|_b
 \lesssim_b (1+N)^{1/2}\|h\|_b.
\end{equation}
If $\|h\|_\infty\leq1$ and $H_k\coloneqq |W_{k,N}h|$, then $\sup_{k\in\Z}\|H_k\|_\infty\lesssim1$, and for every cube $Q$ and $1<b<\infty$,
\begin{equation}\label{mixedwidecar}
 \left\|\left(\sum_{\substack{k\in\Z\\2^k\leq\ell_Q}}H_k^2\right)^{1/2}\right\|_{L^b(Q)}\lesssim_b(1+N)^{1/2}|Q|^{1/b}.
\end{equation}
\end{lemma}

When both square exponents are finite we use directional averages.
For $v\in\R^d\setminus\{0\}$ define the directional Hardy--Littlewood maximal operator by
\[
 M_vh(x)\coloneqq\sup_{R>0}\frac1{2R}\int_{-R}^{R}|h(x-tv)|\dd t.
\]
Set $M_0h=|h|$. Its $L^b$ constants are independent of $v$ for $1<b<\infty$, by rotation, rescaling, and Fubini. In the next two lemmas let $\mathcal F\subsetneq\Z$ be finite, $t_k>0$ for $k\in\mathcal F$, and $J_0$ be a finite set of auxiliary indices. We use the same radial interval $J=[1/2,2]$. For nonnegative $F_j\in L^{r_j}(\R^d)$ and fixed $v_j\in\R^d$, define the translated weights by
\[
 \widetilde F_{j,k}(x,t)\coloneqq F_j(x-t_ktv_j),\qquad j\in J_0,\quad (x,t)\in\R^d\times J.
\]
An empty product is one, an empty sum is zero, and a factor with exponent zero is interpreted as one.
\begin{lemma}[Radial averaging with one square factor]\label{lem:radialweighted}
Let $2\leq b<\infty$, $1<r_j<\infty$, and $\gamma_j\geq0$ for $j\in J_0$, with $2/b+\sum_{j\in J_0}\gamma_j/r_j=1$. For $(U_k)_{k\in\mathcal F}\in L^b(\ell^2)$ and a fixed vector $v\in\R^d$,
\begin{equation}\label{radialweighted}
 \sum_{k\in\mathcal F}\int_J\int_{\R^d} |U_k(x-t_ktv)|^2\prod_{j\in J_0}\widetilde F_{j,k}(x,t)^{\gamma_j}\dd x\dd t
 \lesssim \left\|(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}\right\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^{\gamma_j}.
\end{equation}
The constant is independent of the scales and directions.
\end{lemma}
The following consequence of \Lemref{lem:radialweighted} is the estimate needed when both square exponents are finite.
\begin{lemma}[Radial pairing with two finite exponents]\label{lem:twofinite}
Let $1<a,b<\infty$ and $1<r_j<\infty$ for $j\in J_0$, with $1/a+1/b+\sum_{j\in J_0}1/r_j=1$. For $U\in L^a(\ell^2)$, $V\in L^b(\ell^2)$, and fixed directions $v,w\in\R^d$, write $\widetilde U_k(x,t)=U_k(x-t_ktv)$ and $\widetilde V_k(x,t)=V_k(x-t_ktw)$. Then
\begin{equation}\label{twofinite}
 \sum_{k\in\mathcal F}\int_J\int_{\R^d} |\widetilde U_k\widetilde V_k|\prod_{j\in J_0}\widetilde F_{j,k}\dd x\dd t
 \lesssim \left\|(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}\right\|_a
 \left\|(\sum_{k\in\mathcal F}|V_k|^2)^{1/2}\right\|_b\prod_{j\in J_0}\|F_j\|_{r_j}.
\end{equation}
\end{lemma}
At $p=1$ the projected test in \eqref{Gkproj} has a local square bound at length $\lambda_k=2^{k-N}$.
\begin{lemma}[Local square norm of the projected test sequence]\label{lem:localG}
At $p=1$, for the projected test sequence in \eqref{Gkproj}, if $\|g\|_{L^\infty(\HH)}\leq1$, then for every cube $Q$ and $1<r<\infty$,
\begin{equation}\label{localG}
 \sup_{k\in\mathcal F}\|G_k\|_\infty\lesssim1\quad\text{and}\quad
 \left\|(\sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_Q}} G_k^2)^{1/2}\right\|_{L^r(Q)}\lesssim_r |Q|^{1/r}.
\end{equation}
\end{lemma}
In the next three lemmas $D_k$ denotes either the normalized $G_k$ of \Lemref{lem:localG} or the normalized $H_k$ of \Lemref{lem:wideLP}. For fixed vectors $a,c$ of bounded length and $w\geq0$, define
\begin{equation}\label{eq:shiftmass76}
 A_{k,w}(z)\coloneqq\int_J D_k(z+2^ktc)^2 w(z-2^kta)\dd t\quad\text{and}\quad A_k\coloneqq A_{k,1}.
\end{equation}
\begin{lemma}[Translated local square mass]\label{lem:localmass}
For either normalized square sequence $D_k$ and every cube $Q$,
\begin{equation}\label{carunweighted}
 \sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_Q}}\int_Q A_k(z)\dd z\lesssim (1+N)|Q|.
\end{equation}
If $1<b<r<\infty$ and $w\in L^r$, $w\geq0$, then
\begin{align}
 \sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_Q}}\int_Q A_{k,w}(z)\dd z&\lesssim_b(1+N)|Q|\operatorname*{ess\,inf}_Q W,\label{carweighted}\\
 W&\coloneqq[M((M_{a+c}w)^b)]^{1/b}+M(M_a w),\notag\\
 \|W\|_r&\lesssim_{b,r}\|w\|_r.\notag
\end{align}
Constants are uniform in $N$ and in the directions subject to a fixed bound for $|a|+|c|$.
\end{lemma}
The translated square-mass estimates \eqref{carunweighted} and \eqref{carweighted} imply the following dyadic embeddings. The essential infimum allows the low-pass projections to be controlled by maximal functions throughout each cube.
\begin{lemma}[Dyadic embeddings of the translated square mass]\label{lem:embedding}
For $F\geq0$ set $F_k(z)\coloneqq\operatorname*{ess\,inf}_{Q_k(z)} F$, where $\ell_{Q_k(z)}=\lambda_k=2^{k-N}$. If $1<u\leq2$ and $F\in L^u(\R^d)$, then
\begin{equation}\label{embedlow}
 \left\|(\sum_{k\in\mathcal F} F_k^2 A_k)^{1/2}\right\|_u\lesssim (1+N)^{1/2}\|F\|_u.
\end{equation}
If $2<u<\infty$, $F\in L^u(\R^d)$, and $0\leq w\in L^r(\R^d)$ with $r=(u/2)'$, then
\begin{equation}\label{embedhigh}
 \sum_{k\in\mathcal F}\int_{\R^d} F_k^2 A_{k,w}\dd z\lesssim_u (1+N)\|F\|_u^2\|w\|_r.
\end{equation}
In addition, for $F\in L^1(\R^d)$, $F\geq0$,
\begin{equation}\label{eq:embedLone}
 \sum_{k\in\mathcal F}\int_{\R^d} F_k(z)A_k(z)\dd z\lesssim(1+N)\|F\|_1.
\end{equation}
\end{lemma}
With exactly one finite square exponent, the remaining weight has its conjugate exponent.
\begin{lemma}[Radial pairing with one bounded square sequence]\label{lem:oneinfty}
Let $D_k$ be as in \Lemref{lem:localmass}, $1<t<\infty$, $S_U\coloneqq(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}\in L^t(\R^d)$, and $F\geq0$ in $L^{t'}(\R^d)$. Write $F_k$ as in \Lemref{lem:embedding}. For fixed vectors $v,w_0,v_0$ of bounded length,
\begin{equation}\label{oneinfty}
 \sum_{k\in\mathcal F}\int_J\int_{\R^d} |U_k(x-2^k\tau v)|D_k(x-2^k\tau w_0)F_k(x-2^k\tau v_0)\dd x\dd\tau
 \lesssim (1+N)^{1/2}\|S_U\|_t\|F\|_{t'}.
\end{equation}
\end{lemma}
\Needspace{6\baselineskip}
\begin{proof}[Proof of \Propref{wide}]
To project the dual sequence, we first note that each $\widehat\kappa_{j,k}$ is supported in $|\xi|\leq2/\lambda_k$. Thus for arbitrary shifts $a_j,z_j\in\R^d$, the Schwartz product $\prod_{j=1}^m\kappa_{j,k}(\cdot-a_j-z_j)$ has Fourier support in $|\xi|\leq2m/\lambda_k$ and is reproduced by $\widetilde L_{k-N}$. Integrating against $\prod_{j=1}^m f_j(z_j)\dd\vec z$ on $\R^{md}$ yields
\[
 \widetilde L_{k-N}\left(\prod_{j=1}^m h_{j,k}(\cdot-a_j)\right)
 =\prod_{j=1}^m h_{j,k}(\cdot-a_j).
\]
The absolute integral is bounded by $\|\check{\widetilde\chi}\|_1\prod_{j=1}^m(\|\kappa_{j,k}\|_{p_j'}\|f_j\|_{p_j})$. In particular, $\widetilde L_{k-N}S_{i,k,u}=S_{i,k,u}$. Evenness of the projection kernel for $p=1$ and \eqref{Gkproj} for $p>1$ give
\begin{align*}
 \int_{\R^d}\int_1^2 S_{i,k,u}g_{k,u}\frac{\dd u}{u}\dd x
 &=\int_{\R^d}\int_1^2 S_{i,k,u}g^\sharp_{k,u}\frac{\dd u}{u}\dd x,\\
 \left|\int_1^2\varphi_\tau(u)g^\sharp_{k,u}(x)\frac{\dd u}{u}\right|
 &\leq\sqrt{3/8}\,G_k(x).
\end{align*}
Here the pairing with the even kernel is justified by H\"older in $x$ and Young's inequality in $L^p(H)$. Since $\|G_k\|_{p'}\lesssim1$, the absolute integral after expanding $S_{i,k,u}$ is at most
$\sqrt{3/8}\,|J|\|\Omega\|_1\|G_k\|_{p'}\prod_{j=1}^m\|h_{j,k}\|_{p_j}$.
Fubini and the last two formulas prove \eqref{widepair}. For fixed $\theta\in\Sph^{md-1}$ it remains to bound
\[
 \mathcal I_i(\theta)\coloneqq\sum_{k\in\mathcal F}\int_J\int_{\R^d}
 G_k(x)\prod_{j=1}^m |h_{j,k}(x-2^k\tau\theta_j)|\dd x\dd\tau.
\]

\proofdirection{Control of the low-pass factors}
For $j\in[m]\setminus\{i\}$ the projection length $a\in\{\lambda_k,2^k\}$ satisfies $a\geq\lambda_k$. We use the bound
\begin{equation}\label{eq:wideinf}
 |h_{j,k}(z)|\lesssim\operatorname*{ess\,inf}_{Q_k(z)} Mf_j,
\end{equation}
where $Q_k(z)$ has side $\lambda_k$. Indeed, $B(z,2^la)\subseteq B(z',(1+\sqrt d)2^la)$ for $z'\in Q_k(z)$ and $l\geq0$. The Schwartz bound with $A>d$ gives
\[
 |h_{j,k}(z)|\lesssim_A\sum_{l=0}^\infty
 2^{-l(A-d)}\av_{B(z,2^la)}|f_j(y)|\dd y\lesssim_{A,d} Mf_j(z').
\]
This proves \eqref{eq:wideinf}, in particular $|h_{j,k}|\lesssim\|f_j\|_\infty$ if $p_j=\infty$. We may assume all $\|f_j\|_{p_j}>0$. Write
\[
 J_f\coloneqq\{j\in[m]\setminus\{i\}:p_j<\infty\},\qquad
 J_\infty\coloneqq[m]\setminus(J_f\cup\{i\}),\qquad
 \frac1{p_i}+\frac1{p'}+\sum_{j\in J_f}\frac1{p_j}=1.
\]

\smallskip\noindent\textit{Case 1. $p>1$ and $p_i<\infty$.}
In \Lemref{lem:twofinite} take $(a,b)=(p_i,p')$, $U_k=W_{k,N}f_i$, $V_k=G_k$, and $F_j=Mf_j$ with $r_j=p_j$ for $j\in J_f$. The respective directions are $\theta_i$, $0$, and $\theta_j$, with $t_k=2^k$. Since $|h_{j,k}|\lesssim Mf_j$ for $j\ne i$, the maximal theorem and \eqref{wideLP} give
\begin{align*}
 \mathcal I_i(\theta)
 &\lesssim \left\|\left(\sum_{k\in\mathcal F}|W_{k,N} f_i|^2\right)^{1/2}\right\|_{p_i}
 \|g\|_{L^{p'}(\HH)}\prod_{j\in[m]\setminus\{i\}}\|f_j\|_{p_j}\\
 &\lesssim (1+N)^{1/2}\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}

\proofdirection{A common reduction for the infinite exponents}
In the remaining cases $1/p_i+1/p'<1$. Write $1/\rho\coloneqq\sum_{j\in J_f}1/p_j$. Thus $J_f\ne\varnothing$ and $1\leq\rho<\infty$. For $j\in J_f$ set
\[
 \eta_j\coloneqq\rho/p_j,\qquad F_j\coloneqq(Mf_j)^{1/\eta_j},\qquad
 F_{j,k}(z)\coloneqq\operatorname*{ess\,inf}_{Q_k(z)}F_j.
\]
By \eqref{eq:wideinf}, $|h_{j,k}|\lesssim F_{j,k}^{\eta_j}$, with
$\|F_j\|_\rho^{\eta_j}=\|Mf_j\|_{p_j}\lesssim\|f_j\|_{p_j}$. For $p_i=\infty$ take
$d_i\coloneqq\|f_i\|_\infty$ and $H_k\coloneqq|W_{k,N}(f_i/d_i)|$. For $p_i<\infty$ set $d_i\coloneqq1$. With counting measure on $\mathcal F$, write
\[
 \dd\pi(k,x,\tau)\coloneqq d_i^{-1}|W_{k,N} f_i(x-2^k\tau\theta_i)|G_k(x)\dd x\dd\tau
 \quad\text{on }\mathcal F\times\R^d\times J.
\]
Since $\sum_{j\in J_f}\eta_j=1$, H\"older with respect to this single measure gives
\begin{align*}
 I_j&\coloneqq\int_{\mathcal F\times\R^d\times J} F_{j,k}(x-2^k\tau\theta_j)\dd\pi(k,x,\tau)\qquad(j\in J_f),\\
 \mathcal I_i(\theta)&\lesssim d_i\prod_{j\in J_\infty}\|f_j\|_\infty
 \prod_{j\in J_f} I_j^{\eta_j}.
\end{align*}
For a singleton $J_f$ the H\"older step is an equality.

\smallskip\noindent\textit{Case 2. Exactly one of $p_i,p'$ is infinite.}
Here $\rho=t'>1$ for the finite exponent $t$. In \eqref{oneinfty} the choices $F=F_j$ and $v_0=\theta_j$ give $I_j$ with
\[
\begin{array}{c|cccc}
 & D_k & U_k & t & (v,w_0)\\ \hline
 p>1,\ p_i=\infty & H_k & G_k & p' & (0,\theta_i)\\
 p=1,\ p_i<\infty & G_k & W_{k,N}f_i & p_i & (\theta_i,0).
\end{array}
\]
Writing $S_U=(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}$, we obtain from \Lemref{lem:oneinfty} and \eqref{wideLP}
\begin{align*}
 I_j&\lesssim(1+N)^{1/2}\|S_U\|_t\|F_j\|_\rho,\\
 d_i\|S_U\|_t&\lesssim\begin{cases}
 \|f_i\|_\infty\|g\|_{L^{p'}(\HH)},&p>1,\\
 (1+N)^{1/2}\|f_i\|_{p_i},&p=1,
 \end{cases}\\
 \mathcal I_i(\theta)&\lesssim d_i(1+N)^{1/2}\|S_U\|_t
 \prod_{j\in[m]\setminus\{i\}}\|f_j\|_{p_j}\\
 &\lesssim(1+N)^{\gamma(p)}\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}

\smallskip\noindent\textit{Case 3. $p=1$ and $p_i=\infty$.}
Here $\rho=1$. In $I_j$ the substitution $z=x-2^k\tau\theta_j$ gives the common weight $F_{j,k}(z)$ for the two translated squares. The weight stays inside both sums when we use Cauchy--Schwarz. The two masses are
\begin{align*}
 A_k^{(1)}(z)&\coloneqq\int_J H_k(z+2^k\tau(\theta_j-\theta_i))^2\dd\tau,\\
 A_k^{(2)}(z)&\coloneqq\int_J G_k(z+2^k\tau\theta_j)^2\dd\tau.
\end{align*}
Thus \eqref{eq:embedLone} applied to each mass gives
\begin{align*}
 I_j&\leq\prod_{a=1}^2\left(\sum_{k\in\mathcal F}\int_{\R^d}F_{j,k}(z)A_k^{(a)}(z)\dd z\right)^{1/2}
 \lesssim (1+N)\|F_j\|_1,\\
 \mathcal I_i(\theta)&\lesssim\|f_i\|_\infty\prod_{j\in J_\infty}\|f_j\|_\infty
 \prod_{j\in J_f}\big((1+N)\|F_j\|_1\big)^{\eta_j}\\
 &\lesssim (1+N)\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}

\proofdirection{Passage to the full square norm}
The relative directions have length at most two, uniformly in $\theta$. With $S_{\mathcal F}\coloneqq\{\sum_{i=1}^m S_{i,k,u}\}_{k\in\mathcal F,\,1\leq u\leq2}$, summing \eqref{widepair} over $i$ for the same $g$ gives
\begin{align*}
 &\left|\sum_{k\in\mathcal F}\int_{\R^d}\int_1^2 (S_{\mathcal F})_{k,u}(x)g_{k,u}(x)\frac{\dd u}{u}\dd x\right|\\
 &\quad\leq\sqrt{3/8}\int_{\Sph^{md-1}}|\Omega(\theta)|\sum_{i=1}^m\mathcal I_i(\theta)\dd\sigma(\theta)
 \lesssim (1+N)^{\gamma(p)}\|\Omega\|_1\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}
The single-scale bound above gives $B\coloneqq\|S_{\mathcal F}\|_{L^p(\HH)}<\infty$. If $B>0$ the test
\[
 g(x)\coloneqq\frac{\overline{S_{\mathcal F}(x)}}{\|S_{\mathcal F}(x)\|_{\HH}}
 \left(\frac{\|S_{\mathcal F}(x)\|_{\HH}}{B}\right)^{p-1}
 \quad\text{for }\|S_{\mathcal F}(x)\|_{\HH}>0,
\]
extended by zero elsewhere, has $L^{p'}(\HH)$ norm one even at $p=1$. The pairing equals $B$, hence the bound for $B$ is uniform in $\mathcal F$. Monotone convergence of $\|S_{[-M,M]\cap\Z}(x)\|_{\HH}^p$ as $M\to\infty$ proves \eqref{widegoal} on the full product.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:wideLP}]{\texorpdfstring{Proof of \Lemref{lem:wideLP}}{Proof of Lemma~\ref*{lem:wideLP}}}\label{subsec:mixedwide}
The global estimate \eqref{wideLP} is the first part of \Lemref{lem:wideLP}. Plancherel and a uniform vector-valued kernel bound yield the square-root dependence on $1+N$. Localization to $3Q$ then gives \eqref{mixedwidecar} for bounded functions.
\begin{proof}
For fixed $\xi\ne0$ the symbol of $W_{k,N}$ has absolute value at most one and vanishes unless $1<2^k|\xi|<2^{N+1}$. At most $N+1$ indices contribute, hence Plancherel gives
\begin{align*}
 \left\|\left(\sum_{k\in\mathcal F}|W_{k,N}h|^2\right)^{1/2}\right\|_2^2
 &=\int_{\R^d}|\widehat h(\xi)|^2\sum_{k\in\mathcal F}|\chi(2^{k-N}\xi)-\chi(2^k\xi)|^2\dd\xi\\
 &\lesssim (1+N)\|h\|_2^2.
\end{align*} For $\kappa_k(z)\coloneqq2^{-kd}\check\chi(2^{-k}z)$, $z\ne0$, and $j\in\{0,1\}$, Schwartz decay gives
\begin{align*}
 \sum_{k\in\Z}|\nabla^j\kappa_k(z)|^2
 &\lesssim\sum_{2^k\leq|z|}2^{-2k(d+j)}(2^k/|z|)^{2(d+j+1)}
       +\sum_{2^k>|z|}2^{-2k(d+j)}
 \lesssim|z|^{-2(d+j)}.
\end{align*}
Reindexing and the mean value theorem give the following bounds for $\mathcal K_{N,\mathcal F}(z)\coloneqq\{\kappa_{k-N}(z)-\kappa_k(z)\}_{k\in\mathcal F}$, the kernel of $h\mapsto\{W_{k,N}h\}_{k\in\mathcal F}$,
\begin{align*}
 \|\mathcal K_{N,\mathcal F}(z)\|_{\ell^2}&\lesssim |z|^{-d},\\
 \|\mathcal K_{N,\mathcal F}(z-y)-\mathcal K_{N,\mathcal F}(z)\|_{\ell^2}&\lesssim |y||z|^{-d-1},\qquad |z|>2|y|.
\end{align*}
The adjoint kernel satisfies the same estimates in $\mathcal L(\ell^2(\mathcal F),\mathbb C)$. Division by $(1+N)^{1/2}$ makes both the kernel bounds and the $L^2$ operator norm uniform in $N,\mathcal F$. The vector-valued Calder\'on--Zygmund theorem~\Fullcite{BCP} for the normalized operator and its adjoint gives \eqref{wideLP} for every $1<b<\infty$ by monotone convergence as $\mathcal F\uparrow\Z$.

To prove \eqref{mixedwidecar}, let $h_1\coloneqq h\one_{3Q}$ and $h_2\coloneqq h\one_{(3Q)^c}$. By \eqref{wideLP},
\begin{align*}
 \left\|\left(\sum_{\substack{k\in\Z\\2^k\leq\ell_Q}}|W_{k,N}h_1|^2\right)^{1/2}\right\|_{L^b(Q)}
 &\leq\left\|\left(\sum_{k\in\Z}|W_{k,N}h_1|^2\right)^{1/2}\right\|_b\lesssim_b(1+N)^{1/2}|3Q|^{1/b}.
\end{align*}
For $x\in Q$ and $2^k\leq\ell_Q$, the Schwartz tails of both projection kernels yield, for $A>0$,
\begin{align*}
 |W_{k,N}h_2(x)|&\lesssim_A (2^k/\ell_Q)^A+(2^{k-N}/\ell_Q)^A\lesssim_A(2^k/\ell_Q)^A,\\
 \sum_{\substack{k\in\Z\\2^k\leq\ell_Q}}|W_{k,N}h_2(x)|^2&\lesssim_A\sum_{\substack{k\in\Z\\2^k\leq\ell_Q}}(2^k/\ell_Q)^{2A}\lesssim_A1.
\end{align*}
The triangle inequality in $L^b(Q,\ell^2)$ gives \eqref{mixedwidecar}. Young's inequality gives $\sup_{k\in\Z}\|W_{k,N}h\|_\infty\leq2\|\check\chi\|_1\|h\|_\infty$, completing \Lemref{lem:wideLP}.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proofs of Lemmas~\ref*{lem:radialweighted} and~\ref*{lem:twofinite}]{\texorpdfstring{Proofs of \Lemref{lem:radialweighted} and \Lemref{lem:twofinite}}{Proofs of Lemmas~\ref*{lem:radialweighted} and~\ref*{lem:twofinite}}}
We first establish \eqref{radialweighted} by directional averaging. For $a,b\geq2$ it gives \eqref{twofinite} by a direct splitting of the weights. If $a<2$ or $b<2$, duality supplies one additional weight.
\begin{proof}[Proof of \Lemref{lem:radialweighted}]
Zero powers may be omitted. If none remain, $b=2$ and the left side of \eqref{radialweighted} is $|J|\sum_{k\in\mathcal F}\|U_k\|_2^2$. Otherwise let $J_0$ now denote the remaining indices and define
\[
 \frac1{e_j}\coloneqq\frac{\gamma_j}{r_j}+\frac2{b|J_0|},\qquad
 \sum_{j\in J_0}\frac1{e_j}=1,\quad\text{and}\quad\gamma_je_j<r_j.
\]
Each $e_j$ is at least one, and $r_j/(\gamma_j e_j)>1$. After $z=x-t_ktv$, H\"older in $t$ gives
\[
 \int_J\prod_{j\in J_0} F_j(z+t_kt(v-v_j))^{\gamma_j}\dd t \lesssim\prod_{j\in J_0}[M_{v-v_j}(F_j^{\gamma_je_j})(z)]^{1/e_j}.
\]
Let $S_U=(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}$. Multiplying by $|U_k(z)|^2$, summing in $k$, and using H\"older with $2/b+\sum_{j\in J_0}\gamma_j/r_j=1$, we obtain
\begin{align*}
 \text{left side of \eqref{radialweighted}}
 &\lesssim\int_{\R^d} S_U(z)^2\prod_{j\in J_0}[M_{v-v_j}(F_j^{\gamma_je_j})(z)]^{1/e_j}\dd z\\
 &\leq\|S_U\|_b^2\prod_{j\in J_0}\|M_{v-v_j}(F_j^{\gamma_je_j})\|_{r_j/(\gamma_je_j)}^{1/e_j}\\
 &\lesssim\|S_U\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^{\gamma_j}.
\end{align*}
The last step is the directional maximal theorem at $r_j/(\gamma_je_j)>1$. This proves \eqref{radialweighted} uniformly in the scales $t_k$.
\end{proof}
\Needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:twofinite}]
Let $\mathcal P$ denote the left side of \eqref{twofinite}. We use the notation
\[
 S_U\coloneqq\Big(\sum_{k\in\mathcal F}|U_k|^2\Big)^{1/2},\qquad
 S_V\coloneqq\Big(\sum_{k\in\mathcal F}|V_k|^2\Big)^{1/2},\qquad\text{and}\qquad
 d_0\coloneqq\sum_{j\in J_0}1/r_j=1-1/a-1/b .
\]

\smallskip\noindent\textit{Case 1. $a,b\geq2$.}
If $d_0=0$, then $a=b=2$, $J_0=\varnothing$, and Cauchy--Schwarz and translation invariance yield
\[
 \mathcal P\leq |J|\left(\sum_{k\in\mathcal F}\|U_k\|_2^2\right)^{1/2}
 \left(\sum_{k\in\mathcal F}\|V_k\|_2^2\right)^{1/2}=|J|\|S_U\|_2\|S_V\|_2.
\]
For $d_0>0$, define $\lambda\coloneqq(1/2-1/a)/d_0$. The exponent identity gives
\[
 0\leq\lambda\leq1,\qquad \frac2a+2\lambda d_0=1,\qquad\text{and}\qquad \frac2b+2(1-\lambda)d_0=1.
\]
To bound $\mathcal P^2$, we apply Cauchy--Schwarz on $\mathcal F\times\R^d\times J$, splitting each translated weight into the powers $\lambda$ and $1-\lambda$. By \eqref{radialweighted} with $(b,\gamma_j)$ there replaced by $(a,2\lambda)$ and $(b,2(1-\lambda))$, respectively,
\begin{align*}
 \mathcal P^2
 &\leq\left(\sum_{k\in\mathcal F}\int_J\int_{\R^d}|\widetilde U_k|^2\prod_{j\in J_0}\widetilde F_{j,k}^{2\lambda}\dd x\dd t\right)\\
 &\quad\times\left(\sum_{k\in\mathcal F}\int_J\int_{\R^d}|\widetilde V_k|^2\prod_{j\in J_0}\widetilde F_{j,k}^{2(1-\lambda)}\dd x\dd t\right)\\
 &\lesssim \|S_U\|_a^2\prod_{j\in J_0}\|F_j\|_{r_j}^{2\lambda}
 \|S_V\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^{2(1-\lambda)}\\
 &=\|S_U\|_a^2\|S_V\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^{2}.
\end{align*}

\smallskip\noindent\textit{Case 2. $a<2$.}
Here $b\geq a'>2$ since $1/b+d_0=1/a'$. With $z=x-t_ktv$ we set
\[
 D(z)\coloneqq\left(\sum_{k\in\mathcal F}\int_J |V_k(z+t_kt(v-w))|^2
 \prod_{j\in J_0} F_j(z+t_kt(v-v_j))^2\dd t\right)^{1/2}.
\]
Cauchy--Schwarz in $(k,t)$ followed by H\"older in $z$ yields
\begin{align*}
 \mathcal P&\leq |J|^{1/2}\int_{\R^d} S_U(z)D(z)\dd z
 \leq |J|^{1/2}\|S_U\|_a\|D\|_{a'}.
\end{align*}
To estimate $D$, we use duality at $a'/2>1$. Let $h\geq0$ with $\|h\|_{(a'/2)'}\leq1$. The new reciprocal exponent relation is
\[
 \frac2b+2\sum_{j\in J_0}\frac1{r_j}+\frac1{(a'/2)'}=1.
\]
Changing back to $x=z+t_ktv$ in the square integral, we apply \eqref{radialweighted} with the square factor at direction $w$, the weights $F_j$ at directions $v_j$ with powers $2$, and the additional weight $h$ at direction $v$ with power $1$. Consequently,
\begin{align*}
 \int_{\R^d}D(z)^2h(z)\dd z
 &=\sum_{k\in\mathcal F}\int_J\int_{\R^d}|\widetilde V_k(x,t)|^2
 \prod_{j\in J_0}\widetilde F_{j,k}(x,t)^2 h(x-t_ktv)\dd x\dd t\\
 &\lesssim\|S_V\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^2\|h\|_{(a'/2)'},\\
 \|D\|_{a'}^2&\lesssim\|S_V\|_b^2\prod_{j\in J_0}\|F_j\|_{r_j}^2,\\
 \mathcal P&\lesssim\|S_U\|_a\|S_V\|_b\prod_{j\in J_0}\|F_j\|_{r_j}.
\end{align*}
The dual norm may first be taken for $\min(D^2,n)\one_{B(0,n)}$ and then passed to the limit by monotone convergence. Symmetry in $(U,a,v)$ and $(V,b,w)$ covers $b<2$. This completes \eqref{twofinite} in the full range $1<a,b<\infty$.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proofs of Lemmas~\ref*{lem:localG} and~\ref*{lem:localmass}]{\texorpdfstring{Proofs of \Lemref{lem:localG} and \Lemref{lem:localmass}}{Proofs of Lemmas~\ref*{lem:localG} and~\ref*{lem:localmass}}}
We prove \eqref{localG} for the projected dual sequence. Together with \eqref{mixedwidecar}, this controls the masses in \Lemref{lem:localmass} for $2^k\leq\ell_Q$. The remaining indices satisfy $\lambda_k\leq\ell_Q<2^k$ and number at most $N$.
\begin{proof}[Proof of \Lemref{lem:localG}]
Recall $G_k=\|\widetilde L_{k-N}g_{k,\cdot}\|_H$, $\lambda_k=2^{k-N}$, and the normalization
\[
 \operatorname*{ess\,sup}_{x\in\R^d}\left(\sum_{k\in\mathcal F}\int_1^2|g_{k,u}(x)|^2\frac{\dd u}{u}\right)^{1/2}\leq1.
\]
To prove the supremum bound in \eqref{localG}, write $\widetilde L_{k-N}$ as convolution with $\lambda_k^{-d}\check{\widetilde\chi}(\cdot/\lambda_k)$. Minkowski in $H$ and the scale-independent $L^1$ norm of this kernel give
\begin{align*}
 G_k(x)&\leq\int_{\R^d}\lambda_k^{-d}|\check{\widetilde\chi}(z/\lambda_k)|\,\|g_{k,\cdot}(x-z)\|_H\dd z\\
 &\leq\|\check{\widetilde\chi}\|_1\|g\|_{L^\infty(\HH)}\lesssim1.
\end{align*}
To prove the local square bound in \eqref{localG}, write $g_{k,\cdot}=g_{k,\cdot}\one_{3Q}+g_{k,\cdot}\one_{(3Q)^c}$, and denote the $H$ norms of their projections by $G_{k,1}$ and $G_{k,2}$, respectively. Minkowski in $H$ and the Schwartz majorant give $G_{k,1}\lesssim M(\|g_{k,\cdot}\|_H\one_{3Q})$. By Fefferman and Stein~\Fullcite{FS},
\begin{align*}
 \left\|\left(\sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_Q}}G_{k,1}^2\right)^{1/2}\right\|_{L^r(Q)}
 &\lesssim_r\left\|\left(\sum_{k\in\mathcal F}\|g_{k,\cdot}\|_H^2\right)^{1/2}\one_{3Q}\right\|_r\leq |3Q|^{1/r}.
\end{align*}
For $x\in Q$ the far part uses $|x-y|\gtrsim\ell_Q$ for $y\notin3Q$. Hence, for $A>0$ and $\lambda_k\leq\ell_Q$,
\begin{align*}
 G_{k,2}(x)&\lesssim_A\int_{\{z\in\R^d:|z|\geq\ell_Q\}}\lambda_k^{-d}(1+|z|/\lambda_k)^{-d-A}\dd z\lesssim_A(\lambda_k/\ell_Q)^A,\\
 \sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_Q}}G_{k,2}(x)^2&\lesssim_A\sum_{j=0}^{\infty}2^{-2Aj}\lesssim_A1.
\end{align*}
Together these give \eqref{localG}, uniformly in $N$.
\end{proof}
\Needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:localmass}]
The translated masses in \eqref{eq:shiftmass76} are
\[
 A_{k,w}(z)=\int_{1/2}^2 D_k(z+2^ktc)^2 w(z-2^kta)\dd t\quad\text{and}\quad A_k=A_{k,1}.
\]
Here $D_k$ satisfies \eqref{localG} or \eqref{mixedwidecar}, in each case with $\|D_k\|_\infty\lesssim1$.
\proofdirection{Physical scales $2^k\leq\ell_Q$}
For $z\in Q$ and $t\in J$, the point $y=z+2^ktc$ lies in $Q^*\coloneqq(1+4|c|)Q$, the concentric dilation of $Q$. Since $z-2^kta=y-2^kt(a+c)$,
\begin{align*}
 \sum_{\substack{k\in\mathcal F\\2^k\leq\ell_Q}}\int_Q A_{k,w}(z)\dd z
 &=\sum_{\substack{k\in\mathcal F\\2^k\leq\ell_Q}}\int_J\int_{Q+2^ktc}D_k(y)^2w(y-2^kt(a+c))\dd y\dd t\\
 &\lesssim\int_{Q^*}\sum_{\substack{k\in\mathcal F\\2^k\leq\ell_Q}}D_k(y)^2 M_{a+c}w(y)\dd y.
\end{align*}
By H\"older at $(b',b)$ and the local square estimate \eqref{localG} or \eqref{mixedwidecar} at exponent $2b'$, the weighted integral over the enlarged cube satisfies
\begin{align*}
 &\int_{Q^*}\sum_{\substack{k\in\mathcal F\\2^k\leq\ell_Q}}D_k(y)^2 M_{a+c}w(y)\dd y\\
 &\quad\leq\left\|\left(\sum_{\substack{k\in\mathcal F\\2^k\leq\ell_Q}}D_k^2\right)^{1/2}\right\|_{L^{2b'}(Q^*)}^2\|M_{a+c}w\|_{L^b(Q^*)}\\
 &\quad\lesssim_b(1+N)|Q^*|^{1/b'}\|M_{a+c}w\|_{L^b(Q^*)}\\
 &\quad\lesssim_b(1+N)|Q|\operatorname*{ess\,inf}_{Q}[M((M_{a+c}w)^b)]^{1/b}.
\end{align*}
The last step uses $Q^*\subseteq B(x,2\sqrt d\,\ell_{Q^*})$ for every $x\in Q$ and $|Q^*|\eqsim|Q|$. Both local square estimates apply since $\lambda_k\leq2^k\leq\ell_Q\leq\ell_{Q^*}$.
\proofdirection{Projection lengths $\lambda_k\leq\ell_Q<2^k$}
The set $\mathcal F_{\rm mid}(Q)\coloneqq\{k\in\mathcal F:\log_2\ell_Q<k\leq N+\log_2\ell_Q\}$ has at most $N$ elements. For almost every $z$,
\[
 \int_J w(z-2^kta)\dd t\leq 2^{-k}\int_{-2^{k+1}}^{2^{k+1}}w(z-va)\dd v\leq4 M_a w(z),
\]
also for $a=0$. Consequently
\[
 \sum_{k\in\mathcal F_{\rm mid}(Q)}\int_Q A_{k,w}(z)\dd z
 \lesssim N\int_Q M_a w(z)\dd z
 \lesssim_d N|Q|\operatorname*{ess\,inf}_Q M(M_a w).
\]
Adding the near scales proves the mass bound in \eqref{carweighted}. Since $r/b>1$ and $r>1$,
\[
 \|W\|_r\leq\|M((M_{a+c}w)^b)\|_{r/b}^{1/b}+\|M(M_a w)\|_r
 \lesssim_{b,r}\|M_{a+c}w\|_r+\|M_a w\|_r\lesssim_{b,r}\|w\|_r.
\]
For $w=1$ the local square estimate at exponent $2$ on $Q^*$ and the count of the middle scales give \eqref{carunweighted} directly.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proofs of Lemmas~\ref*{lem:embedding} and~\ref*{lem:oneinfty}]{\texorpdfstring{Proofs of \Lemref{lem:embedding} and \Lemref{lem:oneinfty}}{Proofs of Lemmas~\ref*{lem:embedding} and~\ref*{lem:oneinfty}}}
We deduce the three embeddings in \Lemref{lem:embedding} from the mass bounds of \Lemref{lem:localmass}. The $L^1$ estimate \eqref{eq:embedLone} treats two infinite square exponents. With just one infinite exponent, \Lemref{lem:oneinfty} follows from \eqref{embedlow} for $t\geq2$ and \eqref{embedhigh} for $1<t<2$.
\begin{proof}[Proof of \Lemref{lem:embedding}]
Let $\mathcal D_{\mathcal F}\coloneqq\bigcup_{k\in\mathcal F}\mathcal D(2^{k-N})$ and $Q_k(z)\in\mathcal D(2^{k-N})$ contain $z$. To estimate $F_k(z)=\operatorname*{ess\,inf}_{Q_k(z)} F$, define for $l\in\Z$
\[
 E_l\coloneqq\{z\in\R^d:F(z)\geq2^l\}\quad\text{and}\quad
 \mathcal Q_l\coloneqq\{Q\in\mathcal D_{\mathcal F}:2^l\leq\operatorname*{ess\,inf}_Q F<2^{l+1}\}.
\]
Cubes with zero infimum contribute zero. Since $\mathcal F$ is finite, each $Q\in\mathcal Q_l$ lies in a maximal cube of $\mathcal Q_l$. These maximal cubes form a disjoint family $\mathcal M_l$ and lie in $E_l$ up to null sets. Write $k(Q)$ for the index with $\ell_Q=\lambda_{k(Q)}$ and set $V_l\coloneqq\sum_{Q\in\mathcal Q_l}\one_Q A_{k(Q)}$. Under each $Q_0\in\mathcal M_l$ we sum only over descendants belonging to $\mathcal Q_l$. By disjointness at each scale and \eqref{carunweighted},
\begin{align*}
 \int_{\R^d} V_l(z)\dd z
 &=\sum_{Q_0\in\mathcal M_l}\sum_{\substack{Q\in\mathcal Q_l\\Q\subseteq Q_0}}\int_Q A_{k(Q)}(z)\dd z\\
 &\leq\sum_{Q_0\in\mathcal M_l}\sum_{\substack{k\in\mathcal F\\\lambda_k\leq\ell_{Q_0}}}\int_{Q_0}A_k(z)\dd z\\
 &\lesssim(1+N)\sum_{Q_0\in\mathcal M_l}|Q_0|\leq(1+N)|E_l|.
\end{align*}
We have $V_l=0$ almost everywhere off $E_l$. For $1<u\leq2$, subadditivity at power $u/2$ and H\"older on each $E_l$ of positive measure give
\begin{align*}
 \int_{\R^d}(\sum_{k\in\mathcal F} F_k(z)^2 A_k(z))^{u/2}\dd z
 &\lesssim\sum_{l\in\Z}2^{lu}\int_{E_l}V_l(z)^{u/2}\dd z\\
 &\leq\sum_{l\in\Z}2^{lu}|E_l|^{1-u/2}\left(\int_{\R^d} V_l(z)\dd z\right)^{u/2}\\
 &\lesssim(1+N)^{u/2}\sum_{l\in\Z}2^{lu}|E_l|
 \leq C(1+N)^{u/2}(1-2^{-u})^{-1}\|F\|_u^u.
\end{align*}
For \eqref{embedhigh} let $r=(u/2)'$ and $b=(1+r)/2$. Since $1<b<r$, \eqref{carweighted} and disjointness of the maximal cubes give
\begin{align*}
 \sum_{Q\in\mathcal Q_l}\int_Q A_{k(Q),w}(z)\dd z
 &\lesssim(1+N)\sum_{Q_0\in\mathcal M_l}|Q_0|\operatorname*{ess\,inf}_{Q_0}W\\
 &\leq(1+N)\int_{E_l}W(z)\dd z.
\end{align*}
Consequently, by the geometric sum of the levels and H\"older,
\begin{align*}
 \sum_{k\in\mathcal F}\int_{\R^d}F_k(z)^2 A_{k,w}(z)\dd z
 &\lesssim(1+N)\sum_{l\in\Z}2^{2l}\int_{E_l}W(z)\dd z\\
 &\lesssim(1+N)\int_{\R^d}F(z)^2 W(z)\dd z\\
 &\lesssim(1+N)\|F\|_u^2\|w\|_r.
\end{align*}
Here $r=(u/2)'$ and $\|W\|_r\lesssim\|w\|_r$ by \Lemref{lem:localmass}.

For \eqref{eq:embedLone} the same level decomposition applies to $F\in L^1$. Summing first over the cubes of each level gives
\begin{align*}
 \sum_{k\in\mathcal F}\int_{\R^d}F_k(z)A_k(z)\dd z
 &\leq\sum_{l\in\Z}2^{l+1}\int_{\R^d}V_l(z)\dd z\\
 &\lesssim(1+N)\sum_{l\in\Z}2^l|E_l|\lesssim(1+N)\|F\|_1.
\end{align*}
In all three estimates the level sums converge by $\sum_{l\in\Z:\,2^l\leq F(z)}2^{l\alpha}\leq F(z)^\alpha/(1-2^{-\alpha})$ for $\alpha>0$. This proves \Lemref{lem:embedding}.
\end{proof}
\Needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:oneinfty}]
Recall $S_U=(\sum_{k\in\mathcal F}|U_k|^2)^{1/2}$ and $F_k(z)=\operatorname*{ess\,inf}_{Q_k(z)}F$, where $\ell_{Q_k(z)}=\lambda_k$. The bounded square sequence $D_k$ is either $|W_{k,N}h|$, with $\|h\|_\infty\leq1$, or $\|\widetilde L_{k-N}g_{k,\cdot}\|_H$, with $\|g\|_{L^\infty(\HH)}\leq1$.
\proofdirection{The case $t\geq2$}
With $z=x-2^k\tau v_0$ define
\[
 D_U(z)^2\coloneqq\sum_{k\in\mathcal F}\int_J|U_k(z+2^k\tau(v_0-v))|^2\dd\tau.
\]
Fubini gives $\|D_U\|_2\lesssim\|S_U\|_2$ when $t=2$. When $t>2$, take a nonnegative test $w\in L^{(t/2)'}(\R^d)$. The shift in the definition of $D_U$ is in the fixed direction $v_0-v$. In particular,
\begin{align*}
 \int_{\R^d}D_U(z)^2 w(z)\dd z
 &=\sum_{k\in\mathcal F}\int_{\R^d}|U_k(y)|^2\int_J w(y-2^k\tau(v_0-v))\dd\tau\dd y\\
 &\lesssim\int_{\R^d} S_U(y)^2 M_{v_0-v}w(y)\dd y\\
 &\lesssim_t\|S_U\|_t^2\|w\|_{(t/2)'}.
\end{align*}
Here the directional maximal inequality is used at $(t/2)'>1$. Duality applied to $\min(D_U^2,n)\one_{B(0,n)}$ and monotone convergence give $\|D_U\|_t\lesssim\|S_U\|_t$. Cauchy--Schwarz in $(k,\tau)$ bounds the left side of \eqref{oneinfty} by
\[
 \int_{\R^d} D_U(z)\left(\sum_{k\in\mathcal F} F_k(z)^2 A_k(z)\right)^{1/2}\dd z,
\]
with $c=v_0-w_0$. H\"older and \eqref{embedlow} at $u=t'\leq2$ prove \eqref{oneinfty}.

\proofdirection{The case $1<t<2$}
The substitution $y=x-2^k\tau v$, Cauchy--Schwarz in $(k,\tau)$ and H\"older in $y$ give
\[
 \text{left side of \eqref{oneinfty}}\leq |J|^{1/2}\|S_U\|_t\|\mathcal E\|_{t'},
\]
where
\[
 \mathcal E(y)\coloneqq\left(\sum_{k\in\mathcal F}\int_J D_k(y+2^k\tau(v-w_0))^2 F_k(y+2^k\tau(v-v_0))^2\dd\tau\right)^{1/2}.
\]
For $w\geq0$ with $\|w\|_{(t'/2)'}\leq1$, write $z=y+2^k\tau(v-v_0)$. Then $y=z-2^k\tau a$ and $y+2^k\tau(v-w_0)=z+2^k\tau c$ with $a=v-v_0$ and $c=v_0-w_0$. By \eqref{embedhigh} at $u=t'>2$,
\[
 \int_{\R^d} \mathcal E(y)^2 w(y)\dd y=\sum_{k\in\mathcal F}\int_{\R^d} F_k(z)^2 A_{k,w}(z)\dd z\lesssim_t(1+N)\|F\|_{t'}^2.
\]
Duality in $L^{t'/2}$ applied first to $\min(\mathcal E^2,n)\one_{B(0,n)}$, followed by monotone convergence as $n\to\infty$, gives
\[
 \|\mathcal E\|_{t'}^2\lesssim_t(1+N)\|F\|_{t'}^2\quad\Longrightarrow\quad
 \|S_U\|_t\|\mathcal E\|_{t'}\lesssim_t(1+N)^{1/2}\|S_U\|_t\|F\|_{t'}.
\]
Together with the case $t\geq2$, this proves \eqref{oneinfty}.
\end{proof}

Thus \eqref{twofinite}, \eqref{oneinfty}, and \eqref{eq:embedLone} give the three cases of \Propref{wide}. With $N=N_j$ in \eqref{eq:cutoff53}, the bound for the whole band $1\leq s\leq N_j$ has the factor $(1+N_j)^{\gamma(p)}\|\omega_j\|_1\lesssim_{\vec p}(1+j)^{\gamma(p)}\|\omega_j\|_1$, summable by \eqref{ampLevels}.

\Needspace{8\baselineskip}
\section[Proof of Proposition~\ref*{rough}]{\texorpdfstring{Proof of \Propref{rough}}{Proof of Proposition~\ref*{rough}}}\label{sec:freq}
\label{sec:rough}\label{subsec:roughproof}
We prove the three bounds of \Propref{rough} for the square sum over all physical scales $2^k$. For $s\geq1$ we localize the decay of \Lemref{center} via \Lemref{lem:r19localdecay}, then sum over $k$ by \Lemref{lem:localcomp} and \Lemref{lem:projassembly}. Cancellation gives the low-frequency gain, and differences of the bands in \Propref{wide} give \eqref{L1block} for $s\geq1$.

For $s\leq0$ we start from the kernel in \eqref{eq:annulus76} and the relative-frequency symbol in \eqref{eq:blocks76},
\[
 K_u(Y)=u^{-1}\Omega(Y/|Y|)|Y|^{1-md}\one_{\{u/2<|Y|\leq u\}}\quad\text{and}\quad b_{s,u}=\Psi_s\widehat K_u.
\]
Here $1\leq u\leq2$, $Y\in\R^{md}\setminus\{0\}$, and $\psi_s\coloneqq(\Psi_s)^\vee$ for \eqref{joint}. Since $\int_{\R^{md}}K_u(Z)\dd Z=0$ under \eqref{mean}, $\supp K_u\subseteq\{|Z|\leq2\}$ and $\psi_s(Y)=2^{smd}\psi_0(2^sY)$, the mean value theorem gives, for $s\leq0$ and $N>0$,
\[
 \left|\int_{\R^{md}}K_u(Z)[\psi_s(Y-Z)-\psi_s(Y)]\dd Z\right|
 \lesssim_N 2^{s(md+1)}(1+2^s|Y|)^{-N}\|K_u\|_1.
\]
Thus $\|K_u\|_1=\|\Omega\|_1/2$ yields
\begin{equation}\label{lowkernel}
 |K_u*\psi_s(Y)|\lesssim_N 2^s\norm{\Om}_1\,2^{smd}(1+2^s|Y|)^{-N}.
\end{equation}
At $s=0$, the Schwartz bound alone gives, for every $\Omega\in L^1(\Sph^{md-1})$,
\begin{equation}\label{zeroKernel}
 |K_u*\psi_0(Y)|\lesssim_N\|\Omega\|_1(1+|Y|)^{-N}.
\end{equation}
Both estimates are uniform in $u$. For $s\geq1$ we start with the following decay estimate.

\begin{lemma}[Initial Hilbert-valued Fourier decay]\label{center}
Let $c=1/(4m)$. There exists $s_0\in\mathbb N$, depending only on $m,d$ and the fixed cutoffs, such that for $\Omega\in L^\infty(\Sph^{md-1})$, $f_j\in\mathcal S(\R^d)$ $(1\leq j\leq m)$, and integers $s\geq s_0$,
\begin{equation}\label{central}
 \norm{\mathcal B_s(\vf)}_{L^{2/m}(\HH)}
 \lesssim 2^{-cs}\norm{\Om}_\infty\prod_{i=1}^m\norm{f_i}_2.
\end{equation}
\end{lemma}
\Needspace{5\baselineskip}
Fix $0<p<\infty$, $\max(2,p)<v<\infty$, $h\in\Z$, and a finite set $\mathcal F\subsetneq\Z$. For each $k\in\mathcal F$ let $\ell_k\coloneqq2^{k+h}$ and let $Z_k:\R^d\to H=L^2([1,2],\dd u/u)$ be measurable. For $Q\in\mathcal D(\ell_k)$ in the standard half-open dyadic grid, define
\[
 z_Q\coloneqq\left(\av_Q\|Z_k(x)\|_H^v\dd x\right)^{1/v}\quad\text{and}\quad
 Z_*\coloneqq\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(\ell_k)}\one_Q z_Q^2\right)^{1/2}.
\]
\begin{lemma}[Comparison of local and global square norms]\label{lem:localcomp}
The following comparison holds uniformly in $h$ and $\mathcal F$.
\begin{equation}\label{localcomp}
 \left\|\left(\sum_{k\in\mathcal F}\|Z_k\|_H^2\right)^{1/2}\right\|_p\lesssim_{p,v}\|Z_*\|_p.
\end{equation}
\end{lemma}
Fix $B>d$. For a cube $Q$ with center $c_Q$ and side $\ell_Q$, define the measure and weighted average
\begin{equation}\label{mixedavg}
 \dd\lambda_Q(z)\coloneqq\frac{(1+|z-c_Q|/\ell_Q)^{-B}}{|Q|}\dd z
 \quad\text{and}\quad E_{Q,r}(g)\coloneqq\left(\int_{\R^d}|g|^r\dd\lambda_Q\right)^{1/r},\quad 1\leq r<\infty.
\end{equation}
All these measures have mass $\int_{\R^d}(1+|z|)^{-B}\dd z<\infty$.
\begin{lemma}[Localized Fourier decay]\label{lem:r19localdecay}
Let $\ell_Q=1$ and $L\in\mathbb N$. For $j\in[m]$ let $P_j$ have a smooth compactly supported multiplier symbol of uniformly bounded supremum norm. For each $A>d$ assume its kernel is bounded in absolute value by a sum of a fixed number of terms $C_Aa^{-d}(1+|z|/a)^{-A}$ with $0<a\leq C$. Suppose one symbol vanishes on $|\xi|\leq c_0 2^L$ for some fixed $c_0>0$. Define
\[
 V(\vec F)(x)\coloneqq\left\{\int_{\R^{md}} K_u(Y)\prod_{j=1}^m(P_j F_j)(x-y_j)\dd Y\right\}_{1\leq u\leq2}.
\]
For $\Omega\in L^\infty(\Sph^{md-1})$, $1<r<2$, and $F_j\in L^r(\lambda_Q)$, we have
\begin{equation}\label{r14unifiedlocal}
 \|V(\vec F)\|_{L^{r'}(Q,H)}\lesssim_B 2^{-c_{\rm loc}(1-1/r)L}\|\Omega\|_\infty\prod_{j=1}^m E_{Q,r}(F_j).
\end{equation}
Here $c_{\rm loc}=c/m$ with $c$ as in \eqref{central}. For fixed $B$, $c_0$, and multiplier bounds, the implicit constant is independent of $Q,L$, and $r$.
\end{lemma}

The next estimate allows the projection length $a_k$ to be smaller than the cube length $b_k$.
\begin{lemma}[Assembly of projected factors]\label{lem:projassembly}
Let $a_k\coloneqq2^{k-h_1}$ and $b_k\coloneqq2^{k+h_2}$ for $k\in\mathcal F$, where $\mathcal F$ is finite, $h_1,h_2\in\Z$, and $h_1+h_2\geq0$. Thus $a_k\leq b_k$. For $1<p_j\leq\infty$ and $f_j\in L^{p_j}(\R^d)$ define the projections by
\[
 h_{j,k}\coloneqq a_k^{-d}\check\zeta_j(\,\cdot\,/a_k)*f_j
 \quad\text{and}\quad\widehat h_{j,k}(\xi)=\zeta_j(a_k\xi)\widehat f_j(\xi)
\]
with fixed $\zeta_j\in C_c^\infty(\R^d)$, where the Fourier identity is distributional. Suppose $\supp\zeta_i\subseteq\{\xi:c\leq|\xi|\leq C\}$ for some $i\in[m]$ and $0<c<C<\infty$. Let $0<1/p=\sum_{j=1}^m1/p_j$ and $p_{\min}\coloneqq\min_{j:p_j<\infty}p_j$. If $1<r<\min(2,p_{\min})$, then
\begin{equation}\label{eq:assembly28}
 \left\|\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(b_k)}\one_Q\prod_{j=1}^m E_{Q,r}(h_{j,k})^2\right)^{1/2}\right\|_p
 \lesssim \prod_{j=1}^m\|f_j\|_{p_j}.
\end{equation}
The constant may depend on the fixed symbols, $B,r,m,d$, and $\vec p$. It is uniform in $h_1,h_2$, and $\mathcal F$.
\end{lemma}
\Needspace{6\baselineskip}
The annular projection has length $2^{k-s}$. The averaging cube in \eqref{eq:assembly28} has side $2^k$ for $s>0$ and $2^{k-s}$ for $s\leq0$.
\begin{proof}[Proof of \Propref{rough}]
Fix a Schwartz tuple $\vf$ and a nonempty finite set $\mathcal F\subsetneq\Z$ of scale indices. For $\mathcal W_N\coloneqq\sum_{l=1}^N\mathcal B_l$, $\mathcal W_0\coloneqq0$, $s\geq1$, and $1\leq p<\infty$, \eqref{widegoal} gives
\[
 \|\mathcal B_s(\vf)\|_{L^p(\HH)}
 =\|(\mathcal W_s-\mathcal W_{s-1})(\vf)\|_{L^p(\HH)}
 \lesssim (1+s)^{\gamma(p)}\|\Omega\|_1\prod_{j=1}^m\|f_j\|_{p_j}.
\]
This proves \eqref{L1block} for $s\geq1$ since $\gamma(p)\leq1$.

\smallskip\noindent\textit{High relative frequencies.} Let $s\geq1$. We estimate the term of \eqref{eq:producttel28} at $2^k\vx$ with the same annular position $i$ for all $k\in\mathcal F$. At radius $R=2^ku$, $1\leq u\leq2$, the two lengths are
\[
 a_k\coloneqq2^{k-s},\qquad b_k\coloneqq2^k,\qquad\text{and}\qquad a_k/b_k=2^{-s}.
\]
In the $i$th term, the projected functions have Fourier transforms
\[
 \widehat h_{j,k}(\xi)=\begin{cases}
 \chi(a_k\xi)\widehat f_j(\xi),&j<i,\\
 [\chi(a_k\xi)-\chi(2a_k\xi)]\widehat f_i(\xi),&j=i,\\
 \chi(2a_k\xi)\widehat f_j(\xi),&j>i.
 \end{cases}
\]
In particular,
\[
 \supp\widehat h_{j,k}\subseteq\{|\xi|\leq2^{s-k+1}\}\quad\text{and}\quad
 \supp\widehat h_{i,k}\subseteq\{2^{s-k-1}\leq|\xi|\leq2^{s-k+1}\}.
\]
Write $Z_k=Z_{i,k}$ for the corresponding $H$-valued integral,
\[
 Z_k(x)\coloneqq\left\{\int_{\R^{md}}2^{-kmd}K_u(2^{-k}\vy)\prod_{j=1}^m h_{j,k}(x-y_j)\dd\vy\right\}_{u\in[1,2]}.
\]
Summing over the annular positions recovers the $k$th component,
\[
 \sum_{i=1}^m Z_{i,k}(x)=\{T_{b_{s,u}(2^k\cdot)}(\vf)(x)\}_{1\leq u\leq2}.
\]
Fix $B>d$. For $Q\in\mathcal D(2^k)$ and $1<r<2$ we claim that, with $c_r\coloneqq c_{\rm loc}(1-1/r)$,
\begin{equation}\label{mixedlocaldecay}
 \left(\av_Q\|Z_k(x)\|_H^{r'}\dd x\right)^{1/r'}\lesssim_B 2^{-c_r s}\|\Omega\|_\infty\prod_{j=1}^m E_{Q,r}(h_{j,k}).
\end{equation}
For $Q^0\coloneqq2^{-k}Q$ and $F_j(X)\coloneqq h_{j,k}(2^kX)$, the change of variables $\vy=2^k Z$ with $Z=(z_1,\ldots,z_m)$ gives
\begin{align*}
 Z_k(2^kX)&=\left\{\int_{\R^{md}}K_u(Z)\prod_{j=1}^m F_j(X-z_j)\dd Z\right\}_{1\leq u\leq2},\\
 \widehat F_j(\xi)&=2^{-kd}\widehat h_{j,k}(2^{-k}\xi).
\end{align*}
Thus $|\xi|\leq2^{s+1}$ on every $\supp\widehat F_j$, with $|\xi|\geq2^{s-1}$ on $\supp\widehat F_i$. For \Lemref{lem:r19localdecay} we choose $P_j$ with symbol
\[
 \rho_{j,s}(\xi)\coloneqq\chi(2^{-s-1}\xi)-\one_{\{j=i\}}\chi(2^{2-s}\xi).
\]
Then $P_jF_j=F_j$, $\rho_{i,s}=0$ on $|\xi|\leq2^{s-2}$, and the two kernel lengths $2^{-s-1},2^{2-s}$ are at most two. Hence $V(\vec F)=Z_k(2^k\,\cdot)$. Since $\ell_{Q^0}=1$, $|Q|=2^{kd}$ and $c_{Q^0}=2^{-k}c_Q$,
\[
 \int_{Q^0}\|V(\vec F)(X)\|_H^{r'}\dd X=\av_Q\|Z_k(x)\|_H^{r'}\dd x,
 \qquad E_{Q^0,r}(F_j)=E_{Q,r}(h_{j,k}).
\]
Therefore \eqref{mixedlocaldecay} follows from \eqref{r14unifiedlocal} with $L=s$ and $c_0=1/4$.

With $p_{\min}=\min_{j:p_j<\infty}p_j$ we fix $r=1+\varepsilon$ for both ranges, where
\[
 0<\varepsilon<\tfrac12\min\{1,p_{\min}-1,(1+p)^{-1}\}.
\]
Then $r<\min(2,p_{\min})$ and $r'=1+1/\varepsilon>\max(2,p)$. By \eqref{localcomp} with $(h,v)=(0,r')$, \eqref{mixedlocaldecay}, and \eqref{eq:assembly28} with $(h_1,h_2)=(s,0)$,
\begin{align*}
 \left\|\left(\sum_{k\in\mathcal F}\|Z_k\|_H^2\right)^{1/2}\right\|_p
 &\lesssim\|Z_*\|_p\\
 &\lesssim 2^{-c_rs}\|\Omega\|_\infty
 \left\|\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(2^k)}\one_Q\prod_{j=1}^m E_{Q,r}(h_{j,k})^2\right)^{1/2}\right\|_p\\
 &\lesssim 2^{-c_rs}\|\Omega\|_\infty\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}
Here $c_r=(1-1/r)/(4m^2)$. At the annular position the last step uses \eqref{mixedfiniteenergy} for $p_i<\infty$, and \eqref{mixedcar} and \eqref{mixedembedding} with $u=p$ for $p_i=\infty$.

\smallskip\noindent\textit{Low relative frequencies and the zero block.} For $s\leq0$, let $\chi_s(\xi)=\chi(2^{-s}\xi)$ and define
\begin{equation}\label{eq:auxcutoff28}
 \widetilde\Psi_s(\vx)\coloneqq\prod_{j=1}^m\chi_{s+1}(\xi_j)-\prod_{j=1}^m\chi_{s-2}(\xi_j).
\end{equation}
On $\supp\Psi_s$ we have $2^{s-1}\leq\max_{1\leq j\leq m}|\xi_j|\leq2^{s+1}$. The first product in \eqref{eq:auxcutoff28} is one there and the second vanishes, giving $b_{s,u}=b_{s,u}\widetilde\Psi_s$. The telescoping expansion of $\widetilde\Psi_s(2^k\vx)$ as in \eqref{eq:producttel28} now uses, for $a_k=2^{k-s}$,
\[
 \widehat h_{j,k}(\xi)=\begin{cases}
 \chi(a_k\xi/2)\widehat f_j(\xi),&j<i,\\
 [\chi(a_k\xi/2)-\chi(4a_k\xi)]\widehat f_i(\xi),&j=i,\\
 \chi(4a_k\xi)\widehat f_j(\xi),&j>i.
 \end{cases}
\]

For the remaining symbol $b_{s,u}(2^k\vx)$ we write $G_{s,u}\coloneqq K_u*\psi_s$. By \eqref{lowkernel} with $N\geq mB$,
\begin{equation}\label{eq:lowproduct28}
 |2^{-kmd}G_{s,u}(2^{-k}\vy)|\lesssim_B 2^s\|\Omega\|_1\prod_{j=1}^m a_k^{-d}(1+|y_j|/a_k)^{-B}.
\end{equation}
Indeed, $2^{-kmd}2^{smd}=a_k^{-md}$ and $\prod_{j=1}^m(1+|y_j|/a_k)^B\leq(1+|\vy|/a_k)^{mB}$. The constant in \eqref{eq:lowproduct28} is uniform in $u\in[1,2]$. At $s=0$, \eqref{zeroKernel} gives \eqref{eq:lowproduct28} for arbitrary integrable kernels.

For the low-frequency term take $b_k=a_k$. If $x\in Q\in\mathcal D(a_k)$, the comparison $1+|z-c_Q|/a_k\lesssim_d1+|x-z|/a_k$ in \eqref{eq:lowproduct28} and H\"older for the measure in \eqref{mixedavg} give
\begin{align*}
 Z_{i,k}(x)&\coloneqq\left\{\int_{\R^{md}}2^{-kmd}G_{s,u}(2^{-k}\vy)\prod_{j=1}^m h_{j,k}(x-y_j)\dd\vy\right\}_{1\leq u\leq2},\\
 \|Z_{i,k}(x)\|_H&\lesssim_B 2^s\|\Omega\|_1\prod_{j=1}^m E_{Q,1}(h_{j,k})
 \lesssim_B 2^s\|\Omega\|_1\prod_{j=1}^m E_{Q,r}(h_{j,k}).
\end{align*}
Since $a_k=b_k=2^{k-s}$, \eqref{eq:assembly28} with $(h_1,h_2)=(s,-s)$ gives
\begin{align*}
 \left\|\left(\sum_{k\in\mathcal F}\|Z_{i,k}\|_H^2\right)^{1/2}\right\|_p
 &\lesssim 2^s\|\Omega\|_1
 \left\|\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(a_k)}\one_Q\prod_{j=1}^m E_{Q,r}(h_{j,k})^2\right)^{1/2}\right\|_p\\
 &\lesssim 2^s\|\Omega\|_1\prod_{j=1}^m\|f_j\|_{p_j}.
\end{align*}

For each fixed $s$ in either range, the $k$th component of $\mathcal B_s(\vf)$ is $T_k\coloneqq\sum_{i=1}^m Z_{i,k}$. With $\kappa\coloneqq\min(1,p)$, the triangle inequality in $\ell^2(\mathcal F,H)$ and the $\kappa$-power inequality in space give
\[
 \left\|\left(\sum_{k\in\mathcal F}\|T_k\|_H^2\right)^{1/2}\right\|_p^\kappa
 \leq\sum_{i=1}^m\left\|\left(\sum_{k\in\mathcal F}\|Z_{i,k}\|_H^2\right)^{1/2}\right\|_p^\kappa.
\]
The implicit constants are uniform in $s$ and $\mathcal F$. Monotone convergence along $\mathcal F=[-n,n]\cap\Z$ gives \eqref{low} under \eqref{mean} and \eqref{inftydecay} for $s\geq1$ with $c_{\vec p}=c_r$. At $s=0$, \eqref{zeroKernel} gives \eqref{L1block} even without cancellation, and $\|\Omega\|_1\lesssim_{m,d}\|\Omega\|_\infty$ gives \eqref{inftydecay}.

For $f_j\in L^{p_j}$ let $f_{j,n}\coloneqq f_j\one_{\{|x|\leq n,\,|f_j|\leq n\}}$. With $\varphi_\delta$ as in the proof of \Thmref{main}, the Schwartz functions $\varphi_\delta*f_{j,n}$ are bounded by $n$ and have $L^{p_j}$ norm at most $\|f_j\|_{p_j}$. For fixed $x$ they converge to $f_{j,n}$ at almost every $x-y_j$ by Lebesgue differentiation. Bounded convergence against the integrable kernel of \Subsecref{subsec:keypropositions} removes this smoothing. After this limit the integrands for the truncated functions are dominated independently of $n$ by
\[
 C_{k,s,A}\|\Omega\|_1\prod_{j=1}^m (1+|y_j|)^{-A}|f_j(x-y_j)|,\qquad A>d,
\]
which is integrable in $\vy$ by H\"older in each variable, including $p_j=\infty$. In both limits Fatou's lemma first in $(k,u)$ and then in $x$ for the $p$th powers proves all three estimates of \Propref{rough} on the full product.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{center}]{\texorpdfstring{Proof of \Lemref{center}}{Proof of Lemma~\ref*{center}}}\label{sec:center}
To prove \Lemref{center}, we group the coefficients in \eqref{eq:cubeexpansion} by their $H$-norms. The cardinality bound \eqref{fiber} controls the cost of this grouping in \eqref{class}. Summing the resulting estimates gives \eqref{central} uniformly over finite sets of physical scales.
\begin{proof}
For fixed $s$ and a finite nonempty $\mathcal F\subsetneq\Z$ the sequence is
\[
 \mathcal B_s(\vf)|_{\mathcal F}=\{T_{b_{s,u}(2^k\cdot)}(\vf)\}_{k\in\mathcal F,\,u\in[1,2]},
 \qquad b_{s,u}=\Psi_s\widehat K_u,\qquad H=L^2([1,2],\dd u/u).
\]
By homogeneity we may assume $\|\Omega\|_\infty=1$. For every $\alpha\in\mathbb N_0^{md}$,
\begin{equation}\label{fourierdecay}
 |\partial^\alpha\widehat K_u(\vx)|\lesssim_\alpha
 (1+|\vx|)^{-1/2},\qquad 1\leq u\leq2.
\end{equation}
In fact, differentiation under the integral gives
\[
 \partial^\alpha\widehat K_u(\vx)=\frac{(-2\pi i)^{|\alpha|}}{u}\int_{\Sph^{md-1}}\Omega(\theta)\theta^\alpha\int_{u/2}^{u}r^{|\alpha|}e^{-2\pi i r\theta\cdot\vx}\dd r\dd\sigma(\theta).
\]
On $[1/2,2]$ both $r^{|\alpha|}$ and its derivative are bounded. The absolute estimate and one integration by parts, including both boundary terms, bound the inner integral by $C_\alpha\min(1,|\theta\cdot\vx|^{-1})$, interpreted as $C_\alpha$ at zero. For $|\vx|\geq2$, $t=\theta\cdot\vx/|\vx|$ has density $c_{md}(1-t^2)^{(md-3)/2}$ under $\sigma$. This density is bounded for $|t|\leq1/2$ even if $md=2$, and integrable elsewhere. Hence
\begin{align*}
 \int_{\Sph^{md-1}}\min(1,|\vx\cdot\theta|^{-1})\dd\sigma(\theta)
 &\lesssim |\vx|^{-1}+\int_0^{1/2}\min(1,(|\vx|t)^{-1})\dd t\\
 &\lesssim |\vx|^{-1}\log(2+|\vx|).
\end{align*}
For $|\vx|<2$ the same integral is bounded by the surface measure. This proves \eqref{fourierdecay}. Plancherel also gives
\begin{equation}\label{derL2}
 \sup_{u\in[1,2]}\norm{\partial^\alpha\widehat K_u}_2\lesssim_\alpha1,
\end{equation}
since $Y^\alpha K_u$ is bounded on a fixed annulus. By \eqref{joint}, $\|\partial^\beta\Psi_s\|_\infty\lesssim_\beta 2^{-s|\beta|}$ and $|\vx|\geq2^{s-1}$ on $\supp\Psi_s$. Thus for $s\geq1$ the product rule gives
\[
 \sup_{1\leq u\leq2}
 \left(2^{s/2}\|\partial^\alpha b_{s,u}\|_\infty+\|\partial^\alpha b_{s,u}\|_2\right)\lesssim_\alpha1 .
\]

\smallskip\noindent\textit{Fourier series on frequency cubes.} Let $\eta,\ell\in(\Z^d)^m$ and let $\phi\in C_c^\infty((-1,1)^{md})$ satisfy $\sum_{\eta\in\Z^{md}}\phi(\vx-\eta)=1$. We expand $\phi(v)b_{s,u}(\eta+v)$ on $[-2,2]^{md}$ and multiply its periodic extension by $\prod_{j=1}^m\widetilde\phi_d(v_j)$, with $\widetilde\phi_d\in C_c^\infty((-2,2)^d)$ equal to one on $[-1,1]^d$. The factors and coefficients are
\begin{align*}
 \gamma_{a,l}(\zeta)&\coloneqq\widetilde\phi_d(\zeta-a)e^{2\pi i l\cdot(\zeta-a)/4},\\
 c_{\eta,\ell}(u)&\coloneqq4^{-md}\int_{[-2,2]^{md}}\phi(v)b_{s,u}(\eta+v)e^{-2\pi i\ell\cdot v/4}\dd v,
\end{align*}
where $a,l\in\Z^d$, $\zeta\in\R^d$, $\eta,\ell\in\Z^{md}$ and $u\in[1,2]$. We regard $c_{\eta,\ell}$ as a vector in $H=L^2([1,2],\dd u/u)$. Fourier inversion on the period cube gives
\begin{equation}\label{eq:cubeexpansion}
 b_{s,u}(\vx)=\sum_{\ell\in\Z^{md}}\sum_{\eta\in\Z^{md}}c_{\eta,\ell}(u)\prod_{j=1}^m\gamma_{\eta_j,\ell_j}(\xi_j).
\end{equation}
For fixed $s$ only finitely many $\eta$ can contribute as $u$ varies. On $\supp\phi$, $|v_j|\leq\sqrt d$, and $\eta+v\in\supp\Psi_s$ requires $2^{s-1}\leq\max_j|\eta_j+v_j|\leq 2^{s+1}$. For each integer $M\geq1$, integration by parts with $(1-\Delta_v)^M$ and Cauchy--Schwarz on the overlapping cubes give
\begin{align*}
 |c_{\eta,\ell}(u)|
 &\lesssim_M(1+|\ell|)^{-2M}\sum_{|\alpha|\leq2M}
 \int_{\eta+[-1,1]^{md}}|\partial^\alpha b_{s,u}(\zeta)|\dd\zeta,\\
 \sum_{\eta\in\Z^{md}}|c_{\eta,\ell}(u)|^2
 &\lesssim_M(1+|\ell|)^{-4M}\sum_{|\alpha|\leq2M}\|\partial^\alpha b_{s,u}\|_2^2.
\end{align*}
Using \eqref{fourierdecay}, \eqref{derL2} and the product rule, we integrate the squared estimates against $\dd u/u$. Taking $M=\lceil N/2\rceil$ gives, for each $N>0$,
\begin{align}
 \sup_{\eta\in\Z^{md}}\norm{c_{\eta,\ell}}_H
 &\leq C_N(1+|\ell|)^{-N}2^{-s/2}\eqqcolon a_\ell,\label{supcoef}\\
 \left(\sum_{\eta\in\Z^{md}}\norm{c_{\eta,\ell}}_H^2\right)^{1/2}
 &\leq C_N(1+|\ell|)^{-N}\eqqcolon b_\ell.\label{l2coef}
\end{align}
Grouping by $\|c_{\eta,\ell}\|_H$ gives one partition for all $u$ and all physical scales $k$.

\smallskip\noindent\textit{Fiber cardinality and the physical-scale sum.} Fix $\ell\in\Z^{md}$. For a nonempty subset $E$ of the finite set $\{\eta:\|c_{\eta,\ell}\|_H>0\}$, write $N_E\coloneqq\#E$ and define
\[
 d_i(a)\coloneqq\#\{\eta\in E:\eta_i=a\},\qquad a\in\Z^d,\quad 1\leq i\leq m.
\]
To partition $E$ into $F_0,\ldots,F_m$, place $\eta$ in $F_i$ for the least $i\in[m]$ satisfying $d_i(\eta_i)\leq N_E^{1-1/m}$, or in $F_0$ if none exists. Every coordinate-$i$ fiber of $F_i$ ($i\geq1$) has at most $N_E^{1-1/m}$ elements. For $F_0$ set
\[
 P_i\coloneqq\{a\in\Z^d:d_i(a)>N_E^{1-1/m}\},\qquad 1\leq i\leq m.
\]
Since $\sum_{a\in\Z^d} d_j(a)=N_E$, we have $\#P_j\leq N_E^{1/m}$. Since $F_0\subseteq\prod_{j=1}^m P_j$, for each $a\in\Z^d$,
\[
 \#\{\eta\in F_0:\eta_1=a\}\leq\prod_{j=2}^m\#P_j\leq N_E^{1-1/m}.
\]
Thus we may use $i=1$ on $F_0$. Writing $\eta_{-i}=(\eta_j)_{j\ne i}$ and inserting $a$ at position $i$ in $(a,\eta_{-i})$, we have on each nonempty piece $F$ a distinguished $i$ such that
\begin{equation}\label{fiber}
 \sup_{a\in\Z^d}\#\{\eta_{-i}:(a,\eta_{-i})\in F\}
 \leq N_E^{1-1/m}.
\end{equation}
Fix $C_0=3\sqrt d$ and choose $s_0\in\mathbb N$ with $2^{s_0-1}>C_0+\sqrt d$. We refine each piece by the pattern of low coordinates $|\eta_j|\leq C_0$ and high coordinates $|\eta_j|>C_0$. For $s\geq s_0$ every resulting piece with a nonzero coefficient has at least one high coordinate, since $\max_j|\eta_j+v_j|\geq2^{s-1}$ at a point of $\supp\phi$. Moreover all $|\eta_j|\leq2^{s+1}+\sqrt d$, and \eqref{fiber} persists under the refinement.

For $k\in\Z$ and $a,l\in\Z^d$, let $V_{k,a,l}$ be the frequency-cube multiplier with
\[
 \widehat{V_{k,a,l}f}(\xi)=\widetilde\phi_d(2^k\xi-a)e^{2\pi i l\cdot(2^k\xi-a)/4}\widehat f(\xi).
\]
The symbol $\gamma_{a,l}(2^k\xi)$ is supported in a cube of side $O(2^{-k})$ centered at $2^{-k}a$. For fixed $\ell$ and a piece $F$, the corresponding term of \eqref{eq:cubeexpansion} at $2^k\vx$ acts by
\[
 T_{F,\ell,k}(\vf)(x)\coloneqq\sum_{\eta\in F}c_{\eta,\ell}\prod_{j=1}^m V_{k,\eta_j,\ell_j}f_j(x)\in H.
\]
Each factor uses the same $k$. For high coordinates, Plancherel gives
\begin{equation}\label{highV}
 \sum_{k\in\Z}\sum_{\substack{a\in\Z^d\\C_0<|a|\leq C2^s}}\norm{V_{k,a,l}f}_2^2
 \lesssim (1+s)\norm f_2^2.
\end{equation}
For fixed $k,\xi$, at most $O_d(1)$ lattice points $a$ contribute. A high coordinate requires $C_0-2\sqrt d\leq |2^k\xi|\leq C2^s+2\sqrt d$, allowing at most $O_d(1+s)$ integers $k$. The exponential has modulus one. For low coordinates we set $B_0=d+1$ and use the kernel bound
\[
 2^{-kd}\big|\check{\widetilde\phi}_d(2^{-k}y+l/4)\big|
 \lesssim_d 2^{-kd}(1+|l|)^{d+1}(1+2^{-k}|y|)^{-d-1}.
\]
Summing on $|y|\leq2^k$ and the annuli $2^{k+n-1}<|y|\leq2^{k+n}$, $n\geq1$, gives
\begin{equation}\label{lowV}
 \sup_{\substack{k\in\Z,\ a\in\Z^d\\|a|\leq C_0}}|V_{k,a,l}f(x)|
 \lesssim(1+|l|)^{B_0} Mf(x).
\end{equation}

Assume $\|c_{\eta,\ell}\|_H\leq A$ on $F$. With $D_F\coloneqq\sup_{a\in\Z^d}\#\{\eta\in F:\eta_i=a\}$ we have, by \eqref{fiber},
\[
 \sup_{a\in\Z^d}\sum_{\substack{\eta\in F\\ \eta_i=a}}\|c_{\eta,\ell}\|_H^2
 \leq A^2 D_F\leq A^2 N_E^{1-1/m}.
\]
Let $\pi_j(F)\coloneqq\{\eta_j:\eta\in F\}$. To use this coefficient sum once, we first group by the complementary tuple. For $k\in\mathcal F$ and $\eta_{-i}\in(\Z^d)^{m-1}$ set
\[
 C_{k,\eta_{-i}}(x)\coloneqq\sum_{\substack{a\in\Z^d\\(a,\eta_{-i})\in F}}c_{(a,\eta_{-i}),\ell}V_{k,a,\ell_i}f_i(x).
\]
The two square functions are
\begin{align*}
 U_k(x)&\coloneqq\left(\sum_{\eta_{-i}\in(\Z^d)^{m-1}}\|C_{k,\eta_{-i}}(x)\|_H^2\right)^{1/2},\\
 W_{j,k}(x)&\coloneqq\left(\sum_{a\in\pi_j(F)}|V_{k,a,\ell_j}f_j(x)|^2\right)^{1/2},\qquad j\in[m]\setminus\{i\}.
\end{align*}
At fixed $k$ we have the identity in $H$
\[
 T_{F,\ell,k}(\vf)(x)=
 \sum_{\eta_{-i}\in\prod_{j\ne i}\pi_j(F)} C_{k,\eta_{-i}}(x)
 \prod_{j\ne i} V_{k,\eta_j,\ell_j}f_j(x).
\]
An empty sum in $C_{k,\eta_{-i}}$ is zero. Cauchy--Schwarz in $\eta_{-i}$ gives
\begin{align}
 \|T_{F,\ell,k}(\vf)(x)\|_H
 &\leq U_k(x)\left(\sum_{\eta_{-i}\in\prod_{j\ne i}\pi_j(F)}\prod_{j\ne i}|V_{k,\eta_j,\ell_j}f_j(x)|^2\right)^{1/2}\notag\\
 &=U_k(x)\prod_{j\ne i} W_{j,k}(x).\label{CS}
\end{align}
If $i$ is high, for each fixed $k,\xi$ only boundedly many $a$ contribute, independently of $F$. Plancherel for $H$-valued functions and Cauchy--Schwarz in those $a$ give
\begin{align}
 \left\|\left(\sum_{k\in\mathcal F} U_k^2\right)^{1/2}\right\|_2^2
 &=\sum_{k\in\mathcal F}\int_{\R^d}U_k(x)^2\dd x\notag\\
 &=\sum_{k\in\mathcal F}\sum_{\eta_{-i}\in(\Z^d)^{m-1}}\int_{\R^d}
 \left\|\sum_{a:\,(a,\eta_{-i})\in F} c_{(a,\eta_{-i}),\ell}
 \widehat{V_{k,a,\ell_i}f_i}(\xi)\right\|_H^2\dd\xi\notag\\
 &\lesssim\sum_{k\in\mathcal F}\sum_{a\in\pi_i(F)}
 \|V_{k,a,\ell_i}f_i\|_2^2\sum_{\substack{\eta\in F\\\eta_i=a}}\|c_{\eta,\ell}\|_H^2\notag\\
 &\leq A^2D_F\sum_{k\in\mathcal F}\sum_{a\in\pi_i(F)}\|V_{k,a,\ell_i}f_i\|_2^2\notag\\
 &\lesssim A^2D_F(1+s)\|f_i\|_2^2.\label{eq:highdist}
\end{align}
The sum at fixed $a$ costs $A^2D_F$ once. Each $W_{j,k}$ counts a projected cube only once.
If $i$ is low, $\pi_i(F)\subseteq\{a\in\Z^d:|a|\leq C_0\}$ and $\#\pi_i(F)\lesssim_{d,C_0}1$. The triangle inequality in $\ell^2_{\eta_{-i}}(H)$, followed by \eqref{fiber} and \eqref{lowV}, gives
\begin{align}
 U_k(x)
 &\leq\sum_{a\in\pi_i(F)} |V_{k,a,\ell_i}f_i(x)|
 \left(\sum_{\substack{\eta\in F\\\eta_i=a}}\|c_{\eta,\ell}\|_H^2\right)^{1/2}\notag\\
 &\leq A D_F^{1/2}\sum_{a\in\pi_i(F)} |V_{k,a,\ell_i}f_i(x)|\notag\\
 &\lesssim A D_F^{1/2}(1+|\ell|)^{B_0} Mf_i(x).\label{eq:lowdist}
\end{align}
A low cube can meet the origin at every scale. Thus in \eqref{CS} we sum squares in $k$ at one high position and take suprema elsewhere. Write $Z_k(x)\coloneqq\|T_{F,\ell,k}(\vf)(x)\|_H$.
If $i$ is low, fix a high $j_0\ne i$ for all of $F$, as permitted by the split after \eqref{fiber}. Pointwise,
\begin{align*}
 \left(\sum_{k\in\mathcal F}Z_k^2\right)^{1/2}
 &\leq\left(\sum_{k\in\mathcal F}U_k^2\right)^{1/2}\prod_{j\ne i}\sup_{k\in\mathcal F} W_{j,k}
 && (i\text{ high}),\\
 \left(\sum_{k\in\mathcal F}Z_k^2\right)^{1/2}
 &\leq\sup_{k\in\mathcal F}U_k\left(\sum_{k\in\mathcal F}W_{j_0,k}^2\right)^{1/2}
 \prod_{j\notin\{i,j_0\}}\sup_{k\in\mathcal F}W_{j,k}
 && (i\text{ low}).
\end{align*}
For $j\ne i$, \eqref{highV} and \eqref{lowV} yield
\begin{align*}
 \left\|\sup_{k\in\mathcal F}W_{j,k}\right\|_2
 &\leq\left\|\left(\sum_{k\in\mathcal F}W_{j,k}^2\right)^{1/2}\right\|_2
 \lesssim (1+s)^{1/2}\|f_j\|_2 && (j\text{ high}),\\
 \left\|\sup_{k\in\mathcal F}W_{j,k}\right\|_2
 &\lesssim (1+|\ell|)^{B_0}\|f_j\|_2 && (j\text{ low}).
\end{align*}
In either case only $U_k$ contributes $AD_F^{1/2}$, by \eqref{eq:highdist} or \eqref{eq:lowdist} and the $L^2$ maximal theorem. Applying H\"older with exponent $m$ to the $2/m$-th power of each factor gives
\begin{align}
 &\left\|\left\{\sum_{\eta\in F}c_{\eta,\ell}
 \prod_{j=1}^m V_{k,\eta_j,\ell_j}f_j\right\}_{k\in\mathcal F}\right\|_{L^{2/m}(\HH)}\notag\\*
 &\quad\lesssim A N_E^{(m-1)/(2m)}(1+s)^{m/2}
 (1+|\ell|)^{mB_0}\prod_{j=1}^m\norm{f_j}_2.\label{class}
\end{align}
All constants are independent of the finite set of physical scales.

\smallskip\noindent\textit{Summation over the coefficient sizes.} Since $(m-1)/(2m)<1/2$ in \eqref{class}, we can retain a power of the supremum in \eqref{supcoef}. For $\ell\in\Z^{md}$ let
\[
 E_h\coloneqq\{\eta\in\Z^{md}:2^{-h-1}a_\ell<\norm{c_{\eta,\ell}}_H\leq2^{-h}a_\ell\},\quad h\in\{0,1,2,\ldots\}.
\]
For $E=E_h\ne\varnothing$ and $A=2^{-h}a_\ell$, \eqref{l2coef} gives $N_{E_h}\leq4b_\ell^2/A^2$. Thus the coefficient factor in \eqref{class} satisfies
\begin{equation}\label{eq:classpower}
 (2^{-h}a_\ell)N_{E_h}^{(m-1)/(2m)}\lesssim(2^{-h}a_\ell)^{1/m}b_\ell^{1-1/m}.
\end{equation}
There are at most $(m+1)2^m$ pieces per class. Let $\kappa_0\coloneqq2/m\leq1$. Inserting \eqref{supcoef} and \eqref{l2coef} into \eqref{eq:classpower} gives
\[
 (2^{-h}a_\ell)^{1/m}b_\ell^{1-1/m}\lesssim_N 2^{-h/m}2^{-s/(2m)}(1+|\ell|)^{-N}.
\]
Let $\mathcal B_{s,M,\mathcal F}$ be the sequence indexed by $k\in\mathcal F$ with each component's Fourier series truncated to $|\ell|\leq M$. The $\kappa_0$-power inequality in space and the triangle inequality in $\HH$ give
\begin{align*}
 \norm{\mathcal B_{s,M,\mathcal F}(\vf)}_{L^{\kappa_0}(\HH)}^{\kappa_0}
 &\lesssim (1+s)^{m\kappa_0/2}2^{-s\kappa_0/(2m)}\prod_{i=1}^m\norm{f_i}_2^{\kappa_0}\\
 &\qquad\times\sum_{h=0}^\infty 2^{-h\kappa_0/m}\sum_{\ell\in\Z^{md}}(1+|\ell|)^{-(N-mB_0)\kappa_0}\\
 &\lesssim (1+s)^{m\kappa_0/2}2^{-s\kappa_0/(2m)}\prod_{i=1}^m\norm{f_i}_2^{\kappa_0}.
\end{align*}
The sums converge for $N>mB_0+md/\kappa_0$. Taking the $\kappa_0$-th root gives
\[
 \|\mathcal B_{s,M,\mathcal F}(\vf)\|_{L^{2/m}(\HH)}
 \lesssim(1+s)^{m/2}2^{-s/(2m)}\prod_{j=1}^m\|f_j\|_2
 \lesssim 2^{-s/(4m)}\prod_{j=1}^m\|f_j\|_2 .
\]
For fixed $s$ only finitely many $\eta$ occur. The pointwise coefficient bounds before \eqref{supcoef} give absolute convergence uniform in $\vx,u$, and $\prod_{j=1}^m|\widehat f_j(\xi_j)|$ is integrable on $\R^{md}$. Therefore the truncated terms converge in $H$ for each $x,k$. Fatou's lemma as $M\to\infty$, monotone convergence along $\mathcal F=[-n,n]\cap\Z$, and homogeneity prove \eqref{central}.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:localcomp}]{\texorpdfstring{Proof of \Lemref{lem:localcomp}}{Proof of Lemma~\ref*{lem:localcomp}}}\label{sec:mixed}
We prove \Lemref{lem:localcomp} by comparing the squares on each dyadic cube. For $0<p\leq2$ we use concavity along a nested chain. For $p>2$ the assumption $v>p$ allows a maximal estimate on the dual space.
\begin{proof}
Let $S\coloneqq(\sum_{k\in\mathcal F}\|Z_k\|_H^2)^{1/2}$, $\mathcal Q\coloneqq\bigcup_{k\in\mathcal F}\mathcal D(2^{k+h})$, and $k(Q)\coloneqq\log_2\ell_Q-h$. We may assume $\|Z_*\|_p<\infty$, where
\[
 z_Q=\left(\av_Q\|Z_{k(Q)}(x)\|_H^v\dd x\right)^{1/v},\qquad
 Z_*^2=\sum_{Q\in\mathcal Q}\one_Q z_Q^2.
\]
If $z_Q=0$, then $Z_{k(Q)}=0$ almost everywhere on $Q$. Thus $S=0$ almost everywhere on $\{Z_*=0\}$, and we omit cubes with $z_Q=0$.

\smallskip\noindent\textit{The range $0<p\leq2$.} Set $a\coloneqq p/2$ and $D_Q\coloneqq\sum_{P\in\mathcal Q:\,Q\subseteq P}z_P^2$. Since $0<D_Q\leq Z_*^2$ on $Q$, concavity of $t^a$ gives
\[
 Z_*^{p-2}\leq D_Q^{a-1}\quad\text{on }Q,\qquad
 aD_Q^{a-1}z_Q^2\leq D_Q^a-(D_Q-z_Q^2)^a .
\]
At each $x$ the cubes containing $x$ are nested. Ordered by decreasing side length, the values $D_Q$ are the partial sums of $z_Q^2$ on this finite chain. The differences on the right therefore sum to $Z_*(x)^p$. Since $v>2$, H\"older on each cube yields
\begin{align*}
 \int_{\{Z_*>0\}} S^2 Z_*^{p-2}\dd x
 &\leq\sum_{Q\in\mathcal Q}D_Q^{a-1}\int_Q\|Z_{k(Q)}(x)\|_H^2\dd x\\
 &\leq\sum_{Q\in\mathcal Q}|Q| D_Q^{a-1}z_Q^2
 \leq a^{-1}\int_{\R^d} Z_*^p\dd x .
\end{align*}
This proves \eqref{localcomp} for $p=2$. For $p<2$, H\"older with exponents $1/a$ and $1/(1-a)$ gives
\[
 \|S\|_p^p\leq
 \left(\int_{\{Z_*>0\}} S^2 Z_*^{p-2}\dd x\right)^a
 \left(\int_{\R^d}Z_*^p\dd x\right)^{1-a}\leq a^{-a}\|Z_*\|_p^p.
\]

\smallskip\noindent\textit{The range $p>2$.} Set $b\coloneqq(v/2)'$ and $t\coloneqq(p/2)'$. Since $v>p$, we have $1<b<t$. For $0\leq w\in L^t(\R^d)$, H\"older with exponents $v/2$ and $b$ on $Q$ gives
\[
 \av_Q \|Z_{k(Q)}(x)\|_H^2 w(x)\dd x
 \leq z_Q^2\left(\av_Q w^b\right)^{1/b}.
\]
For each $x\in Q$ the average of $w^b$ is at most a dimensional constant times $M(w^b)(x)$. Hence the maximal inequality at $t/b>1$ gives
\begin{align*}
 \int_{\R^d} S^2w\dd x
 &\lesssim\int_{\R^d} Z_*^2[M(w^b)]^{1/b}\dd x\\
 &\lesssim\|Z_*\|_p^2\|M(w^b)\|_{t/b}^{1/b}
 \lesssim_{p,v}\|Z_*\|_p^2\|w\|_t.
\end{align*}
The weighted inequality gives \eqref{localcomp} by $L^{p/2}$ duality, first for $\min(S^2,N)\one_{B(0,N)}$ and then by monotone convergence as $N\to\infty$. The constants are independent of the sequence $(Z_k)$ and $\mathcal F$.
\end{proof}
\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:r19localdecay}]{\texorpdfstring{Proof of \Lemref{lem:r19localdecay}}{Proof of Lemma~\ref*{lem:r19localdecay}}}
We deduce \Lemref{lem:r19localdecay} from the single physical scale $k=0$ in \eqref{central}. The global decay in \eqref{mixedglobal2} and the spatial decay in \eqref{mixedLone} give \eqref{mixedlocal2} on $Q$. Interpolating on the same measure $\lambda_Q$ yields \eqref{r14unifiedlocal} uniformly for $1<r<2$.
\begin{proof}
By homogeneity we may assume $\|\Omega\|_\infty=1$. Write $\kappa_0\coloneqq2/m$. For Schwartz functions $F_j$, recall that
\[
 V(\vec F)(x)=\left\{\int_{\R^{md}}K_u(Y)\prod_{j=1}^m(P_jF_j)(x-y_j)\dd Y\right\}_{1\leq u\leq2}.
\]
Since $|K_u(Y)|\lesssim\prod_{j=1}^m\one_{B(0,2)}(y_j)$, we have
\[
 \|V(\vec F)(x)\|_H\lesssim\prod_{j=1}^m G_j(x)
 \quad\text{with}\quad G_j\coloneqq\one_{B(0,2)}*|P_j F_j|.
\]
Young's inequality, Cauchy--Schwarz, and Plancherel give $\|G_j\|_2+\|G_j\|_\infty\lesssim\|F_j\|_2$. Applying H\"older to $\prod_{j=1}^m G_j^{\kappa_0}$ with all exponents equal to $m$, we obtain
\[
 \|V(\vec F)\|_{L^{\kappa_0}(H)}+\|V(\vec F)\|_{L^\infty(H)}
 \lesssim\prod_{j=1}^m\|F_j\|_2.
\]

At physical scale $k=0$, let $C_0\in\mathbb N$ satisfy $2^{-C_0}<c_0$. For $l<L-C_0$ we have $\max_j|\xi_j|\leq2^{l+1}\leq2^{L-C_0}$ on $\supp\Psi_l$, where the distinguished symbol vanishes. By \eqref{joint},
\[
 V(\vec F)=\sum_{l\geq L-C_0} V_l\quad\text{and}\quad
 V_l\coloneqq\{T_{b_{l,u}}(P_1F_1,\ldots,P_mF_m)\}_{1\leq u\leq2}.
\]
The joint Fourier support is compact and avoids zero. Thus the sum is finite for each tuple of symbols, although its length can vary with the symbols. When $L\geq s_0+C_0$, each $l$ in the sum is at least $s_0$. The $k=0$ component in \eqref{central} satisfies
\[
 \|V_l\|_{L^{\kappa_0}(H)}
 \leq\|\mathcal B_l(P_1F_1,\ldots,P_mF_m)\|_{L^{\kappa_0}(\HH)}
 \lesssim 2^{-cl}\prod_{j=1}^m\|F_j\|_2.
\]
Since $\kappa_0\leq1$, we get
\begin{align*}
 \|V(\vec F)\|_{L^{\kappa_0}(H)}^{\kappa_0}
 &\leq\sum_{l\geq L-C_0}\|V_l\|_{L^{\kappa_0}(H)}^{\kappa_0}\\
 &\lesssim\sum_{l\geq L-C_0}2^{-cl\kappa_0}\prod_{j=1}^m\|F_j\|_2^{\kappa_0}
 \lesssim 2^{-cL\kappa_0}\prod_{j=1}^m\|F_j\|_2^{\kappa_0}.
\end{align*}
For $1\leq L<s_0+C_0$ the bound by $\prod_{j=1}^m G_j$ gives the same estimate with a larger fixed constant. Using $\|V\|_H^2=\|V\|_H^{2/m}\|V\|_H^{2-2/m}$ pointwise gives
\begin{equation}\label{mixedglobal2}
 \|V(\vec F)\|_{L^2(H)}\leq\|V(\vec F)\|_{L^{2/m}(H)}^{1/m}\|V(\vec F)\|_{L^\infty(H)}^{1-1/m}\lesssim2^{-cL/m}\prod_{j=1}^m\|F_j\|_2.
\end{equation}
Approximation in each $L^2(\R^d)$ extends \eqref{mixedglobal2} to all $L^2$ tuples. The $L^\infty(H)$ bound above identifies the limit with the integral defining $V$.

For $\ell_Q=1$ the measure in \eqref{mixedavg} is $\dd\lambda_Q(z)=(1+|z-c_Q|)^{-B}\dd z$. We next localize \eqref{mixedglobal2}. For $x\in Q$, $0<a\leq C$, and $A>d$, each term of the kernel bound for $P_j$ satisfies
\[
 \int_{|y|\leq2}a^{-d}(1+|x-y-z|/a)^{-A}\dd y
 \lesssim_{A,d}
 \begin{cases}
  1,&|z-c_Q|\leq 4+2\sqrt d,\\
  a^{A-d}|z-c_Q|^{-A},&|z-c_Q|>4+2\sqrt d.
 \end{cases}
\]
The integral over $\R^d$ bounds the first case. In the second, $|x-y-z|\geq |z-c_Q|/2$ and $a^{A-d}\leq C^{A-d}$. Tonelli therefore gives, uniformly for $x\in Q$,
\[
 G_j(x)=\int_{|y|\leq2}|P_j F_j(x-y)|\dd y
 \lesssim_A\int_{\R^d}|F_j(z)|(1+|z-c_Q|)^{-A}\dd z.
\]
In particular the same majorant applies with each projection kernel replaced by its absolute value. Whenever the following weighted integrals are finite, $V$ converges absolutely on $Q$ and satisfies
\begin{equation}\label{mixedLone}
 \|V(\vec F)\|_{L^\infty(Q,H)}\lesssim_A\prod_{j=1}^m\int_{\R^d}|F_j(z)|(1+|z-c_Q|)^{-A}\dd z.
\end{equation}
Let $S_0\coloneqq B(c_Q,C_d)$ and $S_l\coloneqq B(c_Q,2^l C_d)\setminus B(c_Q,2^{l-1}C_d)$ for $l\geq1$, with $C_d=4+2\sqrt d$. For $F_j\in L^2(\lambda_Q)$ set $F_{j,l}\coloneqq F_j\one_{S_l}$. Since $\dd\lambda_Q\eqsim_{B,d}2^{-Bl}\dd z$ on $S_l$, each $F_{j,l}$ belongs to $L^2(\R^d)$ and $\sum_{l\geq0}2^{-Bl}\|F_{j,l}\|_2^2\eqsim_{B,d} E_{Q,2}(F_j)^2$. Cauchy--Schwarz gives
\[
 \int_{S_l}|F_{j,l}(z)|(1+|z-c_Q|)^{-A}\dd z
 \lesssim_A 2^{-(A-d/2)l}\|F_{j,l}\|_2,\qquad l\geq0.
\]
Since $|Q|=1$, the local $L^2(Q,H)$ norm is bounded by both the global $L^2(H)$ norm and the local $L^\infty(Q,H)$ norm. Taking the geometric mean of these two bounds, using \eqref{mixedLone} and \eqref{mixedglobal2}, gives
\begin{align*}
 \|V(\{F_{j,l_j}\}_{j=1}^m)\|_{L^2(Q,H)}
 &\leq\|V(\{F_{j,l_j}\}_{j=1}^m)\|_{L^\infty(Q,H)}^{1/2}\|V(\{F_{j,l_j}\}_{j=1}^m)\|_{L^2(H)}^{1/2}\\
 &\lesssim_A 2^{-cL/(2m)}\prod_{j=1}^m2^{-(A-d/2)l_j/2}\|F_{j,l_j}\|_2.
\end{align*}
Taking $A=B+d/2+4$, we may sum all indices independently since
\[
 \sum_{l=0}^\infty2^{-(A-d/2)l/2}\|F_{j,l}\|_2
 \leq\left(\sum_{l=0}^\infty2^{-4l}\right)^{1/2}
 \left(\sum_{l=0}^\infty2^{-Bl}\|F_{j,l}\|_2^2\right)^{1/2}
 \lesssim_B E_{Q,2}(F_j).
\]
For $F_j^{[M]}\coloneqq\sum_{l=0}^M F_{j,l}$ this proves, uniformly in $M$,
\[
 \|V(\vec F^{[M]})\|_{L^2(Q,H)}
 \leq\sum_{0\leq l_1,\ldots,l_m\leq M}\|V(F_{1,l_1},\ldots,F_{m,l_m})\|_{L^2(Q,H)}
 \lesssim_B2^{-cL/(2m)}\prod_{j=1}^m E_{Q,2}(F_j).
\]
To identify the limit, we use \eqref{mixedLone} with $A=B$ and telescope in the $m$ arguments. The inclusion $L^2(\lambda_Q)\hookrightarrow L^1(\lambda_Q)$ and dominated convergence give
\[
 \|V(\vec F)-V(\vec F^{[M]})\|_{L^\infty(Q,H)}
 \lesssim_B\sum_{i=1}^m E_{Q,1}(F_i-F_i^{[M]})\prod_{j\ne i}E_{Q,1}(F_j)
 \longrightarrow0.
\]
Since $|Q|=1$, the same convergence holds in $L^2(Q,H)$. Hence
\begin{equation}\label{mixedlocal2}
 \|V(\vec F)\|_{L^2(Q,H)}\lesssim_B 2^{-cL/(2m)}\prod_{j=1}^m E_{Q,2}(F_j).
\end{equation}

With the complex bilinear pairing
$\langle V(\vec F),g\rangle\coloneqq\int_Q\int_1^2 V(\vec F)(x,u)g(x,u)\dd u/u\dd x$,
\eqref{mixedLone} at $A=B$ and \eqref{mixedlocal2} yield
\begin{align*}
 |\langle V(\vec F),g\rangle|&\lesssim_B\prod_{j=1}^m\|F_j\|_{L^1(\lambda_Q)}\|g\|_{L^1(Q,H)},\\
 |\langle V(\vec F),g\rangle|&\lesssim_B 2^{-cL/(2m)}\prod_{j=1}^m\|F_j\|_{L^2(\lambda_Q)}\|g\|_{L^2(Q,H)}.
\end{align*}
Let $F_j,g$ be simple functions normalized by $\|F_j\|_{L^r(\lambda_Q)}=\|g\|_{L^r(Q,H)}=1$. For $\vartheta\coloneqq2(1-1/r)$ and $0\leq\Re z\leq1$, define
\[
 F_{j,z}\coloneqq\frac{F_j}{|F_j|}|F_j|^{r(1-z/2)},\qquad
 g_z\coloneqq\frac{g}{\|g\|_H}\|g\|_H^{r(1-z/2)},
\]
with value zero on the respective zero sets. The scalar pairing of these functions is a finite sum of exponentials, analytic and bounded on the strip. For $t\in\R$,
\begin{align*}
 \|F_{j,it}\|_{L^1(\lambda_Q)}&=\|F_{j,1+it}\|_{L^2(\lambda_Q)}^2=\int_{\R^d}|F_j|^r\dd\lambda_Q=1,\\
 \|g_{it}\|_{L^1(Q,H)}&=\|g_{1+it}\|_{L^2(Q,H)}^2=\int_Q\|g(x)\|_H^r\dd x=1.
\end{align*}
Since $r(1-\vartheta/2)=1$, the three-lines theorem at $\vartheta$ and homogeneity give
\[
 |\langle V(\vec F),g\rangle|\lesssim_B 2^{-c\vartheta L/(2m)}\prod_{j=1}^m\|F_j\|_{L^r(\lambda_Q)}\|g\|_{L^r(Q,H)}.
\]
Simple tests are dense in $L^r(Q,H)$. Taking the supremum over these tests of norm one gives the $L^{r'}(Q,H)$ norm, with complex conjugation absorbed into $g$. Approximation by simple functions in $L^r(\lambda_Q)$ identifies the limit by \eqref{mixedLone}, since $L^r(\lambda_Q)\hookrightarrow L^1(\lambda_Q)$. Finally,
\[
 2^{-c\vartheta L/(2m)}=2^{-(c/m)(1-1/r)L}
 \quad\text{and}\quad c/m=1/(4m^2).
\]
The interpolated constant is bounded by the larger endpoint constant. Restoring $\|\Omega\|_\infty$ proves \eqref{r14unifiedlocal} uniformly in $Q,L$, and $1<r<2$.
\end{proof}

\Needspace{6\baselineskip}
\subsection[Proof of Lemma~\ref*{lem:projassembly}]{\texorpdfstring{Proof of \Lemref{lem:projassembly}}{Proof of Lemma~\ref*{lem:projassembly}}}
We prove \Lemref{lem:projassembly} by singling out the annular position $i$. For $p_i<\infty$, the vector-valued maximal inequality gives \eqref{mixedfiniteenergy}. For $p_i=\infty$ the Carleson estimate \eqref{mixedcar} and the embedding \eqref{mixedembedding} replace that inequality, even for $p<1$.
\begin{proof}
Recall that $a_k=2^{k-h_1}\leq b_k=2^{k+h_2}$ and $\widehat h_{j,k}(\xi)=\zeta_j(a_k\xi)\widehat f_j(\xi)$. For $x\in Q\in\mathcal D(b_k)$ and $v\geq0$ locally integrable, summing over concentric dilates of $Q$ in \eqref{mixedavg} gives
\begin{align*}
 \frac1{|Q|}\int_{\R^d}v(z)(1+|z-c_Q|/\ell_Q)^{-B}\dd z
 &\lesssim_B\sum_{l=0}^\infty2^{-l(B-d)}\av_{2^{l+1}Q}v(z)\dd z\\
 &\lesssim_{B,d} Mv(x).
\end{align*}
The comparison holds for every $x\in Q$ for which the maximal function is finite. Since the projection kernels are Schwartz dilates with uniformly bounded $L^1$ norms, $|h_{j,k}(z)|\lesssim Mf_j(z)$ for all $k\in\mathcal F$. Set
\[
 F_j\coloneqq[M((Mf_j)^r)]^{1/r}\quad(p_j<\infty)\quad\text{and}\quad F_j\coloneqq C\|f_j\|_\infty\quad(p_j=\infty).
\]
Then for $j\ne i$ and $Q\in\mathcal D(b_k)$,
\begin{equation}\label{eq:assemblylow28}
 E_{Q,r}(h_{j,k})\lesssim\operatorname*{ess\,inf}_Q F_j\quad\text{and}\quad \|F_j\|_{p_j}\lesssim\|f_j\|_{p_j}.
\end{equation}
The finite positions use the scalar maximal theorem at $p_j/r>1$ and $p_j>1$. At infinite exponents the bound follows from the uniform $L^1$ norms of the projection kernels.

\smallskip\noindent\textit{Finite annular exponent.} Suppose $p_i<\infty$. At each $k$ the cubes of side $b_k$ partition $\R^d$. Hence
\[
 \left(\sum_{Q\in\mathcal D(b_k)}\one_Q E_{Q,r}(h_{i,k})^2\right)^{r/2}
 =\sum_{Q\in\mathcal D(b_k)}\one_Q E_{Q,r}(h_{i,k})^r
 \lesssim M(|h_{i,k}|^r).
\]
Since $2/r>1$ and $p_i/r>1$, the Fefferman--Stein inequality~\Fullcite{FS} in $L^{p_i/r}(\ell^{2/r})$, followed by the $r$th root and the Littlewood--Paley inequality for $\zeta_i$, gives
\begin{align}
 \left\|\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(b_k)}\one_Q E_{Q,r}(h_{i,k})^2\right)^{1/2}\right\|_{p_i}
 &\lesssim\left\|\left(\sum_{k\in\mathcal F}|h_{i,k}|^2\right)^{1/2}\right\|_{p_i}\notag\\
 &\lesssim\|f_i\|_{p_i}.\label{mixedfiniteenergy}
\end{align}
The dilates at $a_k=2^{k-h_1}$ form a subfamily of the same dyadic annular projections for every $h_1$. Let $S_i$ denote the square function inside the norm on the left of \eqref{mixedfiniteenergy}. By \eqref{eq:assemblylow28}, the $p$th power of the left side of \eqref{eq:assembly28} is bounded by a constant times
\[
 \int_{\R^d} S_i(x)^p\prod_{j\ne i}F_j(x)^p\dd x
 \leq\|S_i\|_{p_i}^p\prod_{j\ne i}\|F_j\|_{p_j}^p
 \lesssim\prod_{j=1}^m\|f_j\|_{p_j}^p.
\]
Here the H\"older exponents $p_j/p$ are at least one even when $p<1$. If $p_i$ is the only finite exponent, then $p_i/p=1$.

\smallskip\noindent\textit{Infinite annular exponent.} Suppose $p_i=\infty$. For $Q\in\mathcal D(b_k)$ let $e_Q\coloneqq E_{Q,r}(h_{i,k})$ and $d_Q\coloneqq |Q|e_Q^2$. We first claim that the family $(d_Q)_Q$ satisfies the dyadic Carleson estimate
\begin{equation}\label{mixedcar}
 \sum_{\substack{k\in\mathcal F,\ Q\in\mathcal D(b_k)\\Q\subseteq Q_0}}d_Q\lesssim |Q_0|\|f_i\|_\infty^2
\end{equation}
for every dyadic cube $Q_0$. Write $R_0\coloneqq\ell_{Q_0}$ and $k_0\coloneqq\log_2 R_0-h_2$. The sum includes $Q_0$ precisely when $k_0\in\mathcal F$. Its strict descendants have $k<k_0$. Since $\lambda_Q$ has fixed finite mass and $r<2$, H\"older gives
\[
 d_Q\lesssim\int_{\R^d}|h_{i,k}(z)|^2(1+|z-c_Q|/b_k)^{-B}\dd z.
\]
For $k\in\mathcal F$ with $k\leq k_0$ define
\[
 W_{k,Q_0}(z)\coloneqq\sum_{\substack{Q\in\mathcal D(b_k)\\Q\subseteq Q_0}}(1+|z-c_Q|/b_k)^{-B}.
\]
The sum over all centers in the full grid of side $b_k$ is bounded by a constant since $B>d$. Thus $W_{k,Q_0}\lesssim_B1$. For $z\notin C_dQ_0$, with $C_d$ fixed sufficiently large, one has $|z-c_Q|\gtrsim_d|z-c_{Q_0}|$ for each summand. The number of cubes in the sum is $(R_0/b_k)^d$. Hence
\begin{align*}
 \int_{(C_dQ_0)^c}W_{k,Q_0}(z)\dd z
 &\lesssim (R_0/b_k)^d b_k^B\int_{\{|z-c_{Q_0}|\geq C_d R_0/2\}}|z-c_{Q_0}|^{-B}\dd z\\
 &\lesssim_B |Q_0|(b_k/R_0)^{B-d}.
\end{align*}
On the exterior of $C_dQ_0$, the uniform bound $\|h_{i,k}\|_\infty\lesssim\|f_i\|_\infty$ and the geometric sum in $b_k/R_0\leq1$ suffice. On $C_dQ_0$ decompose $f_i=f_i\one_{2C_dQ_0}+f_i\one_{(2C_dQ_0)^c}$, and let $h_{i,k}^{\rm loc}$ and $h_{i,k}^{\rm far}$ be their respective annular projections. By Plancherel and bounded overlap of the annuli,
\begin{align*}
 \sum_{\substack{k\in\mathcal F\\b_k\leq R_0}}\int_{C_dQ_0}|h_{i,k}^{\rm loc}(z)|^2\dd z
 &\leq \sum_{k\in\mathcal F}\|h_{i,k}^{\rm loc}\|_2^2\\
 &\lesssim\|f_i\one_{2C_dQ_0}\|_2^2\lesssim |Q_0|\|f_i\|_\infty^2.
\end{align*}
For $z\in C_dQ_0$ the far part of $f_i$ is supported at distance $\gtrsim_d R_0$ from $z$. The Schwartz kernel bound gives $|h_{i,k}^{\rm far}(z)|\lesssim_A(a_k/R_0)^A\|f_i\|_\infty$ for any $A>0$. Since $a_k\leq b_k$ and $b_k/R_0=2^{k-k_0}$, the exterior and far terms satisfy
\[
 \sum_{\substack{k\in\mathcal F\\ k\leq k_0}}\big[(b_k/R_0)^{B-d}+(a_k/R_0)^{2A}\big]
 \leq\frac1{1-2^{-(B-d)}}+\frac1{1-2^{-2A}}.
\]
Thus, uniformly in $a_k/b_k$ and $\mathcal F$,
\begin{align*}
 \sum_{\substack{k\in\mathcal F,\ Q\in\mathcal D(b_k)\\Q\subseteq Q_0}}d_Q
 &\lesssim\sum_{\substack{k\in\mathcal F\\b_k\leq R_0}}\int_{\R^d}|h_{i,k}(z)|^2 W_{k,Q_0}(z)\dd z\\
 &\lesssim |Q_0|\|f_i\|_\infty^2,
\end{align*}
which proves \eqref{mixedcar}.

We next claim that, for every $0<u<\infty$ and $F\geq0$ in $L^u(\R^d)$,
\begin{equation}\label{mixedembedding}
 \left\|\left(\sum_{k\in\mathcal F}\sum_{Q\in\mathcal D(b_k)}\one_Q e_Q^2 F_Q^2\right)^{1/2}\right\|_u\lesssim_u\|f_i\|_\infty\|F\|_u,\quad F_Q\coloneqq\operatorname*{ess\,inf}_Q F.
\end{equation}
Write $\mathcal Q\coloneqq\bigcup_{k\in\mathcal F}\mathcal D(b_k)$ and $S_F^2\coloneqq\sum_{Q\in\mathcal Q}\one_Q e_Q^2 F_Q^2$. For $H_0\geq0$ integrable and $t>0$, the cubes with $\operatorname*{ess\,inf}_Q H_0>t$ lie in disjoint maximal ones since the set of scales is finite. The latter are contained in $\{H_0>t\}$ up to null sets. Thus Tonelli and \eqref{mixedcar} give
\[
 \sum_{Q\in\mathcal Q}d_Q\operatorname*{ess\,inf}_Q H_0
 =\int_0^\infty\sum_{\substack{Q\in\mathcal Q\\\operatorname*{ess\,inf}_Q H_0>t}}d_Q\dd t
 \lesssim\|f_i\|_\infty^2\int_{\R^d}H_0(z)\dd z .
\]
For $0<u\leq2$, $S_F$ vanishes almost everywhere on $\{F=0\}$. On each $Q$ with $F_Q>0$ we have $F_Q^2F^{u-2}\leq F_Q^u$ almost everywhere. The preceding inequality with $H_0=F^u$ implies
\[
 \int_{\{F>0\}} S_F^2 F^{u-2}\dd z\leq\sum_{Q\in\mathcal Q}d_Q F_Q^u
 \lesssim\|f_i\|_\infty^2\|F\|_u^u .
\]
At $u=2$ this proves \eqref{mixedembedding}. For $0<u<2$ the same H\"older step as in \Lemref{lem:localcomp} gives
\[
 \|S_F\|_u^u\leq
 \left(\int_{\{F>0\}} S_F^2F^{u-2}\dd z\right)^{u/2}
 \left(\int_{\R^d}F^u\dd z\right)^{1-u/2}
 \lesssim_u\|f_i\|_\infty^u\|F\|_u^u .
\]
For $u>2$, let $0\leq w\in L^{(u/2)'}(\R^d)$. Since $\av_Q w\lesssim\operatorname*{ess\,inf}_Q Mw$, we may take $H_0=F^2Mw$ and obtain
\begin{align*}
 \int_{\R^d} S_F^2w\dd z
 &=\sum_{Q\in\mathcal Q}d_Q F_Q^2\av_Q w
 \lesssim\sum_{Q\in\mathcal Q}d_Q\operatorname*{ess\,inf}_Q(F^2Mw)\\
 &\lesssim\|f_i\|_\infty^2\int_{\R^d}F^2Mw\dd z
 \lesssim_u\|f_i\|_\infty^2\|F\|_u^2\|w\|_{(u/2)'}.
\end{align*}
The last step uses the maximal theorem at $(u/2)'>1$. Duality for $\min(S_F^2,n)\one_{B(0,n)}$ in $L^{u/2}$ and monotone convergence prove \eqref{mixedembedding} in this range.
We now choose $F\coloneqq\prod_{j\ne i}F_j$. At least one of these positions is finite since $p<\infty$ and $p_i=\infty$. H\"older on $F^p$ with exponents $p_j/p$ for $j\ne i$ gives $\|F\|_p\lesssim\prod_{j\ne i}\|f_j\|_{p_j}$. On every $Q\in\mathcal D(b_k)$, \eqref{eq:assemblylow28} gives
\[
 \prod_{j\ne i}E_{Q,r}(h_{j,k})\lesssim\prod_{j\ne i}\operatorname*{ess\,inf}_Q F_j\leq\operatorname*{ess\,inf}_Q F=F_Q.
\]
The dyadic embedding \eqref{mixedembedding} with $u=p$ gives \eqref{eq:assembly28} when $p_i=\infty$, including $p<1$. This completes the proof of \Lemref{lem:projassembly}.
\end{proof}

Thus \eqref{eq:assembly28} sums the local bounds in both frequency ranges of \Propref{rough}. In particular the gain $2^{-c_rs}$ in \eqref{mixedlocaldecay} survives the sum over $k$ and gives the high-frequency decay used in \eqref{qdecay} and \eqref{eq:cutoff53}.

\Needspace{8\baselineskip}
\section[Proof of Proposition~\ref*{prop:balltests}]{\texorpdfstring{Proof of \Propref{prop:balltests}}{Proof of Proposition~\ref*{prop:balltests}}}\label{sec:counterexamples}
\label{sec:sharpness}
We prove \Propref{prop:balltests} directly from \eqref{defmu}. Tests of fixed sign give the spatial endpoints, and concentration near partial diagonals gives the subset conditions. At the equator, modulated tests give both the half-logarithmic lower bound and a single kernel for which every finite target exponent fails.
\begin{proof}
Write $A_R=A_{\Omega,R}^{(m)}$, $Y=\vy$, $v_i\coloneqq x-y_i$, and $r\coloneqq|x|$. In the supremum in \eqref{eq:testnorm} we use normalized multiples of nonzero $f_i\in C_c^\infty(\R^d)$, including when $p_i=\infty$.

\Needspace{6\baselineskip}
\proofdirection{Part (i). A common interval of radii}
Let $C_m\coloneqq2\sqrt m$. Suppose $r>2$, $|v_1|\leq1$, and for each $2\leq i\leq m$ either $|v_i|\leq1$ or $|v_i-x|\leq r/10$. Then
\[
 r/2<r-1\leq |y_1|\leq |Y|\leq\sqrt m(r+1)<C_mr.
\]
Thus the same region lies in the joint ball for every $R\in[C_mr,2C_mr]$, and
\[
 \frac{|Y|^{1-md}}{R}\geq\frac{r^{-md}}{2C_m^{md}}
 \quad\text{and}\quad
 \left(\int_{C_mr}^{2C_mr}\frac{\dd R}{R}\right)^{1/2}=\sqrt{\log2}.
\]
If $x^{(1)}>r/2$ and $\supp f_1\subseteq B(0,1)$, then $y_1^{(1)}>r/2-1>0$ wherever the product is nonzero. For nonnegative $f_i$ and $\Omega(\theta)=\sgn(\theta_1^{(1)})W(\theta)$, $W\geq0$, the integrand is therefore nonnegative on the entire ball, even before any restriction on $v_2,\ldots,v_m$.

Let $\eta_0$ be a fixed smooth cutoff on $[0,\infty)$ with $0\leq\eta_0\leq1$, zero on $[0,1]$ and one on $[2,\infty)$. For $\eta_1\coloneqq1-\eta_0$, $1\leq b\leq\infty$, and $N\geq2$, define
\[
 u_{b,N}(v)\coloneqq N^{-1/b}|v|^{-d/b}\eta_0(|v|)\eta_1(e^{-N}|v|)\quad(v\ne0)
 \qquad\text{and}\qquad u_{b,N}(0)\coloneqq0.
\]
Both cutoffs equal one for $2\leq|v|\leq e^N$. For $b<\infty$, polar coordinates give
\[
 \frac{|\Sph^{d-1}|}{N}\int_2^{e^N}\frac{\dd t}{t}
 \leq\|u_{b,N}\|_b^b
 \leq\frac{|\Sph^{d-1}|}{N}\int_1^{2e^N}\frac{\dd t}{t}.
\]
Hence $\|u_{b,N}\|_b\eqsim_d1$ uniformly, including $\|u_{\infty,N}\|_\infty=1$. If $4\leq r\leq e^{N/2}$ and $v\in B(x,r/10)$, then $2\leq 9r/10\leq |v|\leq11r/10\leq e^N$. Thus
\[
 \int_{B(x,r/10)}u_{b,N}(v)\dd v
 \eqsim_d N^{-1/b}r^{d-d/b}\qquad(1\leq b\leq\infty).
\]

\proofdirection{The singleton boundary}
When some $p_i=1$, permutation of the blocks reduces the proof to $p_1=1$. Fix the odd kernel $\Omega(\theta)\coloneqq\sgn(\theta_1^{(1)})$ and $0\leq f_1\in C_c^\infty(B(0,1/2))$ of integral one. For $N\geq8$ let
\[
 f_{1,N}\coloneqq f_1,\qquad f_{i,N}\coloneqq u_{p_i,N}\quad(2\leq i\leq m),
 \qquad\text{and}\qquad a\coloneqq\sum_{i=2}^m1/p_i.
\]
When $x^{(1)}>r/2$ and $e^2<r<e^{N/2}$, restricting $v_i$ for $i\geq2$ to $B(x,r/10)$ gives, for every $C_mr\leq R\leq2C_mr$,
\begin{align*}
 A_R(\vf_N)(x)&\gtrsim r^{-md}\int_{\R^d}f_1(v_1)\dd v_1
 \prod_{i=2}^m\int_{B(x,r/10)}u_{p_i,N}(v_i)\dd v_i\\
 &\gtrsim r^{-md}N^{-a}r^{d(m-1)-da}=N^{-a}r^{-d/p}.
\end{align*}
The square norm on this interval contributes $\sqrt{\log2}$. Since $1/p=1+a$, integration over the cone yields
\begin{equation}\label{singlefailure}
 \|\mu^{(m)}_\Omega(\vf_N)\|_p^p
 \gtrsim N^{-pa}\int_{e^2}^{e^{N/2}}\frac{\dd r}{r}
 \gtrsim N^{1-pa}=N^p.
\end{equation}
The uniform bounds for $u_{p_i,N}$ now give $\mathfrak N_{\vec p}(\Omega)=\infty$.

\proofdirection{The $L^\infty$ target}
Here $p_i=\infty$ for all $i$. Let $\Omega(\theta)\coloneqq\theta_1^{(1)}$. Fix nonnegative $\eta\in C^\infty(\R)$ and $\zeta\in C_c^\infty(\R^d)$ bounded by one, with $\eta(t)=0$ for $t\geq-1$, $\eta(t)=1$ for $t\leq-2$, and $\zeta=1$ on $B(0,1)$. For $L>64$ set
\[
 f_{1,L}(v)\coloneqq\eta(v^{(1)})\zeta(v/L)
 \quad\text{and}\quad f_{i,L}(v)\coloneqq\zeta(v/L)\quad(2\leq i\leq m).
\]
For $|x|<1/2$, nonzero values of $f_{1,L}(x-y_1)$ require $y_1^{(1)}>1/2$. Thus we can restrict to $Y=t\theta$ with $R/2<t<R$, $\theta_1^{(1)}>1/2$ and $16<R<L/4$. Here $|x-y_i|<L$ and $x^{(1)}-y_1^{(1)}<1/2-R/4<-2$, whence
\[
 A_R(\vf_L)(x)\geq\frac1R\int_{R/2}^R\int_{\{\theta\in\Sph^{md-1}:\theta_1^{(1)}>1/2\}}
 \theta_1^{(1)}\dd\sigma(\theta)\dd t\eqsim_{m,d}1.
\]
Integrating over these radii on the whole ball $B(0,1/2)$ gives, as $L\to\infty$,
\begin{equation}\label{allinftyfail}
 \|\mu^{(m)}_\Omega(\vf_L)\|_\infty\gtrsim\sqrt{\log(L/64)}\longrightarrow\infty.
\end{equation}
Since $\|f_{i,L}\|_\infty\leq1$, this smooth odd kernel gives part \textup{(i)} at $p=\infty$.

\Needspace{6\baselineskip}
\proofdirection{Part (ii). Distance to a partial diagonal}
Let $1<q<\infty$, $1<p_i\leq\infty$ for all $i$, and $p<\infty$. Permuting the blocks together with the exponents preserves the ball and surface measure. Thus we may assume $I=\{1,\ldots,k\}$, $k\geq2$. Write $J\coloneqq[m]\setminus I$ and $A_S\coloneqq\sum_{i\in S}1/p_i$ for $S=I,J$, with $A_\varnothing=0$. Define
\[
 V\coloneqq\{Y\in\R^{md}:y_1=\cdots=y_k\},\quad
 \ell\coloneqq d(k-1),\quad\text{and}\quad
 \rho(\theta)\coloneqq\dist(\theta,V).
\]
Orthogonal projection replaces $v_i$ for $i\in I$ by $\bar v_I\coloneqq k^{-1}\sum_{i\in I}v_i$. Since $(x,\ldots,x)\in V$,
\begin{align*}
 |Y|^2\rho(Y/|Y|)^2
 &=\sum_{i\in I}|v_i-\bar v_I|^2\\
 &=\sum_{i\in I}|v_i|^2-k|\bar v_I|^2
 =\frac1k\sum_{\substack{i,j\in I\\i<j}}|v_i-v_j|^2.
\end{align*}
More generally, for any subspace $V$ of codimension $1\leq\ell<md$, the orthogonal splitting $V\oplus V^\perp$ gives
\[
 \theta=(\sqrt{1-t^2}\,\omega,t\zeta),\qquad
 t=\rho(\theta)\in(0,1),\quad\omega\in\Sph^{md-\ell-1},\quad\text{and}\quad\zeta\in\Sph^{\ell-1}.
\]
The omitted subspheres have measure zero. The two sphere factors contribute $(1-t^2)^{(md-\ell-1)/2}$ and $t^{\ell-1}$. The $t$ derivative is orthogonal to both and has length $(1-t^2)^{-1/2}$. Thus the density of $\rho$ under surface measure is
\begin{equation}\label{eq:tubedensity30}
 |\Sph^{md-\ell-1}|\,|\Sph^{\ell-1}|\,t^{\ell-1}(1-t^2)^{(md-\ell-2)/2},
 \qquad 0<t<1.
\end{equation}
Here $\Sph^0$ carries counting measure. In particular, if $d=1$ and $k=m$, the factor $(1-t^2)^{-1/2}$ is integrable at $1$. In every case,
\[
 \sigma\{\theta\in\Sph^{md-1}:\rho(\theta)<\epsilon\}
 \eqsim_{m,d}\int_0^\epsilon t^{\ell-1}\dd t
 \eqsim_{m,d}\epsilon^\ell,\qquad 0<\epsilon<1/2.
\]

\proofdirection{Strict violation}
Suppose $A_I+(k-1)/q>k$. For $0<\epsilon<1/4$ take the odd kernel
\[
 \Omega_\epsilon(\theta)\coloneqq\epsilon^{-\ell/q}\sgn(\theta_1^{(1)})\one_{\{\rho(\theta)<\epsilon\}}.
\]
By \eqref{eq:tubedensity30}, $\|\Omega_\epsilon\|_q^q=\epsilon^{-\ell}\sigma\{\rho<\epsilon\}\eqsim1$. For $0\leq\zeta\leq1$ in $C_c^\infty(B(0,1))$ equal to one on $B(0,1/2)$, define
\[
 f_{i,\epsilon}(v)\coloneqq\epsilon^{-d/p_i}\zeta(v/\epsilon)\quad(i\in I)
 \qquad\text{and}\qquad f_{j,\epsilon}(v)\coloneqq\zeta(v)\quad(j\in J).
\]
Each $f_{i,\epsilon}$ satisfies $\|f_{i,\epsilon}\|_{p_i}=\|\zeta\|_{p_i}$, even for $p_i=\infty$. On $E\coloneqq B(3e_1,1/4)$, where $e_1$ is the first coordinate vector, $x^{(1)}>r/2$ and $11/4<r<13/4$. The support conditions give $|v_i|\leq\epsilon$ on $I$, $|v_j|\leq1$ on $J$, $y_1^{(1)}>0$, and
\[
 |Y|\geq\sqrt k(r-\epsilon)>\tfrac52\sqrt k
 \quad\text{and}\quad
 \rho(Y/|Y|)\leq\frac{(\sum_{i\in I}|v_i|^2)^{1/2}}{|Y|}
 \leq \tfrac25\epsilon<\epsilon.
\]
For $C_mr\leq R\leq2C_mr$ the whole product support is in the tube and the ball. Since $R^{-1}|Y|^{1-md}\gtrsim_{m,d}1$ there,
\[
 A_{\Omega_\epsilon,R}^{(m)}(\vf_\epsilon)(x)
 \gtrsim\epsilon^{-\ell/q}\prod_{i=1}^m\int_{\R^d} f_{i,\epsilon}(v)\dd v
 =\left(\int_{\R^d}\zeta(v)\dd v\right)^m\epsilon^{d(k-A_I)-\ell/q}.
\]
Taking the square norm over these radii and then the $L^p$ quasi-norm on $E$ yields
\begin{equation}\label{strictsubsetfailure}
 \|\mu^{(m)}_{\Omega_\epsilon}(\vf_\epsilon)\|_p
 \gtrsim |E|^{1/p}\epsilon^{\,d(k-A_I-(k-1)/q)}\longrightarrow\infty.
\end{equation}

\proofdirection{A common lower bound for the partial diagonal}
Let $\delta\coloneqq A_I+(k-1)/q-k\geq0$. The next argument yields one fixed kernel for $\delta>0$ and also at the boundary
\begin{equation}\label{eqface}
 \sum_{i\in I}\frac1{p_i}+\frac{k-1}{q}=k.
\end{equation}
Let $c_0\coloneqq1/4$ and let $\Omega(\theta)=\sgn(\theta_1^{(1)})w(\rho(\theta))$ be integrable with $w\geq0$. Suppose that for some $b>0$ and a sufficiently large integer $N$,
\[
 w(t)\geq b\,t^{-\ell/q}\qquad(e^{-N}<t<c_0).
\]
For $i\in I$ fix closed balls $B_i\subseteq B(0,1)$ of positive radii, separated by a distance $\eta>0$. Choose nonnegative smooth $f_i$ supported in $B_i$ with $\int_{B_i} f_i(v)\dd v=1$. Set
\[
 f_{i,N}\coloneqq f_i\quad(i\in I)
 \qquad\text{and}\qquad f_{j,N}\coloneqq u_{p_j,N}\quad(j\in J).
\]
Then $\prod_{i=1}^m\|f_{i,N}\|_{p_i}\eqsim1$ uniformly in $N$. For $J=\varnothing$ the tuple is fixed and empty products equal one. If $x^{(1)}>r/2$ and $r>4$, then $y_1^{(1)}=x^{(1)}-v_1^{(1)}>r/2-1>0$ on the entire support since $1\in I$. Thus restricting $v_j$ to $B(x,r/10)$ for $j\in J$ gives a lower bound for every ball integral. For $v_i\in B_i$, $i\in I$, separation gives
\[
 \frac{k-1}{2}\eta^2
 \leq\frac1k\sum_{\substack{i,j\in I\\i<j}}|v_i-v_j|^2
 =|Y|^2\rho(Y/|Y|)^2
 \leq\sum_{i\in I}|v_i|^2\leq k.
\]
Let $c_1\coloneqq\eta\sqrt{(k-1)/2}/C_m$ and $c_2\coloneqq2\sqrt k$. Fix $r_0>\max(4,c_2/c_0)$ independently of $N$. We require $N\geq4\log r_0$ and $c_1e^{-N/2}>e^{-N}$. For $r_0<r<e^{N/2}$ the inequalities $r/2<|Y|<C_mr$ imply
\[
 e^{-N}<c_1/r\leq\rho(Y/|Y|)\leq c_2/r<c_0,\qquad
 \Omega(Y/|Y|)\geq b\,c_2^{-\ell/q}r^{\ell/q}.
\]
For every $C_m r\leq R\leq 2C_m r$, integration over the restricted region gives
\begin{align*}
 A_{\Omega,R}^{(m)}(\vf_N)(x)
 &\gtrsim b\,r^{-md+\ell/q}\prod_{j\in J}\int_{B(x,r/10)}u_{p_j,N}(v)\dd v\\
 &\gtrsim b\,N^{-A_J}r^{-dk+\ell/q-dA_J}
 =b\,N^{-A_J}r^{-d/p+d\delta}.
\end{align*}
The square norm over this interval contributes $\sqrt{\log 2}$. The cone has fixed positive aperture, also for $d=1$. Since $1/p=A_I+A_J$ and $N/2-\log r_0\geq N/4$,
\[
 \frac{\|\mu_\Omega^{(m)}(\vf_N)\|_p}{\prod_{i=1}^m\|f_{i,N}\|_{p_i}}
 \gtrsim b\,N^{-A_J}\left(\int_{r_0}^{e^{N/2}}r^{dp\delta}\frac{\dd r}{r}\right)^{1/p}
 \gtrsim b\,N^{A_I}.
\]
All implicit constants here are independent of $w,b,N$ once the balls and bumps are fixed.

\proofdirection{One fixed odd kernel}
For the same violating set $I$, define
\[
 \Omega(\theta)\coloneqq\frac{\sgn(\theta_1^{(1)})\rho(\theta)^{-\ell/q}}{\log(e/\rho(\theta))}
 \one_{\{0<\rho(\theta)<c_0\}}.
\]
With value zero at $\rho=0$, this kernel is odd since $\rho$ is even. By \eqref{eq:tubedensity30} and $v=\log(e/t)$,
\[
 \|\Omega\|_q^q\eqsim_{m,d}\int_0^{c_0}\frac{\dd t}{t\log^q(e/t)}
 =\int_{\log(e/c_0)}^\infty v^{-q}\dd v
 =\frac{[\log(e/c_0)]^{1-q}}{q-1}<\infty .
\]
For this single kernel we may take $b=(1+N)^{-1}$ for every sufficiently large $N$. The lower bound becomes
\[
 \frac{\|\mu_\Omega^{(m)}(\vf_N)\|_p}{\prod_{i=1}^m\|f_{i,N}\|_{p_i}}
 \gtrsim N^{A_I-1},\qquad A_I-1=(k-1)(1-1/q)+\delta>0 .
\]
Thus $\mathfrak N_{\vec p}(\Omega)=\infty$ for one mean-zero kernel depending only on $m,d,I,q$. Only the functions indexed by $J$ vary with $N$. Undoing the permutation replaces the sign coordinate by that of a fixed member of $I$. For $I=[m]$ the fixed tuple itself gives an infinite $L^p$ quasi-norm.

\proofdirection{The quantitative test at equality}
Under \eqref{eqface} the larger choice $b=N^{-1/q}$ is possible for the family
\[
 \Omega_N(\theta)\coloneqq N^{-1/q}\sgn(\theta_1^{(1)})\rho(\theta)^{-\ell/q}
 \one_{\{e^{-N}<\rho(\theta)<c_0\}},
\]
with value zero at $\rho=0$. Evenness of $\rho$ gives oddness and mean zero. For $q\leq\widetilde q\leq q+1/N$, let $\beta\coloneqq\ell(\widetilde q/q-1)$. Since $0\leq\beta N\leq\ell/q$, \eqref{eq:tubedensity30} yields
\begin{align*}
 \|\Omega_N\|_{\widetilde q}^{\widetilde q}
 &\lesssim N^{-\widetilde q/q}\int_{e^{-N}}^{c_0}t^{-1-\beta}\dd t
 = N^{-\widetilde q/q}\int_{\log(1/c_0)}^N e^{\beta v}\dd v
 \leq N^{1-\widetilde q/q}e^{\beta N}\leq e^{\ell/q}.
\end{align*}
At $\widetilde q=q$, \eqref{eq:tubedensity30} also gives $\|\Omega_N\|_q^q\eqsim N^{-1}\int_{e^{-N}}^{c_0}\dd t/t\eqsim1$. Thus H\"older gives $\|\Omega_N\|_{\widetilde q}\gtrsim1$ throughout this interval. The common lower bound with $b=N^{-1/q}$ yields
\begin{equation}\label{criticalfail}
 \frac{\|\mu^{(m)}_{\Omega_N}(\vf_N)\|_p}{\prod_{i=1}^m\|f_{i,N}\|_{p_i}}
 \gtrsim N^{1/p-1/q-A_J}
 =N^{A_I-1/q}=N^{k(1-1/q)}\longrightarrow\infty.
\end{equation}
This proves \eqref{eq:criticalfamily50} with one kernel and tuple for all $\widetilde q\in[q,q+1/N]$ at each $N$.

\Needspace{6\baselineskip}
\proofdirection{Part (iii). Equatorial concentration}
For $p<\infty$ fix a unit vector $\Xi=(\xi_1,\ldots,\xi_m)\in\R^{md}$ and a smooth cutoff $\zeta\in C_c^\infty(\R^d)$ equal to one on $B(0,1)$. For $L>0$ define $f_{i,L}(v)\coloneqq e^{2\pi i v\cdot\xi_i}\zeta(v/L)$. If $|x|\leq L/2$ and $|Y|\leq R\leq L/4$, then $|x-y_i|\leq3L/4$ for every $i$. For each $\Omega\in L^1(\Sph^{md-1})$ satisfying \eqref{mean}, polar integration gives
\begin{align*}
 M_{\Omega,R}(\Xi)&\coloneqq\int_{\Sph^{md-1}}\Omega(\theta)\frac1R\int_0^R e^{-2\pi i t\theta\cdot\Xi}\dd t\dd\sigma(\theta),\\
 A_R(\vf_L)(x)&=e^{2\pi i x\cdot\sum_{i=1}^m\xi_i}M_{\Omega,R}(\Xi)
 \qquad(|x|\leq L/2,\ 0<R\leq L/4).
\end{align*}
Since $\prod_{i=1}^m\|f_{i,L}\|_{p_i}=L^{d/p}\prod_{i=1}^m\|\zeta\|_{p_i}$ also for mixed infinite exponents, every interval $\mathcal I\subseteq(0,L/4]$ gives
\[
 \mathfrak N_{\vec p}(\Omega)\geq
 \frac{\|\mu_\Omega^{(m)}(\vf_L)\|_p}{\prod_{i=1}^m\|f_{i,L}\|_{p_i}}
 \geq\frac{|B(0,1/2)|^{1/p}}{\prod_{i=1}^m\|\zeta\|_{p_i}}
 \left(\int_{\mathcal I}|M_{\Omega,R}(\Xi)|^2\frac{\dd R}R\right)^{1/2}.
\]
For $0<\epsilon<1/2$ set
\[
 E_\epsilon\coloneqq\{\theta\in\Sph^{md-1}:|\theta\cdot\Xi|<\epsilon\}
 \quad\text{and}\quad
 G_\Xi\coloneqq\{\theta\in\Sph^{md-1}:|\theta\cdot\Xi|\geq1/2\}.
\]
By \eqref{eq:tubedensity30} for $\Xi^\perp$, $\sigma(E_\epsilon)\eqsim_{md}\epsilon$ and $\sigma(G_\Xi)\eqsim_{md}1$. The two sets are disjoint. Hence
\[
 \Omega_\epsilon^{\mathrm{eq}}\coloneqq\frac{\one_{E_\epsilon}}{\sigma(E_\epsilon)}-\frac{\one_{G_\Xi}}{\sigma(G_\Xi)}
\]
has mean zero, $L^1$ norm $2$, and $L^\infty$ norm $\lesssim_{md}\epsilon^{-1}$. For $1\leq q\leq2$ and $\alpha\geq0$,
\begin{align*}
 \|\Omega_\epsilon^{\mathrm{eq}}\|_q^q
 &=\sigma(E_\epsilon)^{1-q}+\sigma(G_\Xi)^{1-q}\lesssim_{md}\epsilon^{1-q},\\
 \int_{\Sph^{md-1}}\Phi_\alpha(|\Omega_\epsilon^{\mathrm{eq}}|)\dd\sigma
 &=\sum_{B\in\{E_\epsilon,G_\Xi\}}[\log(e+1/\sigma(B))]^\alpha
 \lesssim_{md,\alpha}(1+\log(1/\epsilon))^\alpha.
\end{align*}
Taking $q$th roots gives \eqref{eq:eqtestq} uniformly in $q$. The modular bound implies \eqref{eq:eqtestorlicz} since $\Phi_\alpha(t/K)\leq K^{-1}\Phi_\alpha(t)$ for $K\geq1$.

Fix $0<c<1/8$ and $C>1$ with $2/(\pi C)\leq\cos(2\pi c)/2$. On $C\leq R\leq c/\epsilon$,
\begin{align*}
 \operatorname{Re}\left(\frac1R\int_0^R e^{-2\pi i t\theta\cdot\Xi}\dd t\right)
 &\geq\cos(2\pi c) &&(\theta\in E_\epsilon),\\
 \left|\frac1R\int_0^R e^{-2\pi i t\theta\cdot\Xi}\dd t\right|
 &\leq\frac1{\pi R|\theta\cdot\Xi|}\leq\frac2{\pi C} &&(\theta\in G_\Xi).
\end{align*}
Hence $\operatorname{Re} M_{\Omega_\epsilon^{\mathrm{eq}},R}(\Xi)\geq\cos(2\pi c)/2$. With $L\coloneqq4c/\epsilon$ and $\mathcal I=[C,c/\epsilon]$, the modulated tuple gives for all sufficiently small $\epsilon$
\begin{equation}\label{q1fail}
 \frac{\|\mu_{\Omega_\epsilon^{\mathrm{eq}}}^{(m)}(\vf_L)\|_p}{\prod_{i=1}^m\|f_{i,L}\|_{p_i}}
 \gtrsim\left(\int_C^{c/\epsilon}\frac{\dd R}{R}\right)^{1/2}
 \eqsim (\log(1/\epsilon))^{1/2},
\end{equation}
which proves \eqref{eq:eqtestnorm}.

\proofdirection{A single equatorial kernel}
For the same unit vector $\Xi$, the variable $t=|\theta\cdot\Xi|$ has density under $\sigma$
\[
 D(t)\coloneqq2|\Sph^{md-2}|(1-t^2)^{(md-3)/2},\qquad 0<t<1,
\]
by \eqref{eq:tubedensity30} with $\ell=1$. Let $w(t)\coloneqq1/(t\log^{3/2}(e/t))$ on $(0,1/4)$ and zero elsewhere. For $W(\theta)\coloneqq w(|\theta\cdot\Xi|)$, the kernel $\Omega\coloneqq W-\operatorname{Avg}(W)$ is real, even, and of mean zero. For $0\leq\alpha<1/2$, the substitution $v=\log(e/t)$ yields
\[
 \int_0^{1/4}\Phi_\alpha(w(t))D(t)\dd t
 \lesssim_\alpha\int_{\log(4e)}^\infty v^{\alpha-3/2}\dd v<\infty .
\]
Hence $W$ and $\Omega$ belong to $L(\log L)^\alpha$, since constants lie in this space. By evenness the multiplier is real, with
\[
 M_{\Omega,R}(\Xi)=\int_0^1\big(w(t)-\operatorname{Avg}(W)\big)
 \frac{\sin(2\pi Rt)}{2\pi Rt}D(t)\dd t .
\]
For $R>16$ and $0<t<1/R$, the product of $D(t)$ and the sine quotient is $D(0)+O_{m,d}(R^2t^2)$, with $D(0)=2|\Sph^{md-2}|$. Thus
\begin{align*}
 \int_0^{1/R} w(t)\frac{\sin(2\pi Rt)}{2\pi Rt}D(t)\dd t
 &=\frac{2D(0)}{\sqrt{\log(eR)}}+
 O_{m,d}\left(R^2\int_0^{1/R}\frac{t\dd t}{\log^{3/2}(e/t)}\right)\\
 &=\frac{2D(0)}{\sqrt{\log(eR)}}+O_{m,d}((\log R)^{-3/2}).
\end{align*}
On $[1/R,R^{-1/2}]$ we have $\log(e/t)\geq\tfrac12\log R$. On $[R^{-1/2},1/4]$ the sine quotient is $O(R^{-1/2})$. The two contributions in absolute value are bounded by a constant times
\[
 \frac{1}{R(\log R)^{3/2}}\int_{1/R}^{R^{-1/2}}\frac{\dd t}{t^2}
 +R^{-1/2}\int_{R^{-1/2}}^{1/4}w(t)\dd t
 \lesssim(\log R)^{-3/2}+R^{-1/2}.
\]
The constant term contributes $O_{m,d}(R^{-1}\log R)$, since $D$ is bounded on $(0,1/4)$ and integrable on $(1/4,1)$. In fact,
\[
 \int_0^1 \min\{1,(Rt)^{-1}\}D(t)\dd t
 \lesssim_{m,d} R^{-1}+R^{-1}\int_{1/R}^{1/4}\frac{\dd t}t
 +4R^{-1}\int_{1/4}^1D(t)\dd t.
\]
Combining these bounds gives the multiplier asymptotic and its integrated square
\begin{align*}
 M_{\Omega,R}(\Xi)&=\frac{4|\Sph^{md-2}|}{\sqrt{\log(eR)}}+O_{m,d}((\log R)^{-3/2})\qquad(R\to\infty),\\
 \int_{16}^{L/4}|M_{\Omega,R}(\Xi)|^2\frac{\dd R}R
 &=16|\Sph^{md-2}|^2\log\log L+O_{m,d}(1)\qquad(L\to\infty),
\end{align*}
since $\int_{16}^\infty(\log R)^{-2}\dd R/R<\infty$. The modulated test on $\mathcal I=[16,L/4]$ now gives $\mathfrak N_{\vec p}(\Omega)=\infty$ for every $p<\infty$, with both $\Omega$ and the sequence $\vf_L$ independent of the exponents. This proves part \textup{(iii)} and completes the proof of \Propref{prop:balltests}.
\end{proof}

\Needspace{7\baselineskip}
\section[Proof of Proposition~\ref*{lem:r19diagonal}]{\texorpdfstring{Proof of \Propref{lem:r19diagonal}}{Proof of Proposition~\ref*{lem:r19diagonal}}}\label{sec:r19diagonal}
We prove \Propref{lem:r19diagonal} with one tuple independent of the prescribed distribution. The density in \eqref{eq:tubedensity30} gives the rearrangement, and restricting the radii to $2\sqrt m|x|\leq R\leq4\sqrt m|x|$ gives the cone estimate \eqref{r19point}. Spatial integration gives the full logarithm in \eqref{r19loglower}, while individual shells give the weak lower bounds below one.
\begin{proof}
We use a nonnegative decreasing representative of $h\in L^1(0,1)$. Write $s_{md}\coloneqq\sigma(\Sph^{md-1})$, $\nu=\sigma/s_{md}$, and $\ell=d(m-1)$. For the distance $\rho_\Delta$ to the full diagonal $V_\Delta$, \eqref{eq:tubedensity30} gives
\[
 F(v)=\nu\{\rho_\Delta\leq v\}
 =\frac{|\Sph^{d-1}|\,|\Sph^{\ell-1}|}{s_{md}}
 \int_0^v t^{\ell-1}(1-t^2)^{(d-2)/2}\dd t,\qquad 0\leq v\leq1.
\]
Thus $F$ is a continuous strictly increasing bijection of $[0,1]$ onto itself, also for $d=1$, and $F(v)\eqsim_{m,d} v^\ell$ for $0<v\leq1/2$. For $U\coloneqq F\circ\rho_\Delta$,
\[
 \nu\{U\leq z\}=\nu\{\rho_\Delta\leq F^{-1}(z)\}=z\qquad(0<z<1).
\]
The sets $\{U=0\}$, $\{U=1\}$, and $\{\theta_1^{(1)}=0\}$ are null. Thus \eqref{r19kernel} gives $|\Omega_h|=h(U)$ a.e. and, for every nonnegative Borel function $\Psi$,
\[
 \int_{\Sph^{md-1}}\Psi(|\Omega_h(\theta)|)\dd\sigma(\theta)=s_{md}\int_0^1\Psi(h(z))\dd z.
\]
This proves $\Omega_{h,\nu}^*=h$ a.e. and $\|\Omega_h\|_1=s_{md}\|h\|_{L^1(0,1)}$. Evenness of $U$ makes $\Omega_h$ odd and of mean zero.

\proofdirection{The cone estimate on the original balls}
Fix $0\leq f\leq1$ in $C_c^\infty(B(0,2))$ equal to one on $B(0,1)$ and set $\vf\coloneqq(f,\ldots,f)$ independently of $h$. Write $C_m\coloneqq2\sqrt m$, $Y=\vy$, and $v_i\coloneqq x-y_i$. If $s\coloneqq|x|>4$ and $x^{(1)}>s/2$, then
\[
 \prod_{i=1}^m f(v_i)\ne0\quad\Longrightarrow\quad y_1^{(1)}=x^{(1)}-v_1^{(1)}>s/2-2>0.
\]
Thus the integrand in \eqref{defmu} is nonnegative throughout the joint ball. We restrict $\vec v$ to the region
\[
 \vec v=\frac{(a,\ldots,a)}{\sqrt m}+w,\qquad
 a\in\R^d,\quad w\in V_\Delta^\perp,\quad |a|,|w|\leq b\coloneqq1/4.
\]
The Jacobian is one, $|v_i|\leq b/\sqrt m+b<1$, and $P_{V_\Delta^\perp}Y=-w$ since $(x,\ldots,x)\in V_\Delta$. Consequently
\[
 s/2<s-1\leq|Y|\leq\sqrt m(s+1)<C_m s,\qquad \rho_\Delta(Y/|Y|)=|w|/|Y|\leq 2|w|/s.
\]
Choose $B>0$ with $F(v)\leq Bv^\ell$ on $[0,1/2]$. Set $C_1\coloneqq 2^\ell B$, $C\coloneqq C_1 b^\ell$, and choose $s_0>4$ with $z_0\coloneqq Cs_0^{-\ell}<1$. For $s>s_0$ and $0<|w|\leq b$,
\[
 0<U(Y/|Y|)\leq C_1|w|^\ell/s^\ell\leq Cs^{-\ell}<1.
\]
For every $R\in[C_m s,2C_m s]$ the same region lies in the joint ball $\{|Y|\leq R\}$. The sign condition and monotonicity of $h$ give on this region
\[
 \prod_{i=1}^m f(v_i)=1,\qquad
 \frac{|Y|^{1-md}}{R}\geq\frac{s^{-md}}{2C_m^{md}},\quad\text{and}\quad
 \Omega_h(Y/|Y|)\geq h(C_1|w|^\ell/s^\ell)\quad(w\ne0).
\]
Integration in $a$ and polar coordinates in $V_\Delta^\perp$ give, with $z=C_1 t^\ell/s^\ell$ and $md-\ell=d$,
\begin{align*}
 A_{\Omega_h,R}^{(m)}(\vf)(x)
 &\geq\frac{|B_{\R^d}(0,b)|}{2C_m^{md}}s^{-md}\int_{\{w\in V_\Delta^\perp:0<|w|\leq b\}}h(C_1|w|^\ell/s^\ell)\dd w\\
 &=\frac{|B_{\R^d}(0,b)|\,|\Sph^{\ell-1}|}{2C_m^{md}}s^{-md}\int_0^b h(C_1 t^\ell/s^\ell)t^{\ell-1}\dd t\\
 &=\frac{|B_{\R^d}(0,b)|\,|\Sph^{\ell-1}|}{2C_m^{md} \ell C_1}s^{-d}\int_0^{Cs^{-\ell}}h(z)\dd z.
\end{align*}
Taking the $L^2(\dd R/R)$ norm over $[C_ms,2C_ms]$ contributes $\sqrt{\log2}$ and proves \eqref{r19point} with constants independent of $h$.

\proofdirection{The logarithmic weight}
The cone $x^{(1)}>|x|/2$ has positive aperture, also when $d=1$. Integrating \eqref{r19point} in polar coordinates and using Tonelli's theorem for the nonnegative integrand yields
\begin{align*}
 \|\mu_{\Omega_h}^{(m)}(\vf)\|_1
 &\gtrsim_{m,d}\int_{s_0}^\infty\int_0^{Cs^{-\ell}}h(z)\dd z\frac{\dd s}{s}\\
 &=\int_0^{z_0} h(z)\int_{s_0}^{(C/z)^{1/\ell}}\frac{\dd s}{s}\dd z
 =\frac1{\ell}\int_0^{z_0}h(z)\log(z_0/z)\dd z.
\end{align*}
On $0<z<z_0/e$, the change of variables $z=z_0u/e$ and the monotonicity of $h$ give
\[
 J(h)\geq\int_0^{z_0}h(z)\log(z_0/z)\dd z
 \geq\frac{z_0}{e}\int_0^1h(z_0u/e)\log(e/u)\dd u
 \geq\frac{z_0}{e}J(h).
\]
This proves \eqref{r19loglower} uniformly in $h$, including the case $J(h)=\infty$.

\Needspace{6\baselineskip}
\proofdirection{The diagonal tube}
In \eqref{r19kernel} take $h_\epsilon\coloneqq\epsilon^{-\ell}\one_{(0,F(\epsilon))}$. Strict monotonicity of $F$ identifies $\Omega_{h_\epsilon}$ with $\Omega_\epsilon^\Delta$ in \eqref{tubeR03} a.e. Write $a_\epsilon\coloneqq\epsilon^{-\ell}$, $b_\epsilon\coloneqq s_{md} F(\epsilon)$, and $L_\epsilon\coloneqq1+\log(1/\epsilon)$. Since $a_\epsilon b_\epsilon\eqsim_{m,d}1$,
\[
 \|\Omega_\epsilon^\Delta\|_q=a_\epsilon b_\epsilon^{1/q}
 \eqsim_{m,d}\epsilon^{-\ell(1-1/q)}\qquad(1\leq q\leq2).
\]
For $\alpha\geq0$ the Orlicz modular at scale $\lambda>0$ is
\[
 M_\epsilon(\lambda)\coloneqq\int_{\Sph^{md-1}}\Phi_\alpha(|\Omega_\epsilon^\Delta(\theta)|/\lambda)\dd\sigma(\theta)
 =\frac{a_\epsilon b_\epsilon}{\lambda}
  [\log(e+a_\epsilon/\lambda)]^\alpha.
\]
Since $\log(e+a_\epsilon/L_\epsilon^\alpha)/L_\epsilon$ is positive and continuous on $(0,1/2]$ with limit $\ell$ at zero, $M_\epsilon(L_\epsilon^\alpha)\eqsim_{m,d,\alpha}1$. Convexity gives $M_\epsilon(K\lambda)\leq M_\epsilon(\lambda)/K$ and $M_\epsilon(\lambda/K)\geq K M_\epsilon(\lambda)$ for $K\geq1$. Choosing $K$ large in terms of $m,d,\alpha$ gives
\begin{equation}\label{tubeOrlicz}
 \|\Omega_\epsilon^\Delta\|_1\eqsim_{m,d}1\quad\text{and}\quad
 \|\Omega_\epsilon^\Delta\|_{\Phi_\alpha}\eqsim_{m,d,\alpha} L_\epsilon^\alpha.
\end{equation}

The estimate in \eqref{eq:diagtest1} follows from \eqref{r19loglower} and
\[
 J(h_\epsilon)=a_\epsilon F(\epsilon)\left(2+\log\frac1{F(\epsilon)}\right)\eqsim_{m,d}L_\epsilon.
\]
For \eqref{eq:diagtestweak}, let $\beta\coloneqq(C/(2B))^{1/\ell}$ and fix $0<\epsilon_0<\min(1/10,\beta/(2s_0))$ independently of $r$. For $0<\epsilon<\epsilon_0$, on the shell
\[
 E_\epsilon^\Delta\coloneqq\{x\in\R^d:x^{(1)}>|x|/2,\ \beta/(2\epsilon)<|x|<\beta/\epsilon\}
\]
we have $s=|x|>s_0$ and $Cs^{-\ell}>2B\epsilon^\ell\geq F(\epsilon)$. Thus \eqref{r19point} gives
\[
 \mu_{\Omega_\epsilon^\Delta}^{(m)}(\vf)(x)
 \geq c s^{-d}a_\epsilon F(\epsilon)\geq c_*\epsilon^d
 \qquad(x\in E_\epsilon^\Delta),
\]
where $c_*>0$ depends only on $m,d$. Taking the level $c_*\epsilon^d/2$ and using $|E_\epsilon^\Delta|\eqsim_{m,d}\epsilon^{-d}$ gives, together with the strong estimate,
\begin{equation}\label{tubeBounds}
 \|\mu_{\Omega_\epsilon^\Delta}^{(m)}(\vf)\|_1\gtrsim_{m,d}L_\epsilon
 \quad\text{and}\quad
 \|\mu_{\Omega_\epsilon^\Delta}^{(m)}(\vf)\|_{r,\infty}
 \geq\tfrac12 c_*\epsilon^d|E_\epsilon^\Delta|^{1/r}
 \gtrsim_{m,d,r}\epsilon^{-d(1/r-1)}
\end{equation}
for $0<r<1$. Together with \eqref{tubeOrlicz} and the $L^q$ norm above, \eqref{tubeBounds} proves \eqref{eq:diagtestq}--\eqref{eq:diagtestweak}.

\proofdirection{Two fixed kernels on the same tuple}
For $0<z<1$ set $u(z)\coloneqq\log(e/z)$ and $z_1\coloneqq e^{-3}$. Define
\[
 h_1(z)\coloneqq\frac{\one_{(0,z_1)}(z)}{z\,u(z)^2}
 \qquad\text{and}\qquad
 h_2(z)\coloneqq\frac{\one_{(0,z_1)}(z)}{z}\exp(-\sqrt{u(z)}).
\]
On $(0,z_1)$ their logarithmic derivatives multiplied by $z$ are $-1+2/u(z)$ and $-1+1/(2\sqrt{u(z)})$, respectively. Both are negative since $u(z)>4$. Extending each profile by zero on $[z_1,1)$ preserves monotonicity. For $j=1,2$ we have $\log(e+h_j(z))\lesssim u(z)$. The substitution $u=\log(e/z)$ gives
\begin{align*}
 \int_0^1\Phi_\alpha(h_1(z))\dd z
 &\lesssim_\alpha\int_4^\infty u^{\alpha-2}\dd u<\infty
 &&(0\leq\alpha<1),\\
 \int_0^1\Phi_A(h_2(z))\dd z
 &\lesssim_A\int_4^\infty u^Ae^{-\sqrt u}\dd u<\infty
 &&(A\geq0).
\end{align*}
Both profiles are therefore integrable. For $\Omega_j\coloneqq\Omega_{h_j}$ as in \eqref{r19kernel}, the corresponding spherical integrals differ by the factor $s_{md}$. By \eqref{r19loglower},
\[
 \|\mu_{\Omega_1}^{(m)}(\vf)\|_1\gtrsim J(h_1)=\int_4^\infty \frac{\dd u}u=\infty.
\]
For $0<t<z_1$ the mass of the second profile is
\[
 H_2(t)\coloneqq\int_0^t h_2(z)\dd z
 =\int_{u(t)}^\infty e^{-\sqrt v}\dd v
 =2(1+\sqrt{u(t)})e^{-\sqrt{u(t)}}.
\]
For all sufficiently large $S>s_0$, take $t_S\coloneqq C(2S)^{-\ell}<z_1$ and set
\[
 E_S\coloneqq\{x\in\R^d:S<|x|<2S,\ x^{(1)}>|x|/2\}
 \quad\text{and}\quad
 \lambda_S\coloneqq\tfrac c2(2S)^{-d}H_2(t_S).
\]
Since $H_2$ is increasing, \eqref{r19point} gives $\mu_{\Omega_2}^{(m)}(\vf)(x)\geq2\lambda_S$ on $E_S$. These sets and levels are independent of the weak exponent. Since $|E_S|\eqsim_d S^d$, for every $0<r<1$ we obtain
\begin{align*}
 \|\mu_{\Omega_2}^{(m)}(\vf)\|_{r,\infty}
 &\geq\lambda_S|E_S|^{1/r}\gtrsim_{m,d,r} S^{d(1/r-1)} H_2(t_S)\\
 &\gtrsim_{m,d,r}\exp\left(d(1/r-1)\log S-\sqrt{\ell\log(2S)+1-\log C}\right)
 \longrightarrow\infty\qquad(S\to\infty).
\end{align*}
Thus the same real odd kernel $\Omega_2$ and fixed tuple $\vf$ give divergence for every $0<r<1$. This proves \Propref{lem:r19diagonal}.
\end{proof}

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Conflicts of Interest.} The author will confirm this declaration before submission.\par

\medskip
\noindent\textbf{AI Use}\par
\smallskip\noindent\textit{Research questions.} The bilinear questions are due to Hu and Fan~\cite[Section~5]{HF}. The manuscript treats the strong-type range, critical logarithmic powers and quantitative bounds in arbitrary multilinear order.

\noindent\textit{Assistance with the proofs.} The author used OpenAI's ChatGPT and Codex to explore proof strategies and to draft and revise mathematical arguments. This work included the band and decay estimates in \Propref{wide} and \Propref{rough}, the small-exponent arguments in \Secref{sec:freq}, the Haar reduction in \Remref{rem:hf}, the concentration tests in \Propref{prop:balltests} and \Propref{lem:r19diagonal}, and the passage to fixed kernels in \Lemref{lem:fixedprinciple}.

\noindent\textit{Calculations and exposition.} The tools also assisted with exponent calculations, kernel normalizations, radial changes of variables, reference checks, English editing, and \LaTeX{} preparation.

\noindent\textit{Author responsibility.} The author takes full responsibility for the manuscript and for checking all mathematical statements and proofs before submission.\par

\end{document}